\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,xcolor}
\definecolor{ink}{RGB}{18,69,99}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}

\newcommand{\TV}{\operatorname{TV}}

\title{\bfseries The Cost of Precision in Stochastic Top-$k$ Selection}
\author{Ruiqing Yan \qquad Ting Gan\\[3pt]
  \normalsize School of Computer Science, Wuhan University}
\hypersetup{pdftitle={The Cost of Precision in Stochastic Top-k Selection},
  pdfauthor={Ruiqing Yan, Ting Gan},
  pdfkeywords={stochastic optimization, ProbeMax, approximation schemes, fine-grained complexity}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Given independent nonnegative random variables, we choose a subset
before observing their values and maximize the expected sum of
the $k$ largest selected values. For $k=1$ this is nonadaptive
ProbeMax. Even with a cardinality constraint alone and at most
three values per variable, this problem has no fully polynomial-time
approximation scheme unless
$\mathrm P=\mathrm{NP}$. This answers Liu's question and the
nonadaptive ProbeMax case of a question of Segev and Singla.

How much time does a relative error of $\eps$ require?
Write $D=1/\eps$. We study the smallest power $\alpha$ in deterministic
running times of the form $2^{O(D^\alpha\log^{O(1)}(2D))}$
times a polynomial in the input length. For unrestricted finite
distributions this power is $1/2$, already for the maximum.
For two-point distributions it is $1/3$
when $k$ is part of the input, although every fixed $k$ admits
a fully polynomial-time approximation scheme. The matching power
lower bounds assume the Satisfiability Hypothesis (SH).

We characterize the transition between these exponents.
Fix rational $a,r\ge0$. Allow $k\le D^r$ and at most one atom
per variable of probability below $D^{-a}/128$. A deterministic
algorithm returns a $(1-\eps)$-approximation under both a
cardinality constraint and a cost budget in
$2^{O(D^\alpha\log^{O(1)}(2D))}\operatorname{poly}(I)$ bit time,
where $I$ is the input length and
\[
 \alpha=\min\{1/2,\ (1+a)/3,\ a+r/2\}.
\]
Under SH, no deterministic algorithm
can decrease a positive $\alpha$ by any fixed amount.
With a cardinality constraint alone, three values suffice for
this lower bound, as do four with common probabilities. With
a budget alone, three values with common probabilities suffice
even when costs are nearly equal. We also study weighted
positions and optimal auction revenue.
\end{abstract}

\section{Introduction}
Suppose a seller has $k$ identical units and can invite at most
$K$ bidders to an auction. Before learning the bidders' values,
the seller must decide whom to invite. When $k\ge K$, maximizing
expected welfare amounts to choosing the $K$ largest means.
When $k=1$, a bidder adds to welfare only to the extent that
the bidder's value exceeds the highest competing value.

The single-unit problem is nonadaptive ProbeMax. Segev and
Singla gave an efficient polynomial-time approximation scheme
(EPTAS). For each fixed error tolerance the running time is
polynomial in the input length, with a degree independent of
the tolerance. Can the dependence on the inverse error also
be polynomial? Such a scheme is called a fully polynomial-time
approximation scheme (FPTAS). We show that even three possible
values per bidder rule this out unless $\mathrm P=\mathrm{NP}$. We then
determine how the cost of precision changes with the number
of units and the probabilities of rare outcomes.

\paragraph{Model.}
We are given independent nonnegative random variables
$X_1,\ldots,X_n$ with explicit finite distributions. Choose
a subset $S$ of at most $K$ items whose total cost fits a given
budget. Here $K$ is a nonnegative integer, and costs and the budget are nonnegative. Either
constraint can be omitted. The reward is
\[
 V(S)=\E\sum_{j=1}^k X_{(j)}(S),
\]
where $X_{(j)}(S)$ is the $j$th largest selected value, using
zeros beyond the end of the list. The rank $k$ lies between one
and $n$ and can be part of the input. More generally we allow
a weighted sum over all positions, with nonnegative nonincreasing
weights. In a position auction these weights represent the
attention that each slot receives. The same $S$ is used for
all realizations. The precision bounds also apply to selecting
bidders for optimal auction revenue. Appendix~\ref{sec:revenue}
gives reductions in both directions. The reduction from welfare
to revenue preserves each bidder's number of values and their
probabilities.

All numerical input, including $0<\eps<1$, is rational in
binary, of total length $I$. The output is an actual feasible
set of value at least $(1-\eps)\mathrm{OPT}$, where $\mathrm{OPT}$
denotes the largest feasible expected reward. Logarithms are
base two except for $\ln$.

\subsection{Main results}
\paragraph{Unrestricted distributions.}
Theorems~\ref{th:top-one} and~\ref{th:top-all} give deterministic
algorithms with bit time
\[
 2^{O(\eps^{-1/2}\log^{\,b}(2/\eps))}\operatorname{poly}(I)
 \quad \text{for }b=
 \begin{cases}
  1&\text{maximum},\\
  2&\text{top-$k$ sum},\\
  3&\text{position welfare}.
 \end{cases}
\]
The degree of the polynomial in $I$ is independent of $k$,
the support sizes and the accuracy. For every fixed $k$ and every fixed
$0<\delta<1/2$, a deterministic $(1-\eps)$-approximation in
time $2^{O((1/\eps)^{1/2-\delta})}\operatorname{poly}(I)$
would contradict the Satisfiability Hypothesis (SH). We use
the version excluding a fixed power saving in the exponent
for deterministic 3-SAT algorithms, specified in
Section~\ref{sec:top-three}.
The logarithmic factors remain open. The same power lower
bounds hold for randomized schemes under the randomized
hypothesis, as detailed in Section~\ref{sec:randomized}.

\paragraph{One rare outcome.} For any fixed $c>0$, if at most one atom per
item has mass below $c$, then the top-$k$ sum takes time
\[
 2^{O_c(\eps^{-1/3}\log^{5/2}(2/\eps))}\operatorname{poly}(I).
\]
Under SH no deterministic $(1-\eps)$-approximation runs in time
$2^{O((1/\eps)^{1/3-\delta})}\operatorname{poly}(I)$
for any fixed $0<\delta<1/3$, even for two outcomes per item
with rank exactly half the population. The same precision lower
bound holds for three equally likely outcomes at an input rank. The two-point examples meet the condition for
$0<c\le1/2$, and the uniform triples for $0<c\le1/3$. Compare Theorem~\ref{th:jump} with
Theorems~\ref{th:uniform} and~\ref{th:bridge}.

\paragraph{How rank and atom probabilities interact.}
The two powers above are endpoints of a continuum. Put
$D=1/\eps$. Fix nonnegative rational $a,r$ and allow ranks
$k\le D^r$. In each distribution let all but at most one atom
have probability at least $D^{-a}/128$. Theorem~\ref{th:scale}
determines the worst-case power for this family:
\[
 \boxed{\displaystyle
  \alpha(a,r)=\min\left\{\frac12,\frac{1+a}{3},a+\frac r2\right\}.}
\]
More precisely, the running time is
$2^{O(D^\alpha\log^{O(1)}(2D))}\operatorname{poly}(I)$.
For $\alpha>0$, SH rules out replacing $\alpha$ by
$\alpha-\delta$ for any fixed $0<\delta<\alpha$.
The algorithm allows both constraints. The lower bound holds
under cardinality alone for three values with item-specific
probabilities or four values with common probabilities.
Under a single budget, three values with common probabilities
suffice for any fixed upper bound greater than one on the ratio
of the largest to the smallest cost (Theorem~\ref{th:phase-budget}).

For example, take $a=1/5$. The exponent is $1/5$ for the maximum.
As the rank ceiling increases to $D^{2/5}$, the exponent rises
to $2/5$ and then stays there. The worst case ranges over
\emph{all ranks up to the ceiling}. An individual rank can
be much easier, as the additive case $k=n$ illustrates.

The formula comes from two ways to partition the value axis.
Up to logarithmic factors, one uses $D^{1/2}k^{-1/4}$ blocks
and the other uses $D^a\sqrt k$. The algorithm chooses the
smaller count. The two bounds vary in opposite directions,
so their minimum peaks near the crossing if it lies in the
allowed range, and at an endpoint otherwise.

\paragraph{Support and rank.}
How rich must the distributions be for the precision barrier
to occur? A common probability vector means that the masses in
increasing order of the values agree across items. The values
themselves may vary. With a cardinality bound alone we obtain
the classification in Table~\ref{tab:classification}. In rows with
arbitrary probabilities the support size is an upper bound.
\begin{table}[ht]
\centering\small
\caption{Top-$k$ selection under a cardinality bound alone.}
\label{tab:classification}
\medskip
\begin{tabular}{@{}llll@{}}
\toprule
Support and probabilities & $k=1$ & Fixed $k\ge2$ & Input $k$\\
\midrule
Two, common probabilities & Exact & Exact & Exact\\
Two, arbitrary probabilities & Exact & NP-hard, FPTAS & Hard\\
Three, common probabilities & Exact & Exact & Hard even if uniform\\
Three, arbitrary probabilities & Hard & Hard & Hard\\
Four, common probabilities & Hard & Hard & Hard\\
\bottomrule
\end{tabular}
\end{table}

\noindent\emph{Exact} denotes a polynomial-time algorithm. \emph{Hard}
denotes strong NP-hardness and the absence of an FPTAS unless
$\mathrm P=\mathrm{NP}$. Under SH the precision exponent is
$1/2$ in every fixed-rank cell labeled \emph{Hard}. For arbitrary two-point laws and common
three-point laws the exponent at input rank is $1/3$.
The latter bound allows arbitrarily small entries in the
common vector
(Theorem~\ref{th:roof}). The hardness examples in the table
can all use regular distributions, i.e., distributions with
nondecreasing discrete virtual values.

A common probability vector may vary from instance to instance.
For each fixed $k$, adding a budget preserves the FPTAS for
arbitrary two-point laws, with running time $(2k/\eps)^{O(k)}\operatorname{poly}(I)$. For three
values with common probabilities, even a single budget with
nearly equal costs gives the $1/2$ lower bound at fixed rank.

Sections~\ref{sec:top-three}, \ref{sec:bridge},
\ref{sec:top-four} and~\ref{sec:uniform} prove the main
lower bounds. The fixed-rank algorithms and the effect of
a budget on common probabilities appear in
Appendices~\ref{sec:top-two} and~\ref{sec:top-flow}.
Theorem~\ref{th:types} shows that even five distinct probability
vectors suffice to exclude an FPTAS for three values at fixed
rank. One vector permits exact optimization at fixed rank. Whether
two, three or four vectors suffice for the hardness result
remains open to our knowledge.

\subsection{Proof ideas}
\paragraph{Approximating the objective across thresholds.}
Integrating the expected number of values reaching a threshold,
capped at $k$, gives the objective. For the maximum we can use a
tangent in the logarithm of the probability of no exceedance.
For general weights the count law matters. We bound the change
of every item's marginal value by the change of one monotone
function of that law. Multiplying this change by the change in
mean bounds the error of a common linear score. This product
allows a square-root step in precision, even when the most
important rank varies with the threshold.

The choice of a few expensive items can change the value of
every inexpensive item. We record approximate count laws for
the whole optimum at selected thresholds. Removing one trial
from such a law recovers a marginal value for that item.
With the resulting scores we can replace the expensive part
without knowing the identities of the inexpensive items.
A small loss in this replacement buys enough slack to round
a linear program for the remaining choices.

\paragraph{When a single scan suffices.}
Only a band of width roughly $\sqrt k$ in mean count around
$k$ needs a detailed description. Within it the product bound
above costs about $\eps^{-1/2}k^{-1/4}$ intervals, up to
logarithmic factors. Alternatively there are only about
$\sqrt k$ thresholds where any selected item loses a constant
amount of probability. Once these thresholds are known, the
remaining changes occur at most once per item. A single scan
can recover the count law throughout the band from its endpoints
and the items already scanned. The two costs balance at
$k\approx\eps^{-2/3}$.

Two small masses on a common triple can require two incompatible
scan orders. In Appendix~\ref{sec:roof} we give a different
algorithm for this case under a cardinality bound alone.
We allow the counts in the two orders to be mixed separately
at each threshold and then round both orders by a single flow.
The objective is not jointly concave in the counts. We bound
the gain from mixing by extending the binomial generating
functions to real exponents and estimating the positive part
of the directional second derivative. The resulting time is
$2^{O(\eps^{-1/3}\log^{O(1)}(2/\eps))}\operatorname{poly}(I)$.

\paragraph{Encoding constraints in the expected maximum.}
For the expected maximum, the integral of a product of distribution
functions measures a loss from a fixed upper endpoint. We encode
an integer residual by the change in the logarithm of this product.
By adjusting the locations and sizes of the jumps, we make the
linear term cancel for every full selection. A quadratic penalty
remains. With a constant fraction of unsatisfied clauses it costs
$\Omega(1/n^2)$ in expected reward. Even after rational rounding the
gap persists.

One jump can encode an endpoint of an edge. With two positive
atoms and a mass at zero we can therefore enforce weighted degree
equations. Common probabilities remove the freedom to balance
these equations by changing jump sizes. For fixed rank under a
cardinality bound, guessing the largest lower endpoints leaves
two sorted lists and an exact flow formulation. A budget restores a
linear inequality, and a third positive atom permits a different
way to enforce the cancellation without costs.

\paragraph{Using random vacancies to control curvature.}
For variable rank we create a random number of vacant positions
with independent, high-valued items. Near the center of a
binomial law the penalty for each pair of ordinary successes is
nearly constant. Calibrating their individual contributions
leaves a squared error in the cumulative expected counts.
This yields hardness even when there are only two endpoints to
encode an edge, with no third outcome available. The reduction
uses $O(s)$ items encoding a formula of size $s$ and
$\Theta(s^2)$ background items. A central point probability
of order $1/s$ determines the curvature of the welfare function.
A constant fraction of violations causes a loss of $\Omega(1/s)$ in total.
Against welfare of order $s^2$ this gives the relative scale
$s^{-3}$. For two-point
laws we introduce additional items to correct the drift caused
by moving endpoints apart while preserving a common mean
on an auxiliary value scale.

\paragraph{Interpolating between the lower bounds.}
To vary the rank and the atom masses together, we use $s$
ordinary items with two positive outcomes whose probabilities
are both of order $p$. At rank of order $(sp)^2$, we obtain a relative
gap of at least order $1/(s^3p)$. Two selections with the same mean
count can differ in variance by enough to obscure this gap.
We separate the second-order contribution of each item from
the squared error in the total mean. Adjusting the locations
or probabilities of the outcomes then cancels the individual
contributions after integration.

\subsection{Related work}
Eppstein and Lueker \cite[Section~2.1]{el} proved NP-hardness
of minimizing the expected minimum over subsets even for a
common set of three values. Reflecting values about an upper
bound transfers exact hardness to the maximum. The additive
offset prevents a direct transfer of relative guarantees.
Their reduction already represents a scalar subset-sum error
by balancing two exponentials. The issue here is to encode a
linear number of constraints while giving each variable only
two positive atoms. A spacing rule cancels the first variation
simultaneously for all full selections, keeping a polynomial
gap after rounding.
A common set of values also differs from a common vector of
probabilities. Du, Srikant and Chen \cite[Algorithm~1]{du}
give an exact dynamic program covering the case of values
$\{0,v_i\}$ with a cardinality bound and $k=1$.

Chen et al.\ \cite{chen} gave a PTAS for the expected maximum
as the offline part of a bandit problem. Mehta, Nadav, Psomas
and Rubinstein \cite[extended version, p.~3]{high} also gave
an EPTAS. Their approximation hardness for an individual order
statistic concerns a different objective from the sum of the
leading values. Segev and Singla \cite[Theorem~1.2 and Section~6.2]{ss}
give an EPTAS for nonadaptive ProbeMax and state the EPTAS
for arbitrary ranks under a cardinality bound, treating small
and large ranks separately in Lemmas~6.4 and~6.5.

Liu \cite[Theorem~3.2.1]{liu-thesis} proved NP-completeness
of the decision problem for the expected maximum under one
cost budget. The thesis also asks whether nonadaptive selection
for the expected maximum admits an FPTAS
\cite[Chapter~5, Question~2]{liu-thesis}.
Segev and Singla \cite[Section~7]{ss} later asked which of several
stochastic problems admit an FPTAS.
Theorem~\ref{th:top-three} rules out an FPTAS for nonadaptive
ProbeMax even under a cardinality bound alone unless
$\mathrm P=\mathrm{NP}$.

For general position welfare Gravin, Xu and Zhou
\cite[Corollaries~1.1 and 1.2]{position} give a PTAS with a
cardinality bound and an EPTAS when the number of invitations
allowed is at least $\log n$. In this regime their stated
time is $\operatorname{poly}(n,K)+2^{O(\eps^{-8})}$.
Their analysis of the large
invitation regime motivates our completion lemma. Theorem~\ref{th:top-all}
has no lower bound on the invitation limit and also allows a
cost budget.

For top-$k$ sums Liu \cite[Theorem~4.10]{liu} gives a PTAS
for fixed-dimensional packing. For two-dimensional knapsack,
even $k=1$ admits no FPTAS unless $\mathrm P=\mathrm{NP}$ and
no EPTAS unless $\mathrm{W[1]}=\mathrm{FPT}$
\cite[Theorem~13.1 and Appendix~K]{liu}. Both reductions use
values $\{0,v_i\}$ with a common success probability.
When one of the two constraints is a cardinality bound,
Theorem~\ref{th:top-two} gives an FPTAS for every fixed rank
even with arbitrary two-point laws, and Theorem~\ref{th:top-all}
gives an EPTAS for arbitrary ranks and distributions.
Liu's large-rank algorithm \cite[Sections~9--10]{liu} also
uses concentration of the count for $k$ of order $\eps^{-2}$
or larger. Our cube-root bound for unrestricted laws already
applies from $k=\eps^{-2/3}$, where the distribution around
the cutoff still matters.

Our use of power sums builds on moment comparison for Poisson
binomial distributions \cite{dp,pbd}. Section~\ref{sec:top-law}
gives a self-contained quantitative comparison suited to
maintaining actual feasible sets. The new issue for selection
is how to coordinate many such comparisons across thresholds.

\paragraph{Organization.}
For the expected maximum, Sections~\ref{sec:top-one} and~\ref{sec:top-three} give self-contained
proofs of the upper and lower bounds. The next three
sections develop the count summaries, the completion algorithm
and the extension to position welfare. Section~\ref{sec:jump}
then gives the faster algorithm when each distribution has at
most one small atom. Its matching two-point lower bound in
Section~\ref{sec:bridge} needs only the graph constructed in
Section~\ref{sec:top-three}. Sections~\ref{sec:top-four}
and~\ref{sec:uniform} treat common probability vectors.
Section~\ref{sec:scale} combines these tools to prove the joint law.
Appendix~\ref{sec:roof} gives the input-rank upper bound for a
common triple. The other appendices complete the classification
and treat auction revenue and independent arrival times.

\section{The expected maximum}\label{sec:top-one}

Let $X_1,\ldots,X_n$ be independent nonnegative random variables
with explicitly listed finite distributions. Before seeing any
realizations, choose a set $S$ with $|S|\le K$ and total cost
at most a given budget. Here $K$ is a nonnegative integer.
Costs and the budget are nonnegative.
Either constraint may be omitted. All values, probabilities, costs,
the budget and $0<\eps<1$ are rational in binary. Write $I$ for
the input bit length and use base-two logarithms except for $\ln$.
For the expected sum of the largest $k$ selected values, padding
with zeros, the case $k=1$ is nonadaptive ProbeMax. In this section
write $R(S)=\E\max_{i\in S}X_i$, with $R(\varnothing)=0$, and
$\mathrm{OPT}=\max_S R(S)$ over feasible sets.

\begin{theorem}\label{th:top-one}
A deterministic algorithm returns a feasible set of expected
maximum at least $(1-\eps)\mathrm{OPT}$ in bit time
\[
  2^{O(\eps^{-1/2}\log(2/\eps))}\operatorname{poly}(I).
\]
\end{theorem}

\begin{proof}
Write $F_i(t)=\Pr(X_i\le t)$ and
$p_S(t)=1-\prod_{i\in S}F_i(t)$. We approximate the integral
of $p_S$ by scoring each item separately. To control the error
we constrain the probabilities at both ends of a small number
of intervals guessed from an optimal solution.

\paragraph{Scale and tail.}
Discard individually infeasible items. Return the empty set if
none remain or the largest remaining mean $B_0$ is zero.
Since $B_0\le\mathrm{OPT}\le nB_0$, try
$B=2^jB_0$ for $0\le j\le\lfloor\log n\rfloor$.
Analyze a guess with $B\le\mathrm{OPT}<2B$.
Set $N=\lceil16/\sqrt{\eps}\rceil$, $h=1/N$, $\tau=h^4$,
$U=B/h^2$ and $\Delta=Bh^2$. For every feasible set,
\[
 0\le\int_0^U p_S(t)\,\dd t-
 \Delta\sum_{j=1}^{N^4}p_S(j\Delta)\le\Delta
\]
by monotonicity. Above $U$ we have $p_S(t)\le 2h^2$ by Markov's
inequality. The union bound and independence give
\[
 p_S(t)\le\sum_{i\in S}(1-F_i(t))
 \le-\ln(1-p_S(t))\le(1+4h^2)p_S(t).
\]
Thus we can score the tail by the additive quantity
$\sum_{i\in S}\E(X_i-U)_+$ with overestimate at most
$4h^2\mathrm{OPT}$.

\paragraph{Guessing probability intervals.}
Sort the distinct numbers $j^2h^2$ and $1-j^2h^2$,
$0\le j\le N$. Consecutive numbers define closed intervals
$[l,u]$, with ties assigned consistently to one interval.
Guess the number of grid points $j\Delta$ in each interval
of probabilities for an optimal set. These counts sum to $N^4$,
so there are at most $(N^4+1)^{2N+2}$ guesses. As $p_S$ is
nonincreasing, the counts specify consecutive blocks of grid
points in descending probability order. In each nonempty block
we monitor only its first and last points. We will admit the
optimum for the correct guess and ensure that every admitted
set satisfies throughout each block
\begin{equation}\label{eq:top-one-1}
 l-\tau\le p_S(j\Delta)\le q,\qquad q=\min(1,u+\tau).
\end{equation}
This follows from the endpoint inequalities even when consecutive
grid points straddle many probability intervals.

\paragraph{An additive tangent.}
For $q<1$ the tangent to $1-e^{-y}$ at $y=-\ln(1-q)$,
evaluated at $y=-\ln(1-p)$, is
\[
 L_q(p)=q+(1-q)\ln(1-q)+(1-q)y .
\]
Use $L_1(p)=1$ even at $p=1$. For $p$ satisfying \eqref{eq:top-one-1},
\begin{equation}\label{eq:top-one-2}
 0\le L_q(p)-p
 \le 2(\sqrt{1-p}-\sqrt{1-q})^2
 \le 40(h^2p+h^4).
\end{equation}
Indeed, writing $a=\sqrt{1-q}\le b=\sqrt{1-p}$, the gap is
$b^2-a^2+2a^2\ln(a/b)$. For $a>0$ use
$\ln(b/a)\ge 2(b-a)/(b+a)$, obtained by differentiation,
which bounds the gap by $(b-a)^2(b+3a)/(b+a)$. For $a=0$ the gap is $b^2$.
For $p\le1/2$ the grid gives $\sqrt u\le\sqrt l+h$, hence
$q-p\le 2h\sqrt p+2h^2$ using $l\le p+\tau$ and $h\le1/16$.
Divide by $a+b\ge1/\sqrt2$. For $p>1/2$ the complementary grid
gives $b-a\le h+2\sqrt\tau$. This proves \eqref{eq:top-one-2}.

At any point with $q<1$ exclude items having $F_i(j\Delta)=0$,
as required by \eqref{eq:top-one-1}. At points with $q=1$ no logarithm is needed.
The tangent sum times $\Delta$ plus the additive tail is therefore
a constant depending on the guess plus $\sum_{i\in S}w_i$, where
\[
 w_i=\E(X_i-U)_+
 +\Delta\sum_{j:\,q_j<1}(1-q_j)(-\ln F_i(j\Delta))
\]
and $q_j$ denotes the block's $q$. Call this total including the
constant $G(S)$. Since $\Delta\sum_j p_S(j\Delta)\le R(S)$ and
$h^4U=h^2B$, every feasible set satisfying \eqref{eq:top-one-1} obeys
\begin{equation}\label{eq:top-one-3}
 R(S)-h^2B\le G(S)\le R(S)+84h^2\mathrm{OPT}.
\end{equation}

\paragraph{Binary scores.}
Put $\xi=h^2B/n$. Compute nonnegative integer scores $s_i$
with $0\le w_i-\xi s_i\le2\xi$ by approximating each negative
logarithm from below within $h^4/n$, then dividing the resulting
weight by $\xi$ and taking the floor. The logarithm errors cost
at most $Uh^4/n=\xi$ per item. For an explicit rational $F>0$
write $1/F=2^a z$, $1\le z<2$. Here $a=O(I)$ for any positive
input CDF value. Evaluate $a\ln 2+\ln z$ using the first
$O(\log((a+2)n/h^4))$ terms of
\[
 \ln x=2\sum_{j\ge0}\frac{((x-1)/(x+1))^{2j+1}}{2j+1},
 \qquad 1\le x\le2.
\]
For $x>1$ the ratio of successive terms is at most $1/9$, so rational
partial sums suffice. All guesses have $B\ge B_0$, hence
$w_i\le B+O(I)U$ and the total integer score is polynomial
in $I,N$. No comparison of exact logarithmic sums is needed.

\paragraph{Simultaneous budget and cardinality.}
Use a balanced binary tree on the items of height at most
$H=\lceil\log n\rceil$. A state records cardinality, total
integer score and a rounded probability at each monitored point.
Keep a minimum-cost witness per state and discard violations of
either constraint. Leaves try absence and, when allowed, presence.
Internal nodes try all pairs of child states, adding counts,
scores and costs. Merge each probability coordinate by
$f(a,b)=a+b-ab$, exact for independent disjoint groups.
At leaves and after each merge round down to zero or the largest
grid value at most the argument, using
\[
 \beta(1+\rho)^j\le1,\quad j\ge0,\qquad
 \beta=\tau/(4n),\qquad \rho=\tau/(4(H+1)).
\]
The resulting label depends only on child labels. Thus by
induction every feasible set avoiding excluded items has a root witness of the same
state and no greater cost, even after all minimum-cost choices.

For every set, each root coordinate $\widehat p$ satisfies
$p-\tau\le\widehat p\le p$ for its true probability $p$.
Indeed rounding $x$ gives at least $(1-\rho)x-\beta$.
The merge is monotone, is 1-Lipschitz in each argument and
satisfies $f(ca,cb)\ge c f(a,b)$ for $0\le c\le1$.
Consequently a subtree of height $j$ with $v$ nodes gives at
least $(1-\rho)^{j+1}p-v\beta$ by induction, with $v<2n$.
Require $l-\tau\le\widehat p\le u$ at each monitored point.
This accepts the optimal set's state for the correct guess
and implies \eqref{eq:top-one-1} for every accepted witness.

Take a highest-score accepted witness, skipping empty runs.
For the correct guesses its $G$ is at least the optimum set's
$G$ minus $2n\xi$. By \eqref{eq:top-one-3} its expected maximum is at least
$(1-87h^2)\mathrm{OPT}\ge(1-\eps)\mathrm{OPT}$.
Return the best actual witness across guesses, evaluating
$R$ exactly by summing the survival integral between successive
support values using rational products.

\paragraph{Bit complexity.}
Each of $O(N)$ monitored coordinates has
$O(1+\rho^{-1}\log(1/\beta))$ possible labels.
The powers defining them have polynomial bit length in $I,N$,
as do all costs, rational partial sums and exact evaluations.
Including guesses, state pairs and the two integer coordinates,
the time is bounded by
\[
 N^{O(N)}(1+\log n)^{O(N)}\operatorname{poly}(I).
\]
Maximizing $(1+t)^{O(N)}2^{-t}$ for $t\ge0$ absorbs the
middle factor into $nN^{O(N)}$, proving the bound.
\end{proof}

\section{Three values suffice for hardness}\label{sec:top-three}

\begin{theorem}\label{th:top-three}
For each fixed $k\ge1$, maximizing the expected top-$k$ sum
under a cardinality bound is strongly NP-hard and has no FPTAS
unless $\mathrm P=\mathrm{NP}$. Under the Satisfiability Hypothesis,
for every fixed $0<\delta<1/2$ it has no deterministic
$(1-\eps)$-approximation in time
\[
 2^{O((1/\eps)^{1/2-\delta})}\operatorname{poly}(I).
\]
These conclusions hold with at most three values per variable,
all in $[0,1]$, with a common polynomially bounded denominator
for probabilities and another for values. The distributions can
all be regular. Except for $k-1$ constants, every variable has
two positive atoms of probability $\Theta(1/n)$ each, with
the remaining mass at zero.
\end{theorem}

We first encode a system of sparse integer equations. There
will be an item for each edge of a graph, with contributions
one and three to its two endpoints. We realize these two
contributions by the two positive atoms of a single random
variable. The lengths of the intervals between atoms are
chosen so that the linear change in expected maximum cancels
for \emph{every} set of the required size. The residual loss
measures the sum of squares of the equation errors.

\subsection{From clauses to two entries per column}

Start with a formula on $M$ nonempty clauses of width at most
three, with no unused variables and at most $B$ occurrences of
each variable, for a fixed constant $B$. We explain the hardness
assumptions at the end. In addition to exact satisfiability
we track a gap: if every assignment violates at least $u$
clauses, we will force a loss proportional to $u$.

\paragraph{Options of total weight three.}
Use a distinct Boolean copy for each literal occurrence and
connect the copies of each variable occurring at least twice
in a directed cycle. For each copy make a pair of options
(true and false). Give each clause two further pairs, each
representing a slack bit. Let $K$ be the number of pairs.
Use the following coordinates in the option vectors, adding
unit entries as indicated.
\begin{itemize}
\item Each pair has a coordinate of target one, hit by both options.
\item Each arc has a coordinate of target one, hit by the true
option of its tail and the false option of its head.
\item Each clause has a coordinate of target three, hit by the
options making its literals true and by the two options setting
its slack bits to one.
\end{itemize}
Each option contributes at most three units. Complete each
vector to total three by a single extra coordinate. Complete
the target to total $3K$ in the same coordinate. Its required
entry is $3K-K-L-3M\ge0$ for $L$ arcs, since the number of
occurrences is $K-2M\ge L$.
A satisfying assignment selects one option per pair and fills
the clause deficits with slack bits, giving an exact solution.

For \emph{any} subset of the $2K$ options let $r$ be its
coordinate residual vector, selected sum minus target. Repair
all pairs with zero or two selections to one selection each.
The number of changes is at most the pair part of $\|r\|_1$.
Each affects at most one arc and one clause. Thus the number
of inconsistent arcs plus the number of false clauses under
these copy values is at most $2\|r\|_1$. Every nonconstant
cycle has an inconsistent arc. Making such cycles constant
can spoil at most $B$ clauses per cycle. In particular
$u\le 2B\|r\|_1$.

\paragraph{Two endpoints.}
Introduce a vertex for each option, a vertex for each
coordinate, and one common vertex. For each of the three units
of an option create a separate edge supplying one to the
option vertex and three to that unit's coordinate vertex.
Also give each option an alternative edge supplying three to
its own vertex and one to the common vertex. The targets are
three per option vertex, three times the old coordinate targets,
and $K$ at the common vertex. Thus there are $8K$ edges and
$H=\Theta(K)$ vertices, with total target $16K$.
An exact solution of the preceding system uses $K$ options,
so take their unit edges and the alternative edges of all
other options. This meets every target with $4K$ edges.

Conversely, take any $4K$ edges. Write $a_{ij}$ for the
contribution of edge $i$ at vertex $j$, $b_j$ for the target,
and $r'_j=\sum_{i\in S}a_{ij}-b_j$ for the residuals.
Every option vertex meeting its target uses precisely the
three unit edges or just the alternative. Repair every failing
option vertex to the alternative. This changes the coordinate-vertex
vector by at most nine per repair in $\ell_1$.
After repair the coordinate residuals are three times the
residuals of an option subset. Hence
\[
 3\|r\|_1\le 9\|r'\|_1,\qquad
 \sum_j(r'_j)^2\ge\|r'\|_1\ge u/(6B).
\]
The repair need not preserve the cardinality, which is why
the first estimate was proved for arbitrary option subsets.

\subsection{Balancing the first variation}

We give the ideal real-valued construction first. Let
$L=101H$, $l_j=100H+j$ for $1\le j\le H$, and
$\theta=1/(32K)$. Index intervals by $a=0,\ldots,L-1$.
For edge $i$ and for the target define
\[
 x_{ia}=\theta\sum_{j:l_j>a} a_{ij}\frac{L}{l_j},
 \qquad y_a=\theta\sum_{j:l_j>a} b_j\frac{L}{l_j}.
\]
Take $t_0=0$ and
$t_{a+1}=t_a+e^{y_a}/(4L)$.
For each independent variable $X_i$, its distribution function
on $[t_a,t_{a+1})$ is $e^{-x_{ia}}$, zero below zero and
one from $t_L$ onwards. Each is a probability distribution:
the $x_{ia}$ decrease at exactly the two endpoint indices
(including a possible drop to zero at $L$).
All $y_a$ and all sums $x_a=\sum_{i\in S}x_{ia}$ for
$|S|=4K$ are in $[0,1]$ since the total contribution is
$16K$ and $L/l_j\le1.01$. In particular $t_L\le e/4<1$.
Both positive masses are $\Theta(1/K)$ by the mean value
theorem.

Integrating the product of the CDFs, with $V(S)=\E\max_{i\in S}X_i$
and $V_*=t_L-1/4$, gives
\[
 V_*-V(S)=\frac1{4L}\sum_{a=0}^{L-1}(e^{-z_a}-1),\qquad
 z_a=x_a-y_a.
\]
The choice of $L/l_j$ compensates for the number of preceding
intervals. Indeed
$\sum_a z_a=\theta L\sum_j r'_j=0$
for \emph{every} selection of $4K$ edges. On $[-1,1]$ the
second derivative of $e^{-z}$ is at least $1/e$. Extending
$z_L=0$, we have
$z_{l_j-1}-z_{l_j}=\theta(L/l_j)r'_j$.
Consequently
\[
 V_*-V(S)
 \ge \frac1{8eL}\sum_a z_a^2
 \ge \frac{\theta^2}{32eL}\sum_j(r'_j)^2
 \ge \frac{\theta^2 u}{576 BL}.
\]
The middle inequality follows by summing squared consecutive
differences. Exact matches attain $V_*$. Monotonicity allows
us to fill the entire capacity before using this argument.

\paragraph{Regularity and rounding.}
For support $0<v<w$ in addition to zero, with masses
$p_0,p_1,p_2$, the discrete virtual values are
$-v(p_1+p_2)/p_0$, $v-(w-v)p_2/p_1$, and $w$.
Their monotonicity is the usual discrete regularity condition,
equivalently concavity of the polygonal revenue curve in sale
probability. Here $v\ge100H/(4L)$, $w-v\le eH/(4L)$, and
$p_2/p_1\le 3.03 e$ by the bounds on the exponents.
Thus the middle virtual value is positive with room to spare.

Assume either that the formula is satisfiable or that at least
$u_0$ clauses must be violated. Put
\[
 g=\frac{\theta^2 u_0}{576 BL},\qquad n=8K+k-1.
\]
All positive values can be placed on a common grid of mesh
at most $g/1000$, and both positive probabilities on a common
grid of mesh at most $g/(1000n)$, with at most twice the
indicated meshes of error per number. Assign residual probability
to zero. The exponentials have rational arguments of magnitude
at most one, so Taylor series through $O(\log(n/g))$ terms
with a sufficiently large absolute constant suffice before
rounding. For probabilities compute each of the two exponential
terms in a jump to absolute accuracy $g/(4000n)$ before grid
rounding. Compute the $t_a$ by evaluating the exponential in
each increment with absolute error at most $g/1000$ before
division by $4L$. Use the same approximation at each occurrence
of a given support point. For large $M$ these perturbations
preserve the two distinct positive atoms, their probability
orders, the range and regularity, since the original spacing
is at least $1/(4L)$ and $g=O(K^{-2})$.
On a common outcome the change of the maximum is at most
$2g/1000$. The union bound on coupling failures adds at most
$4g/1000$, so the expectation changes by less than $g/50$
uniformly over selections. Also approximate $V_*$ to $g/50$.
All arithmetic uses polynomially many bits. With $u_0=1$
or a fixed positive rational fraction of $M$ the two common denominators
are polynomial in $M$, choosing the grids dyadic.

\paragraph{Other ranks and the source problem.}
For fixed $k>1$ add $k-1$ variables identically one and raise
the capacity to $4K+k-1$. Filling the capacity and exchanging
in the constants cannot decrease the sum of the top $k$ values
on any realization. Afterward the objective is $k-1$ plus
the expected maximum of $4K$ ordinary variables. Set
$n=8K+k-1$ and $\eps=g/(4k)$. Since the objective is at most
$k$, exact evaluation of a returned set after these exchanges,
compared to the approximate value of $k-1+V_*-g/2$, distinguishes
the cases even with all rounding errors. The atomic probabilities
and values have polynomially bounded numerators and denominators.
The decision threshold can be put on a grid of the same order.
Scaling values and the threshold to integers and listing each
variable by equally likely outcomes therefore gives a polynomial
size reduction even with unary numerical parameters.

For NP-hardness take $u_0=1$. For the time statement we use
the Satisfiability Hypothesis (SH) in its size formulation:
for every fixed $\alpha>0$ there is no deterministic
$2^{O(s^{1-\alpha})}$ algorithm for 3-SAT on $s$ variables plus
clauses \cite[Corollary 2.3 and Theorem 2.4]{sh}.
By \cite[Corollary 5.1]{sh} this also excludes distinguishing
satisfiable formulas from those with a constant fraction of
violated clauses in $2^{O(M^{1-\alpha})}$ time for $M$ clauses.
Both source problems allow bounded occurrences, as follows.
For a variable appearing $b$ times, use an explicit constant-degree
expander on between $b$ and $C b$ vertices with edge expansion
at least one \cite[Lemma 2.2]{hrt}. Give a different copy to
each occurrence and enforce equality on each edge by two
binary clauses. This uses linear size and bounded occurrences.
Rounding to the majority changes at most as many occurrence
values as there are violated edge equalities. Hence the
minimum number of original violations is no larger than
the total number of violations before rounding, preserving
a constant gap up to a constant factor in the denominator.
Use a fixed rational fraction below this guaranteed gap for $u_0/M$.
This argument also gives the ordinary bounded-occurrence
reduction without a gap assumption.

We have $K=\Theta(M)$, so $g=\Theta(M^{-3})$ in the ordinary
case and $g=\Theta(M^{-2})$ in the gap case. The former proves
strong NP-hardness and rules out an FPTAS unless $\mathrm P=\mathrm{NP}$.
In the latter case the proposed time bound would give
$2^{O(M^{1-2\delta})}\operatorname{poly}(M)$ time, contradicting
the stated consequence of SH. This proves Theorem~\ref{th:top-three}.

\section{An additive description at one threshold}\label{sec:top-law}

At a fixed threshold $t$, put $p_i=\Pr(X_i\ge t)$ and let
$N$ count the selected items reaching $t$. We want to compare two selections without
retaining their lists of probabilities. We therefore summarize
each list by sums of functions of its entries. These summaries
add when disjoint selections are merged. Their dimension is
independent of the objective and the number of trials.

\begin{lemma}\label{lem:top-law}
Let $0<h\le 1/2$ be the reciprocal of an integer, put
$d_0=\lceil\log_2(1/h)\rceil$ and $L=1024d_0$.
There are $2L+2$ rational features in $[0,1]$ per rational
probability, including the probability itself. Let $N,N'$ be
sums of independent Bernoulli trials from two finite lists,
possibly of different lengths. If $\mu=\E N\le h^{-10}$ and
corresponding feature sums differ by at most $h^{4096}$, then
\[
 \TV(\mathcal L(N),\mathcal L(N'))\le h^{50}.
\]
Moreover $|\E\min(k,N)-\E\min(k,N')|\le h^{50}$ for every
positive integer $k$. The features can be computed exactly in bit time polynomial
in the input length $I$ and $\log(1/h)$.
\end{lemma}

\begin{proof}
Use $p$, $\mathbf 1_{\{p>1/2\}}$, and the powers of orders
$1,\ldots,L$ of each of
\[
 a=p\mathbf 1_{\{p\le1/2\}},\qquad
 b=(1-p)\mathbf 1_{\{p>1/2\}} .
\]
All powers have polynomial bit length. The second feature sum
is an integer $c$ and agrees exactly. The count has the law of
$c+U-V$, where $U,V$ are independent Bernoulli sums with
parameters $a_i,b_i$, respectively. The same holds for the
second list. We compare the characteristic functions of the two $U$ sums
and of the two $V$ sums separately.

Write $q_i$ for the parameters of either such sum on the first
list, $s_j=\sum_i q_i^j$, and use primes for the second list.
Thus $q_i,q'_i\in[0,1/2]$, $s_1\le h^{-10}$,
$s'_1\le h^{-11}$ and $|s_j-s'_j|\le\eta=h^{4096}$
for $1\le j\le L$. Set
\[
 F(w)=\prod_i(1+q_iw),\qquad
 P(w)=\sum_{j=1}^L(-1)^{j-1}s_j w^j/j
\]
and denote the corresponding second polynomials by
$\widetilde F,\widetilde P$. We show that on $w=e^{i\theta}-1$
the two products differ by at most $h^{90}$.

For $|w|\le3/2$, take the logarithms defined by the series at
zero. Since $s_j\le 2^{1-j}s_1$, the error in each truncated
logarithm is at most $8h^{-11}(3/4)^L$. Also
$|P-\widetilde P|\le 2^{L+1}\eta$. The total log discrepancy is
below $h^{100}$, using $\log_2(1/h)\le d_0\le2\log_2(1/h)$.
On the characteristic circle both products have modulus at
most one, so exponentiation along the segment between their
logarithms preserves this bound on the difference.

For $|w|>3/2$ on that circle, first suppose
$\max(s_1,s'_1)>128d_0$. Both means are at least $127d_0$.
The identity $|1+qw|^2=1-q(1-q)|w|^2$ gives
\[
 |F(w)|\le \exp(-s_1|w|^2/4)\le \exp(-9\cdot127d_0/16)
\]
and the same estimate holds for $\widetilde F$. Their sum
of moduli is below $h^{90}$.

It remains to handle $\max(s_1,s'_1)\le128d_0$.
On $|w|=1$ the two truncated logarithms differ by at most
$L\eta$ and each has modulus at most $256d_0$, by summing
the geometric majorant. The coefficients of $F$ through
degree $L$ agree with those of $\exp P$, and likewise for
the second list. Cauchy's estimate on this unit circle
therefore bounds the difference of each such coefficient by
$L\eta\exp(256d_0)$. At $|w|\le2$ their combined contribution
is at most $2^{L+1}L\eta\exp(256d_0)\le h^{100}$.
The remaining terms of each product have absolute sum at most
\[
 \sum_{j>L}\frac{(256d_0)^j}{j!}
 \le 2(e/4)^{L+1}\le h^{100},
\]
by the elementary symmetric function bound. This completes
the uniform characteristic function estimate.

The full characteristic functions for $N,N'$ thus differ by at
most $2h^{90}$, since the shift is common and the other factors
have modulus at most one. Fourier inversion gives the same
bound for every point probability difference. For either full
count $Y$, we have $\E Y\le h^{-11}$ by the mean feature, so
\[
 \E[Y\mathbf 1_{\{Y>h^{-14}\}}]
 \le 2^{-h^{-14}}\E[Y2^Y]
 \le 2^{-h^{-14}}\,2h^{-11}\exp(h^{-11})\le h^{90}.
\]
The middle inequality follows by differentiating the generating
product at two. In particular, writing $P_j=\Pr(N=j)$ and
$P'_j=\Pr(N'=j)$, we obtain
\[
 \sum_{j\ge0}(1+j)|P_j-P'_j|
 \le 2(1+h^{-14})^2h^{90}+4h^{90}\le h^{50}.
\]
This proves the lemma and also controls truncated expectations
uniformly in the truncation level.
\end{proof}

\paragraph{Interface for merging lists.}
All coordinates add, and each is at most twice the mean
coordinate, even before summing. In particular no separate
histogram of probabilities near $1/2$ is required. For any
positive integer $k$, the weighted estimate above gives
$|\E\min(k,N)-\E\min(k,N')|\le h^{50}$.

Here is one optional pruning rule for a binary tree on $n$
items of height $H=\lceil\log_2 n\rceil$. Use
$\rho=h^{4120}/(H+1)$. For each coordinate of an actual
partial selection use one cell $[0,\rho/n)$ and successive
half-open intervals from $\rho/n$ with endpoint ratio $1+\rho$.
Within an otherwise identical state (including cardinality
when needed), keep a cheapest actual witness per cell vector.
Always merge the exact sums of the witnesses. If a target has
coordinate $y$, its representative after $j$ pruning levels
has coordinate $\widehat y$ satisfying
\[
 |\widehat y-y|\le ((1+\rho)^j-1)(y+u/n),
\]
where $u$ is the number of leaves below the node. Indeed the
child bounds add, and one pruning changes a candidate sum $z$
by at most $\rho(z+1/n)$. Starting with exact leaves before
pruning gives the claim by induction. Costs never increase
relative to the target. For a target of mean at most $h^{-10}$,
at the root the bound is at most
$2h^{4120}(2h^{-10}+1)<h^{4096}$. This argument does not
require the final witness itself to satisfy the mean cutoff.
Each coordinate uses $O(1+\rho^{-1}\log(2n^2/\rho))$ cells,
since no sum exceeds $n$. The rational endpoints can be generated
by repeated multiplication in bit time polynomial in $I$ and
$1/h$. The number of cell vectors at one threshold is
$2^{O(d_0^2)}\operatorname{poly}(n)$, using
$(1+\log_2 n)^{O(d_0)}\le n\,2^{O(d_0\log(2+d_0))}$.

\section{Completing a fixed selection with budget slack}\label{sec:top-large}

We use the threshold split of Gravin, Xu and Zhou
\cite[Claim~4.3 and Algorithm~1]{position}. They fix a small set
of bidders, use the total mean at low thresholds, and condition on
the fixed count before applying a Poisson approximation at high
thresholds. We use their split with an arbitrary background set.
At high thresholds we concentrate the remaining success probabilities
up to a common cap. This gives a rational piecewise linear objective
directly. We round deterministically in cost order to accommodate
the budget.

\begin{lemma}\label{lem:top-large}
Let $A$ be a fixed set and $R$ a disjoint set of candidates with
nonnegative costs. Write $c(S)=\sum_{i\in S}c_i$ and
$C=\max(\{0\}\cup\{c_i:i\in R\})$. Impose a total budget $B_c$
and a total cardinality bound $K$. Let $V(S)$ denote expected
position welfare with $1=w_1\ge\cdots\ge w_n\ge0$.
For $0<\delta<1$ with integer reciprocal put $q=\delta^{-3}$.
There is a deterministic algorithm taking $\operatorname{poly}(I)$
bit time that returns a feasible completion $A\cup S$, $S\subseteq R$,
or reports failure. If any $F\subseteq R$ satisfies
\[
 |A|+|F|+q+1\le K,\qquad
 c(A)+c(F)+(q+1)C\le B_c,
\]
the algorithm succeeds and, simultaneously for every such $F$,
\[
 V(A\cup S)\ge (1-\delta)V(A\cup F).
\]
Here $\delta$ is included in the input if supplied separately.
\end{lemma}

\begin{proof}
If $A$ is infeasible, report failure. If $|R|\le q$, take all
candidates if feasible and report failure otherwise. This suffices
by monotonicity and the slack assumptions. Henceforth $q<|R|\le n$.

\paragraph{Fixing candidates.}
Write $p_i(t)=\Pr(X_i\ge t)$. For each $i\in R$ let $u_i$ be
the largest support value with $p_i(u_i)\ge\delta$.
Take the $q$ largest $u_i$ in $R$, breaking ties arbitrarily,
and call their index set $H$ and their smallest value $\eta$.
Thus
\[
 \sum_{i\in H}p_i(t)\ge q\delta=\delta^{-2}
 \quad(0\le t\le\eta),\qquad
 p_i(t)<\delta\quad(i\in R\setminus H,\ t>\eta).
\]
This is the small bidder set construction of \cite[Claim~4.3]{position};
the use of support values handles atoms at $\eta$.

Put $D=A\cup H$ and $T=R\setminus H$. Use the polytope
\[
 0\le x_i\le1\ (i\in T),\qquad
 \sum_{i\in T}x_i\le K-|D|,\qquad
 \sum_{i\in T}c_ix_i\le B_c-c(D)-C.
\]
Report failure if it is empty. For every comparator in the lemma,
the indicator of $F\setminus H$ belongs to this polytope and its
union with $D$ contains $A\cup F$.

\paragraph{One threshold.}
Let $\Phi(x)$ be the true expected welfare when we keep $D$
and independently include each $i\in T$ with probability $x_i$,
independently of the values. Extend $W(s)=\sum_{j=1}^s w_j$
from integers by linear interpolation, with $W(0)=0$.
At threshold $t$ write $Z$ for the count in $D$ reaching $t$,
$a_i=x_ip_i(t)$ for $i\in T$, and $Y$ for a sum of independent
Bernoulli variables with parameters $a_i$, independent of $Z$.
Then $\Phi(x)=\int_0^\infty f_t(x)\,\dd t$ with
$f_t(x)=\E W(Z+Y)$. We construct a concave piecewise linear
function $g_t$ satisfying
\begin{equation}\label{eq:top-large-sandwich}
 (1-\delta)g_t(x)\le f_t(x)\le g_t(x).
\end{equation}

For $t\le\eta$ take $g_t(x)=W(\mu)$ with
$\mu=\E Z+\sum_{i\in T}a_i\ge\delta^{-2}$.
Concavity gives the upper bound. Since
$W(s)\ge W(\mu)\min(1,s/\mu)$ and $\Var(Z+Y)\le\mu$,
\[
 f_t(x)\ge W(\mu)\left(1-\frac{\E|Z+Y-\mu|}{\mu}\right)
 \ge (1-\delta)W(\mu).
\]

For $t>\eta$ put $\lambda=\sum_{i\in T}a_i$.
On $[0,|T|\delta]$ interpolate linearly between the values
\[
 G_j=\E W(Z+U_j),\qquad U_j\sim\operatorname{Bin}(j,\delta),
 \qquad 0\le j\le |T|,
\]
at the knots $j\delta$, taking $U_j$ independent of $Z$.
Evaluate this interpolant at $\lambda$ to obtain $g_t(x)$.
The successive slopes $\E w_{1+Z+U_j}$ for $j<|T|$ are
nonincreasing by coupling the $U_j$ as partial sums.
Equivalently, the interpolant uses as many parameters $\delta$
as possible, one residual parameter if needed, and zeros elsewhere.

To see the upper bound in \eqref{eq:top-large-sandwich}, hold
the sum of two parameters $a,b$ fixed. Conditional on the count
$s$ from all other trials, the only varying term in the expectation
is
\[
 ab\bigl(W(s+2)-2W(s+1)+W(s)\bigr).
\]
Moving the pair to an endpoint of its feasible segment in
$[0,\delta]^2$ strictly decreases the product and can only increase the
expectation. Repeating on pairs strictly inside the interval
gives the interpolant.

For the reverse bound extend $W$ constantly beyond $n$.
For any list of parameters $b_i\in[0,\delta]$ summing to
$\lambda$, let $L$ be its independent Bernoulli count and
$P_i$ independent Poisson variables of means $b_i$, all
independent of $Z$. We claim that
\[
 (1-\delta)\E W(Z+L)
 \le \E W\left(Z+\sum_i P_i\right)
 \le \E W(Z+L).
\]
For the upper bound replace one Poisson variable at a time by
a Bernoulli variable of the same mean, using conditional Jensen
and linearity of $W$ between consecutive integers.
For the lower bound the indicators of $P_i\ge1$ have probabilities
$1-e^{-b_i}\ge(1-\delta)b_i$. They therefore dominate independent
thinning of the Bernoulli successes with retention $1-\delta$.
Given $Z$ and $L$, the chord from $Z$ to $Z+L$ bounds the
expected thinned welfare below by
$\delta W(Z)+(1-\delta)W(Z+L)$.
The middle expectation depends on the parameters only through
$\lambda$. Applying the lower bound to the concentrated list
and the upper bound to the original list proves
\eqref{eq:top-large-sandwich}.

\paragraph{Linear program.}
Integrate $g_t$ to obtain $\Psi(x)$. On each interval between
successive distinct support values, starting at zero, use its
length and the function at its right endpoint. This is exact
because the tails use $\ge$ and $\eta$ is a support value.
For each interval introduce one variable bounded above by every
extended affine piece of its concave function, using an equality
for a constant function. Maximize their length-weighted sum over
the polytope above. For an optimum $x^*$ and any comparator $F$,
\[
 \Phi(x^*)\ge(1-\delta)\Psi(x^*)
 \ge(1-\delta)\Phi(\mathbf 1_{F\setminus H})
 \ge(1-\delta)V(A\cup F).
\]

\paragraph{Rounding in cost order.}
Order $T$ by nonincreasing cost. While two fractional entries
remain, take the first two and move along their difference
direction, preserving their sum, to whichever endpoint of the
box segment has larger $\Phi$. For every realization the marginal
gain at each threshold is a nonincreasing function of the count.
Thus welfare is submodular, and its multilinear extension $\Phi$
has nonpositive mixed second derivatives and zero pure second
derivatives. It is convex along the chosen segment, so no step
decreases $\Phi$. Round a final fractional entry up, if present.
The cardinality is at most $K$ because the residual bound is integral.

For each prefix its sum is unchanged until at most one fractional
entry remains in it. Thereafter only that entry can change in the
prefix. Hence every final prefix sum exceeds its initial value
by at most one. Writing the ordered costs as $c_1\ge\cdots\ge c_m$
with $m=|T|$ and $c_{m+1}=0$, the cost increase is at most
$\sum_{j=1}^m(c_j-c_{j+1})\le C$ by summation by parts.
This uses precisely the reserve in the linear program.

\paragraph{Bit complexity.}
There are at most as many intervals as input support entries
and $O(n)$ pieces per interval. The law of $Z$ and the knot
values follow by successive Bernoulli convolutions. Products of
input denominators and at most $n$ copies of the denominator of
$\delta$ suffice for the count laws. Thus the rational linear
program has polynomial encoding length and admits a polynomial
bit time solution of polynomial encoding length. During rounding,
a common denominator of the initial coordinates still suffices:
each new fractional entry is a pair sum minus an integer.
The same count convolutions with parameters $x_ip_i(t)$ evaluate
both endpoints exactly in polynomial bit time. At most $n$ steps
are needed.
\end{proof}

\section{From one rank to position welfare}\label{sec:positions}

For nonincreasing binary rational weights $w_1\ge\cdots\ge w_n\ge0$ put
\[
 V(S)=\E\sum_{j=1}^n w_j X_{(j)}(S).
\]
We may assume $w_1=1$ by scaling, since all zero weights are
trivial. Set $w_{n+1}=0$, $\alpha_k=w_k-w_{k+1}$ and write
\[
 W(x)=\sum_{k=1}^n\alpha_k\min(x,k),\qquad x\ge0.
\]
This is the linear interpolation of the partial sums of the
weights, constant after $n$. The $\alpha_k$ sum to one.

\begin{theorem}\label{th:top-all}
Under a cardinality bound and one cost budget, a deterministic
algorithm finds a feasible set of expected position welfare at least
$(1-\eps)\mathrm{OPT}$ in bit time
\[
 2^{O(\eps^{-1/2}\log^{3}(2/\eps))}\operatorname{poly}(I).
\]
For the sum of the largest $k$ values, with $k$ part of the input,
the power of the logarithm drops to two.
\end{theorem}

The expensive items pose a problem for the completion algorithm
of Lemma~\ref{lem:top-large}. We need to replace them by a cheaper
or equally costly set before we know which inexpensive items
will complete the selection. Yet the value of a replacement
depends on those very items. We resolve this dependence by
approximating the count law of the \emph{whole} selection at a
few thresholds. From these laws we recover scores for the
expensive items without identifying the remaining items.

\subsection{A common bound on marginal changes}
For a vector $p\in[0,1]^n$ let $Y$ be a sum of independent
indicators with probabilities $p_i$. Write $Y_{-i}$ for the
count without $i$, and similarly for two omissions. Put
\[
 \mu=\sum_i p_i,\qquad f(p)=\E W(Y),\qquad
 D_i(p)=\partial_i f(p)=\E w_{1+Y_{-i}}.
\]
We have
\begin{equation}\label{eq:top-min}
 (1-e^{-1})W(\mu)\le f(p)\le W(\mu).
\end{equation}
Indeed for the cap $k$, assigning successes independently
to $k$ uniform boxes gives at least $k(1-e^{-\mu/k})$ occupied
boxes in expectation, and at most $\min(k,Y)$ in each outcome.
Average over caps and use Jensen for the upper bound.

Define the scalar function
\[
 \chi(p)=\sum_k\alpha_k
 \big(\Pr(Y\le k-1)+\Pr(Y\le k)\big).
\]

\begin{lemma}[A common bound on marginal changes]\label{lem:top-gradient}
For $p'\le p$ coordinatewise, put $\Delta\mu=\mu(p)-\mu(p')$
and $\Delta\chi=\chi(p')-\chi(p)$. The following bounds hold
simultaneously for all $i$.
\begin{align}
 0&\le D_i(p')-D_i(p)\le\Delta\chi,\label{eq:common-gradient}\\
 \left|f(p')-f(p)-\sum_i(p'_i-p_i)D_i(p)\right|
 &\le\Delta\mu\,\Delta\chi.\label{eq:common-remainder}
\end{align}
\end{lemma}
\begin{proof}
For $j\ne i$ the negative $j$th derivative of $D_i$
is $\sum_k\alpha_k\Pr(Y_{-i,-j}=k-1)$. Each such event
implies $Y_{-j}\in\{k-1,k\}$, whose probability gives the
corresponding term in $-\partial_j\chi$. For $j=i$ the
derivative of $D_i$ vanishes. Integrating along the segment
yields the first bound, and then integrating the gradient
of $f$ gives the second.
\end{proof}

\begin{lemma}[Stable recovery of marginal values]\label{lem:top-recovery}
Let $R$ be a count law on $\{0,\ldots,n\}$ within TV distance
$\zeta$ of the law of $Y$. Given $R$ and $p_i$, solve
\[
 R_j=(1-p_i)Q_j+p_iQ_{j-1}
\]
forward from $Q_{-1}=0$ for $j=0,\ldots,n-1$ if $p_i\le1/2$,
or backward from $Q_n=0$ for $j=n,\ldots,1$ otherwise.
Clip $\sum_{j=0}^{n-1}w_{j+1}Q_j$ to $[0,1]$ to get
$\widehat D_i$. Then
\begin{equation}\label{eq:top-deconvolve}
 |\widehat D_i-D_i(p)|\le4\zeta .
\end{equation}
\end{lemma}
\begin{proof}
For the true law the solution is the law of $Y_{-i}$.
An input error $e_j=R_j-\Pr(Y=j)$ propagates as a finite
geometric sequence of alternating signs, in the direction of
the recurrence, starting with magnitude at most $2|e_j|$
and never increasing in magnitude. Its contribution to any
prefix sum is therefore at most $2|e_j|$ in absolute value,
also for the backward recurrence. Since $\sum_j|e_j|\le2\zeta$,
each prefix sum has error at most $4\zeta$. Taking their convex
combination with coefficients $\alpha_k$ and clipping to
$[0,1]$ preserves this bound.
\end{proof}

The reference need not arise from a set containing $i$.
We can compute coefficients for all candidates and use the
guarantee only for items present in the set being evaluated.

\subsection{Where to record a law}
Discard individually infeasible items and handle the empty and
zero-value cases directly. Set omitted caps to redundant bounds,
using zero costs when there is no budget. Try successive doublings
of the largest feasible singleton mean through $n$ times this
mean. Some guess $B$ satisfies $B\le\mathrm{OPT}<2B$.
Use
\[
 h=1/\lceil 2^{18}/\sqrt\eps\rceil,\qquad
 d=\lceil\log(1/h)\rceil,\qquad P=h^{-10}.
\]
Order all items by nonincreasing cost. Guess a cut into a prefix
and suffix so that an optimum has $P$ items in the prefix, or
take the entire list as prefix if the optimum uses fewer than
$P$. Enumerate these $n+1$ possibilities and record the prefix
cardinality exactly. For the whole-list branch try every
cardinality at most $\min(P,n)$. Denote the optimal parts by $A$ and $T$.

We compare $A\cup T$ with $A'\cup T$ for prefixes $A'$ of
the same size and no greater cost. Write $p_i(t)=\Pr(X_i\ge t)$.
At each $t$ use these probabilities for selected items and
zero for the others. Then $V$ is the integral of $f$ over
$t\ge0$. We use three ranges.
\begin{itemize}
\item Below $l=h^2B/P$ the change due to the prefix is at most
$Pl=h^2B$ in absolute integral, since adding it to $T$ gains
at most $P$ per threshold.
\item Beyond $U=B/h^2$ credit each item $\E(X_i-U)_+$.
Indeed $1-e^{-\mu}\le\Pr(Y>0)\le V/t\le2h^2$ there, so
$\mu\le3h^2$ and $\mu-\mu^2/2\le f\le\mu$. The credits
overestimate this part by at most $4h^2V$.
\item Between $l$ and $U$ use right rectangles with successive
endpoints in ratio $1+h^2$, shortening the last interval.
The sum is at most the integral and the difference is at most
$h^2 V$. In fact the loss on $[a,b]$ is at most
$h^2a(f(a)-f(b))$, and the sum of $a(f(a)-f(b))$ is at most
the integral from zero by summation by parts.
\end{itemize}
This gives $J=O(h^{-2}d)$ right endpoints, independently of $n$.

Divide these endpoints into consecutive blocks using the
optimum's path. A block of means above $P/h^4$ will be ignored.
At such a point even deleting $A$ loses at most $4h^4 f$.
Indeed on $Y\ge\mu/2$ it loses at most $2P W(Y)/\mu$ by
concavity, and on the complement the expected loss is at most
$P e^{-\mu/8}$ by the lower tail bound. Use \eqref{eq:top-min}.
For means below $h^2$ use a single linear block with score $\mu$,
recording its first mean. At any mean up to $2h^2$ the error
of this score is at most $2h^2 f$.

\paragraph{Interior blocks.}
Group the remaining points into dyadic scales $a\le\mu<2a$
with $a$ a power of two. Within a scale take a longest initial
block on which
\begin{equation}\label{eq:top-block}
 \Delta\mu\,\Delta\chi\le h^2 W(a)
\end{equation}
between its two endpoints, then repeat. Record all the features
of Lemma~\ref{lem:top-law} at \emph{both} ends of each block,
with internal parameter $h^2$. A single point always qualifies.

Let $D_a$ be the variation of $\chi$ on one scale, zero if
empty. If there are $b_a$ blocks, each interval from the first
point of one block to the first of the next violates
\eqref{eq:top-block}. These changes telescope along both
monotone coordinates. Cauchy--Schwarz gives
\[
 b_a\le1+h^{-1}\sqrt{aD_a/W(a)} .
\]
For $a\ge1$, caps $k<a/2$ contribute at most $2e^{-a/8}$
to $\chi$, and the total mass of the other caps is at most
$2W(a)/a$. For $a<1$, $\chi\le2$ and $W(a)=a$.
Since $W(a)\ge1$ for $a\ge1$, we have
$aD_a/W(a)\le 4+2ae^{-a/8}\le 4+16/e<10$ on these scales.
Summing over the scales gives $O(d/h)$ blocks.

For a single cap $k$ the count improves to $O(1/h)$.
Indeed for $a\le k/4$ Markov's inequality gives
$D_a\le 2\Pr_{\rm first}(Y\ge k)\le4a/k$. For $a\ge4k$,
$D_a\le2e^{-a/8}$. Summing the square roots above over
the dyadic scales therefore costs a constant, with only a
constant number of intervening scales. The additive $O(d)$
term is absorbed by $O(1/h)$.

Only the block endpoints and the types of blocks are guessed,
by enumerating consecutive partitions. For example $1000d/h$
blocks suffice in general and $1000/h$ for one cap, by the
bounds above. Neither $a$ nor any value of $\chi$ needs to be
guessed.

\subsection{Replacing the prefix without knowing its completion}
Use the balanced tree after Lemma~\ref{lem:top-law} for the
recorded features simultaneously, including the first mean of
the linear block if present. Keep cardinality exactly. Start with
the two possibilities at each leaf, merge disjoint sets, discard
violations of either cap and keep a cheapest witness per state.
Use the pruning parameter there with $h$ replaced by $h^2$.

\paragraph{Pass one.}
Run the tree on the whole list. For each root witness, compute
its exact reference law $R$ at the first point of each interior
block. These laws determine a common score for the next pass.
At any point $t$ of an interior block starting at $s$, the
score of a set $S$ is
\begin{equation}\label{eq:top-affine}
 \sum_j W(j)R_j+
 \sum_{i\in S}\big(p_i(t)-p_i(s)\big)\widehat D_i,
\end{equation}
with $\widehat D_i$ computed from $R,p_i(s)$ by the recurrence
above. Use the stated linear score in the small-mean block
and zero in the ignored block. Multiply by the rectangle lengths
and add the tail credits. After dropping common constants this
is $\sum_{i\in S}b_i$ with $|b_i|\le U+B$.

\paragraph{Pass two.}
Run the tree on the prefix alone, with one more exact state
coordinate, the integer sum of $\lfloor nb_i/(h^2B)\rfloor$
over chosen items. Keep all feasible root witnesses at the
required cardinality. The algorithm needs no test of the
partition or of how well the two passes agree.

For the correct guesses consider the first-pass representative
of $A\cup T$ and the second-pass representative $A'$ of $A$
for its scores. At each merge the target has a retained representative with
the same cardinality and integer score and with the prescribed
coordinate errors. It may occupy a different cell from the
unrounded target. The pruning induction gives $c(A')\le c(A)$.
All recorded optimal feature sums $y$ are at most $2h^{-14}$,
and the corresponding prefix sums are no larger. Each pass
preserves its own target sums to within $2h^{8240}(1+y)$.
In particular, at any recorded interior endpoint the feature
sums of the reference, $A\cup T$ and $A'\cup T$ all differ
pairwise by less than $h^{8192}$. This uses additivity when
putting $T$ back. Their means are below $h^{-20}$.
By Lemma~\ref{lem:top-law} the laws are pairwise within $h^{100}$
in TV and the expectations of $W$ differ by at most $h^{100}$,
using the mixture of caps.

\paragraph{Accuracy between endpoints.}
For either complete selection, throughout any interior block
the product of the two changes is at most $2h^2W(a)$.
Indeed the optimal endpoint means change by at most $h^{8192}$
each upon replacement, and the endpoint values of $\chi$
by at most $2h^{100}$ each. Use monotonicity within the
block, $\Delta\mu\le h^{-14}$ for the optimum,
$\Delta\chi\le2$ and $W(a)\ge h^2/2$. Also the actual mean
is at least $a/2$. By \eqref{eq:common-remainder} and
\eqref{eq:top-deconvolve}, the error in \eqref{eq:top-affine}
is at most
\[
 2h^2W(a)+h^{100}(1+8h^{-14})\le 16h^2 f,
\]
where we used \eqref{eq:top-min} and concavity. In the linear
block the first-mean record guarantees $\mu\le2h^2$ for both
sets, as required.

The unrounded scores of $A$ and $A'$ differ by at most $h^2B$
by their equal integer scores. All terms for $T$ in the two
complete scores agree, even though its membership is unknown.
The interior and linear errors together are at most $16h^2V$
per set. Adding the tail and rectangle errors for both sets,
the one-sided loss in the ignored block and the change below
$l$ gives
\begin{equation}\label{eq:top-prefix}
 V(A'\cup T)\ge (1-50h^2)\mathrm{OPT}.
\end{equation}

\subsection{Completing the selection}
If the suffix is empty, evaluate each retained prefix directly.
Otherwise consider witnesses with $|A'|=P$. Set
$\delta=h^2$, $q=\delta^{-3}$ and $r=q+1<P$.
Delete $r$ items successively from $A'$, each time minimizing
the decrease in $V$ on the current prefix alone. At size $j$
the sum of the deletion losses is at most the current value,
by submodularity and normalization. The remaining prefix $A''$
therefore retains at least a fraction $(P-r)/P$ of $V(A')$.
The loss with $T$ present is no larger, again by submodularity.
Thus this step costs at most $(r/P)\mathrm{OPT}$.

Apply Lemma~\ref{lem:top-large} to $A''$ and the entire suffix
of candidates, skipping failures. Each deletion saves at least
the maximum cost in the suffix, including when that maximum is
zero. Consequently $T$ meets both slack conditions for the
witness in \eqref{eq:top-prefix}. The completion has value at least
\[
 (1-h^2)(1-50h^2-r/P)\mathrm{OPT}
 \ge(1-\eps)\mathrm{OPT}.
\]
Return the best feasible set seen, evaluating actual welfare
by integrating the exact count laws between support values.

\paragraph{Time and arithmetic.}
Write $b$ for the block bound. Enumerating their endpoints
costs $(J+1)^{O(b)}$ guesses. There are $m=O(bd)$ recorded
coordinates, each using $(h^{-1}(1+\log n))^{O(1)}$ cells.
Absorb all logarithms of $n$ at once, using
\[
 (1+\log n)^{O(m)}\le n\,2^{O(m\log(2+m))}.
\]
Both cardinality and the signed integer score have ranges
polynomial in $n,1/h$. Taking pairs of child states and trying
all first-pass references thus costs at most
$2^{O(bd^2)}\operatorname{poly}(I)$. The grid, the exact product
laws and all rational scores have bit lengths polynomial in
$I,1/h$. Indeed for a common denominator $D$ of input
probabilities, $D^n$ suffices for count laws. The recurrence
uses at most $n$ divisions by the same nonzero rational per
item and block. Even multiplying all the denominators across
items and grid points gives polynomial bit length. The remaining
work per witness is polynomial in $I,1/h$ by the completion
lemma. This proves Theorem~\ref{th:top-all}.

\section{One small atom per item}\label{sec:jump}

\begin{theorem}\label{th:jump}
Fix $c>0$. Suppose each item has at most one atom of mass
strictly less than $c$. For the expected top-$k$ sum with input
rank $k$, a cardinality bound and one budget, a deterministic
$(1-\eps)$-approximation takes bit time
\[
 2^{O_c(\eps^{-1/3}\log^{5/2}(2/\eps))}\operatorname{poly}(I).
\]
This includes arbitrary two-point laws and uniform three-point
laws (take $c=1/2$ and $1/3$, respectively). For $k\ge\eps^{-2/3}$ the same bound holds for unrestricted
distributions, with an absolute constant in the exponent.
\end{theorem}

The mean count matters most near $k$. At large ranks the
variation bound of Section~\ref{sec:positions} needs few blocks
in this range. At smaller ranks we can afford to locate every
large drop in the individual tail probabilities there. The
remaining drops admit a single ordering of the items, in which
we can recover the count law at every grid point from a prefix
of the ordering and the totals at block endpoints.

\begin{proof}
Write $f=\E\min(k,Y)$, $\mu=\E Y$ and use $\chi$ for the single
cap $k$ as in Section~\ref{sec:positions}. Use the same singleton
preprocessing and guesses $B$, analyzing one with
$B\le\mathrm{OPT}<2B$. Put
\[
 h=1/\lceil128/\eps\rceil,\quad d=\lceil\log(1/h)\rceil,\quad
 U=B/h,\quad \Delta=hB/k.
\]
Use right endpoints $t_j=j\Delta$ through $U$, so $J=k/h^2$.
For any feasible set the score
\[
 Q=\Delta\sum_{j=1}^J f(t_j)+\sum_{i\in S}\E(X_i-U)_+
\]
satisfies $V-hB\le Q\le(1+4h)V$. Indeed the rectangle loss is
at most $k\Delta$, and above $U$ the probability of any success
is at most $2h$, so $\mu\le3h$ and $f\ge\mu-\mu^2/2$.

\paragraph{Outer ranges.}
For $k\le h^{-3}$ put $A=\lceil16\sqrt{kd}\rceil+256d$.
Guess the consecutive ranges of grid points where the optimal
mean is above $k+A$, in $[k-A,k+A]$, or below $k-A$.
Use the constant score $k$ above and the additive score $\mu$
below. Record the last mean above and the first below, omitting
empty ranges. Here and throughout, recording means keeping an
additive coordinate with the rounding rule below.

For a set matching these two means within $h^{4100}(1+\mu)$
of their optimal values, monotonicity leaves distance at least
$A/2$ on the prescribed side throughout each outer range.
Indeed the lower bound $(1-h^{4100})\mu-h^{4100}$ increases
with the target mean. The score error is at most $2hf$ there:
\[
 \mu-f\le\mu\Pr(Y\ge k),\qquad k-f\le k\Pr(Y<k).
\]
The first inequality follows by conditioning each success in
$\E[Y;Y\ge k+1]$. On the low side the upper tail is at most
$\exp(-A^2/(8k))$, and on the high side the lower tail is at
most $\exp(-A^2/(8(k+A/2)))$, both at most $h$.

For $k>h^{-3}$ simply split at $k$, using the same two outer
scores and records with no middle range. In $[k/2,2k]$ the gap
between $\min(\mu,k)$ and $f$ is at most $\sqrt{\mu}$ by the
variance bound. Outside it the preceding tail inequalities give
relative error at most $e^{-k/8}$ against $\min(\mu,k)$.
Matching the records as above can put a mean on the wrong side
only within $2h^{4100}k$ of $k$. Thus by \eqref{eq:top-min}
the error is at most $8hf$ throughout. Only $J+1$ splits are needed, with $J=k/h^2\le n/h^2$.

\paragraph{Deterministic labels and a dictionary.}
In the middle range we guess consecutive blocks and record the
features of Lemma~\ref{lem:top-law} with parameter $h$ at both
ends of each block. We specify the blocks below. For all recorded
coordinates use a balanced binary tree of height
$H=\lceil\log n\rceil$ on the items. Round down at leaves and
after adding child labels, to zero or to the largest grid point
at most the argument, using
\[
 \rho=h^{4120}/(4H+10),\qquad (\rho/n)(1+\rho)^j\le n,\quad j\ge0.
\]
Unlike the pruning rule in Section~\ref{sec:top-law}, the output
label is a deterministic function of the two child labels.
We also form labels of preceding items by passing zero into the
root, passing the incoming label unchanged to the left child,
and adding the left child's output to the incoming label and
rounding for the right child. Thus a leaf receives a label for
all items strictly preceding it. One more rounded addition
includes the leaf itself.

Every such label for an exact sum $y$ underestimates it by at
most $h^{4110}(1+y)$. Indeed a rounding loses at most
$\rho x+\rho/n$ on input $x$. For any one label the expression
combines disjoint subtrees, with depth at most $2H+3$ and at
most $4n+2$ roundings. At each depth the inputs sum to at most
$y$. Consequently two selections with the same root label
match the outer records to the tolerance above. At middle
endpoints the optimal mean is at most $k+A\le2h^{-3}$ and
every feature sum is at most twice the mean. Hence for the
optimal root label all corresponding true sums are within
$h^{4104}$ of their labels, for every set realizing it.
This also bounds the absolute rounding error for any prefix
of such a set at these endpoints.

At each middle point build a separate dictionary by running
the tree on just that point's features. Keep a cheapest actual
set per output label and cardinality, trying absence and presence
at leaves and all child pairs at merges, discarding cap violations.
Every feasible set has its label represented, by determinism and
nonnegative costs. Store the exact count law of each root witness.
Search across all cardinalities for any entry whose label is
within $h^{4100}$ of the query coordinatewise, breaking ties
deterministically. Reject a missing query. The dictionary
supplies only a count law. Its witness never replaces the
selection being scored.

Suppose the query is within $4h^{4104}$ of the true features
of a feasible set of mean at most $3h^{-3}$. Each feature sum
is at most twice this mean, so the rounding bound ensures that
the set's own label qualifies. Any qualifying witness also has
mean at most $4h^{-3}$
by its mean label and the relative error bound. Its true features
therefore differ from the target by less than $h^{4096}$.
Lemma~\ref{lem:top-law} gives error at most $h^{50}$ in TV
and in the expected capped count.

\paragraph{Large ranks with arbitrary laws.}
Suppose $\eps^{-2/3}\le k\le h^{-3}$. We may assume
$k\ge2^{16}d$, since otherwise $\eps^{-1}$ is bounded by an
absolute constant and the general algorithm of
Section~\ref{sec:positions} suffices.
Then $A\le k/4$. In the optimal middle range take longest
successive blocks with $\Delta\mu\,\Delta\chi\le hk$, measuring
both changes in absolute value between the block endpoints.
As in Section~\ref{sec:positions}, successive block starts
violate the bound. Since the total variations are at most
$2A$ and $2$, Cauchy--Schwarz bounds the number of blocks by
\[
 1+\sqrt{4A/(hk)}
 =O(1+h^{-1/2}k^{-1/4}d^{1/4})
 =O(h^{-1/3}d^{1/4}).
\]
Enumerate partitions up to this bound and guess the full root label. At each block
start query its label in the dictionary and use the resulting
law in the affine score \eqref{eq:top-affine} throughout the
block. For the optimal label, every realization of it has
endpoint laws within $h^{50}$ of the optimal laws by
Lemma~\ref{lem:top-law}. Thus endpoint $\chi$ errors are at
most $2h^{50}$ each. By monotonicity the product of variations
within the block is at most
$(\Delta\mu+4h^{4104})(\Delta\chi+4h^{50})\le2hk$,
where $\Delta\mu,\Delta\chi$ refer to the optimum.
The mean stays in $[k/2,2k]$. By \eqref{eq:common-remainder}
and \eqref{eq:top-deconvolve} the pointwise error is at most
$2hk+(1+8k)h^{50}\le 10hf$ by \eqref{eq:top-min}.
The score is additive up to common constants.

\paragraph{Smaller ranks with one small atom.}
Now $k<\eps^{-2/3}$. Decrease $c$ to a fixed positive rational
if necessary. Call an adjacent gap within the middle range
large for item $i$ if $p_i(t_j)-p_i(t_{j+1})\ge c$.
Guess the union of such gaps for the optimum and exclude any
item having a large middle gap outside the guess. There are at
most $2A/c$ guessed gaps since the optimal mean drops by at
most $2A$ in total. Cut at these gaps. The resulting number
of blocks is $O_c(h^{-1/3}\sqrt d)$.

Every allowed item now changes its probability at most once
\emph{inside all blocks combined}: a positive drop smaller
than $c$ requires an atom of mass smaller than $c$ in the
half-open gap $[t_j,t_{j+1})$. Order the items by this unique
internal gap, putting unchanged items last and breaking ties
by index. Excluded items may be kept as compulsory absences.
For a point $t$ in a block with endpoints $s,e$, take the
prefix ending after all gaps whose right endpoint is at most
$t$, including all ties. Write $Z_s$ for the selected feature
totals at $s$, and $L_s,L_e$ for those of the selected items
in this prefix at $s,e$. The full feature vector at $t$ is
exactly
\[
                         Z_s-L_s+L_e .
\]
Indeed the prefix items already have their end probabilities
and the others still have their start probabilities within
this block. Changes across cuts do not enter the identity.

Guess the full root label. Query the dictionary at $t$ using
the displayed expression on labels, assigning the query to the
last leaf of its prefix after including that leaf, or to the
first leaf before inclusion for an empty prefix. Use the returned
expected capped count as score. For any realization of the
optimal label the query error is at most $3h^{4104}$ and
the mean is at most $3h^{-3}$ by monotonicity. Hence all
queries succeed and their integrated error is at most
$Uh^{50}\le hB$, even when the mean is zero.

\paragraph{Optimization and bit time.}
For each guess maximize the resulting score with the following
integer rounding. Multiply grid scores by $\Delta$, include
the additive tail credits, and drop common constants. Charge
additive item terms to their own leaves and dictionary scores
in the smaller-rank case to the assigned leaves regardless of
whether those leaves are selected. Round each leaf total down
in units of $hB/n$. Each total has magnitude at most
$(k+1)U+B$, since the affine coefficients are clipped and
the tail credit is at most the largest singleton mean.

In the smaller-rank case fix the guessed root output and the
order of the leaves. A subtree state records the incoming
prefix label, the output label of the subtree alone, the exact
cardinality and the sum of the rounded integer charges.
For each incoming label the table must represent every
attainable triple of the other entries by a cheapest feasible
witness whose assigned queries all succeed.

The rounding estimates apply to labels reached from zero at
the root. For other inputs the table only has to implement
the deterministic transition.
At a leaf the input and the selection bit determine all charges.
At a merge the left child inherits the parent input. The right
child receives the rounded sum of that input and the left
output. Try all compatible child pairs, merging their outputs
and adding their cardinalities, integer sums and costs.
Inductively, replacing the left witness in its state preserves
the right input, and replacing either witness preserves the
parent output and total charge. Costs can only decrease.
Conversely every such pair realizes its parent state, since
the child inputs agree with the scan. This proves the invariant.
At the root require zero input.
In the additive cases omit incoming labels. Require the guessed
root output in all cases and take a highest scoring feasible
root, skipping failed guesses.

For the correct guesses the optimum survives in this comparison
up to a loss of $hB$ from integer rounding. For both the optimum
and the returned witness the full score differs from $Q$ by
at most $10hV+hB$, summing the pointwise errors over the
right rectangles. Since $|Q-V|\le4h\mathrm{OPT}$, the witness
has value at least $(1-31h)\mathrm{OPT}$. Return the best
actual set across guesses by exact evaluation.

For $k\le h^{-3}$ we have $J\le h^{-5}$. With block bound $b$
(including outer ranges), partitions cost $(J+1)^{O(b)}$
guesses. There are $m=O(bd)$ coordinates, each with
$(h^{-1}(1+\log n))^{O(1)}$ labels. Root guesses, incoming
and outgoing labels, child pairs and even linear dictionary
searches use only a fixed power of the label count. Absorb
$(1+\log n)^{O(m)}$ into $n\,2^{O(m\log(2+m))}$ as in
Section~\ref{sec:positions}. Thus the time is
$2^{O_c(h^{-1/3}d^{5/2})}\operatorname{poly}(I)$.
For $k>h^{-3}$ at most two mean coordinates and polynomially many
splits are needed. All integer score ranges are polynomial in
$n,1/h$. Grid powers have polynomial bit length in $I,1/h$,
as do the feature sums, exact laws and affine scores by the
denominator bounds in Sections~\ref{sec:top-law}
and~\ref{sec:positions}. The construction uses only the input
laws and returns a single nonadaptive set.
\end{proof}

\section{Two values at half the population rank}\label{sec:bridge}

\begin{theorem}\label{th:bridge}
With a cardinality bound alone, maximizing the expected top-$k$
sum is strongly NP-hard and admits no FPTAS unless
$\mathrm P=\mathrm{NP}$ even for independent regular two-point
laws with $k$ exactly half the number of variables.
Under SH, for every fixed $0<\xi<1/3$, no deterministic
$(1-\eps)$-approximation for this class takes time
$2^{O((1/\eps)^{1/3-\xi})}\operatorname{poly}(I)$.
\end{theorem}

\begin{proof}
On an auxiliary axis we give each edge of the graph in
Section~\ref{sec:top-three} a two-point law with a common mean.
Moving the vertices apart
changes the probabilities needed to attain this mean. Even for
a solution of the graph equations the resulting errors can
accumulate over many vertices. We give each vertex a nearby
position at which additional items can correct this drift.
Their other endpoints are two central positions joined by a
further family of items. The common mean controls the error
between these two positions. On the final value scale we
equalize the integrated contributions in a local expansion.
The final laws need not have a common mean.

\paragraph{The gap in the graph.}
For ordinary NP-hardness we use the constant gap for satisfiable
versus at most $15/16$ satisfiable E3-CNF formulas from
H{\aa}stad's PCP theorem for Max-E3-Sat \cite[Theorem~6.5]{hastad},
with error parameter $1/16$.
For the time bound use the constant gap under SH from
\cite[Corollary 5.1]{sh}. In both cases apply the bounded-occurrence
reduction of Section~\ref{sec:top-three} and its graph construction.
There are $n=8K$ edges, and $h=4K$ edges meet all targets in
the yes case. Divide edge weights and vertex targets by four,
writing $w_{ij}=a_{ij}/4$ and $t_j=b_j/4$. Each edge has total
mass one and $\sum_j t_j=h$. In the no case, for some fixed
rational $\gamma>0$ and \emph{every} subset $S$ of original edges,
\begin{equation}\label{eq:bridge-graph}
 \sum_j\left|\sum_{i\in S}w_{ij}-t_j\right|\ge\gamma n .
\end{equation}
Indeed the option repair in Section~\ref{sec:top-three} uses
only the option residuals to bound the number of repairs.
It yields the same lower bound $u/(6B)$ before division by
four for any edge count, since the repaired option subset
may have arbitrary size. Here $u=\Omega(n)$ and $B$ is the
occurrence bound. Take a common lower bound for the two sources.

\paragraph{Positions and common means.}
Work first on an auxiliary axis $0\le x\le 7/2$. Choose a
small rational constant $c>0$ and put $\eta=c^2$.
Place the option, coordinate and common vertices in three
lists starting respectively at $1/4,5/4,13/4$, with spacing
$c/(4n)$ within each list. There are at most $2n$ vertices
by the construction. At each vertex $x_j$ of degree $d_j$
put a second position
\[
 x'_j=x_j+\frac{c}{16n(d_j+1)} .
\]
Let $\mu=h^{-1}\sum_j t_jx_j$. The total targets in the three
lists are $6K/4,9K/4,K/4$, so $\mu=1+O(c)$.
Put the two central positions at $a_-=\mu-\eta$ and
$a_+=\mu+\eta$. The first list lies below both and the other
two above both.

An item with endpoints $v<\mu<w$ initially has upper probability
$(\mu-v)/(w-v)$. Use one such item for every original edge.
At the three list origins with $\mu=1$ these laws give exactly
$w_{ij}$ at the endpoints. At the actual positions their masses
differ from $w_{ij}$ by $O(c)$ uniformly. For each $x'_j$ add
copies of an item joining it to the central position on the
opposite side of $\mu$. Its mass at $x'_j$ is
\[
 e_j=\frac{\eta}{|x'_j-\mu|+\eta}=\Theta(\eta).
\]
Finally add copies of the item joining $a_-$ and $a_+$.
All copies are independent. The reference count for each family
of copies is half its size. We specify the even sizes below.

Write $N$ for the number of ordinary items, including the copies,
and $H=N/2$. The reference measure has mass $t_j$ at each
$x_j$, plus the initial laws of the reference copies counted
with multiplicity. It has total mass $H$ and first moment $H\mu$.
Let $Y(x)$ be its mass strictly above $x$. For any $H$ ordinary
items let $P^0(x)$ be the sum of their initial exceedance
probabilities and $R^0=P^0-Y$. We prove, with constants
independent of $c$ for all sufficiently small $c$,
\begin{equation}\label{eq:bridge-distance}
 \begin{aligned}
 &\text{yes: some selection has } \int (R^0)^2\,\dd x=O(c^2),\\
 &\text{no: every selection has } \int (R^0)^2\,\dd x\ge \rho c
 \end{aligned}
\end{equation}
for a fixed rational $\rho>0$ depending only on the graph gap.
All integrals in $x$ are over the auxiliary axis unless restricted.

\paragraph{Why the corrections cannot hide a violation.}
At $x_j$ the mass residual $r_j$ comes only from the selected
original edges and target $t_j$. In the no case
$\sum_j|r_j|\ge\gamma n-O(cn)\ge\gamma n/2$ by
\eqref{eq:bridge-graph}. The jump of $R^0$ has magnitude
$|r_j|$. On either side of $x_j$ take an interval of length
$c/(16n(d_j+1))$. Their interiors are pairwise disjoint and
contain no other positions. The two squared heights sum to
at least $r_j^2/2$. Hence
\[
 \int (R^0)^2\,\dd x\ge\frac{c}{32n}
 \sum_j\frac{r_j^2}{d_j+1}
 \ge\frac{c}{32n}\frac{(\sum_j|r_j|)^2}{\sum_j(d_j+1)}
 \ge \frac{\gamma^2 c}{512}.
\]
We may use $\rho=\gamma^2/512$.

\paragraph{Correcting a solution.}
Take a yes witness of $h$ edges. Now $|r_j|=O(cd_j)$.
The desired change in the reference count at $x'_j$ is
$q_j=-r_j/e_j$. On each side of the central interval separately,
order vertices from the outside towards the center. Round each
partial sum of the $q_j$ to a nearest integer and difference
successive rounded sums to obtain integers $z_j$. Thus
$|z_j-q_j|\le1$, and every prefix has
\[
 \left|\sum_{j\text{ in prefix}}(r_j+e_jz_j)\right|=O(\eta)
\]
by summation by parts, since the $e_j$ are monotone and
$O(\eta)$. Change the count of the central joining item by
$-\sum_j z_j$. The resulting selection has exactly $H$ items.

These changes are available without knowing the witness.
For $c<1/100$ the endpoint mass errors are at
most $10c$ by the probability formula and $e_j\ge\eta/4$.
Use reference counts $\lceil 40cd_j/\eta\rceil+2$ at the
second positions and at least their sum for the joining item.
Double each reference count to get its available multiplicity.
Since $\sum_jd_j=2n$, we can increase the joining multiplicity
in pairs to give $N=D n$ for a fixed integer $D$ depending
only on $c$, for example $D=\lceil 400/c\rceil+100$.

Outside $[a_-,a_+]$ the discrepancy is $O(\eta)$ except
between $x_j$ and $x'_j$, where it is $O(\eta+cd_j)$.
Indeed we can count from either end since the total masses
agree. The exceptional intervals therefore add at most
\[
 O\left(\sum_j\frac{c}{n(d_j+1)}cd_j\right)=O(c^2)
 \quad\text{and}\quad
 O\left(\sum_j\frac{c}{n(d_j+1)}c^2d_j^2\right)=O(c^3)
\]
to the respective bounds on the absolute and squared integrals
outside the central interval, in addition to the uniform
$O(\eta)$ and $O(\eta^2)$ terms. The auxiliary first moments
agree exactly, so $\int R^0\,\dd x=0$. Since $R^0$ has a
constant height $r_*$ almost everywhere on the central interval,
\[
 2\eta |r_*|
 \le \int_{x\notin[a_-,a_+]} |R^0(x)|\,\dd x
 =O(\eta+c^2).
\]
Thus $\eta=c^2$ gives $r_*=O(1)$ and a central squared integral
of $O(c^2)$. This proves \eqref{eq:bridge-distance}.

\paragraph{Background variables and curvature.}
For a sufficiently large integer constant $C$ put
\[
 M=2\lceil CN^2\rceil,\qquad m=M/2,\qquad k=m+H .
\]
Use $M$ fair independent background variables on $\{0,100\}$
and capacity $M+H$. The final ordinary values will lie in
$[0,13]$. By monotonicity fill the capacity. Removing an ordinary
item costs at most $13$. The other background successes are
stochastically bounded by $\mathrm{Bin}(M-1,1/2)$ and hence
number less than $k$ with probability at least $1/2$. Adding
a missing background item gains at least $(100-13)/4>13$
in expectation. Thus all background items may be assumed present.

For $J\sim\mathrm{Bin}(M,1/2)$ put
\[
 G_0=100\E\min(J,k),\qquad F(s)=\E\min\{s,(k-J)_+\},
 \qquad b=\Pr(J=m)=\Theta(1/(\sqrt C N)).
\]
At a true threshold $t$ let $Z$ count selected ordinary
exceedances. The reward is $G_0+\int_0^{13}\E F(Z)\,\dd t$.
With $\Delta$ the forward difference,
$\Delta F(s)=\Pr(J<k-s)$ and
$\beta_s=-\Delta^2 F(s)=\Pr(J=k-1-s)$.
Uniformly for $0\le s\le H$,
\[
 b/2\le\beta_s\le b,\quad
 \Delta F(s)=1/2+O(Nb),\quad
 |\Delta^3 F(s)|=O(b/(CN)),\qquad
 |\Delta^4 F(s)|=O(b/(CN^2)).
\]
Indeed $b$ follows from Stirling's formula. The ratio of
successive masses at offsets $j,j+1$ from $m$ is
$(m-j)/(m+j+1)$. For $|j|\le N+3$ it differs from one by
$O(N/M)$ and changes by $O(1/M)$ per step. Products of the
ratios give the lower bound for large $C$. First and second
differences of the masses give the last two estimates since
$1/M+N^2/M^2=O(1/(CN^2))$.

\paragraph{A local expansion at the target.}
For any target $0\le Y\le H$ write $l=\lfloor Y\rfloor$ and
\[
 \begin{gathered}
 a=\Delta F(l)-\beta_l(Y-l)+\beta_l/2,\qquad
 Q(p)=ap+\tfrac12\beta_l(p^2-p),\\
 B_Y=F(l)-l\Delta F(l)+\tfrac12\beta_l(Y^2-l(l+1)).
 \end{gathered}
\]
For $H$ independent indicators with sum $Z$, probabilities
$p_i$, and $R=\sum_i p_i-Y$, we have
\begin{equation}\label{eq:bridge-local}
 \E F(Z)=B_Y+\sum_i Q(p_i)-\tfrac12\beta_l R^2
             +O\bigl((b/C)(1+R^2)\bigr).
\end{equation}
To see this, expand $F(l+u)$ through
$\binom u3\Delta^3F(l)$ in forward differences, using falling
factorials also for negative integers. The remainder is
$O(b(|u|+3)^4/(CN^2))$ by repeated summation in either direction:
the difference from the cubic vanishes at $l,\ldots,l+3$
and its fourth difference is $\Delta^4 F$. Put $u=Z-l$ and
$\nu=\E Z=Y+R$. Independence gives
\[
 \E (Z-\nu)^3=\sum_i p_i(1-p_i)(1-2p_i)=O(N).
\]
The variance is $O(N)$ and the fourth centered moment is
$O(N^2)$, since only single indices and pairs of repeated
indices contribute to the latter. Expanding $u=(Z-\nu)+(\nu-l)$
and using $|\nu-l|\le 1+|R|$ gives
\[
 \left|\E\binom u3\right|
 =O(N(1+|R|)+(1+|R|)^3),\qquad
 \E(|u|+3)^4=O(N^2+(1+|R|)^4).
\]
Since $|R|\le N$, both the expected cubic term and the remainder
fit the stated error. For the quadratic part,
\[
 \E[u(u-1)]=\nu^2-\sum_i p_i^2-2l\nu+l(l+1).
\]
Substituting this identity into
$F(l)+(\nu-l)\Delta F(l)-\tfrac12\beta_l\E[u(u-1)]$
and completing the square in $\nu-Y$ gives the three explicit
terms in \eqref{eq:bridge-local}.

\paragraph{Balancing every item, including the central pair.}
Evaluate $a,\beta_l,Q,B_Y$ at $Y=Y(x)$, denoting the resulting
step functions by $a(x),\beta(x),Q_x,B(x)$. Set
\[
 t(x)=\int_0^x\frac{\dd y}{a(y)} .
\]
For large $C$, $1/3\le a(x)\le2/3$, so $t(7/2)\le 21/2$.
Use $t(v),t(w)$ as the true values of an item initially at
$v,w$. For upper probability $z$ its integral of $Q_x$ against
$\dd t$ over the entire axis is
\[
 v+(w-v)z+\frac{z^2-z}{2}\int_v^w\frac{\beta(x)}{a(x)}\,\dd x .
\]
Indeed the quadratic correction vanishes at both zero and one.
This expression runs from $v$ to $w$ with derivative
$(w-v)(1+O(b))$. Set it equal to $\mu$. The unique solution
differs from the initial probability by $O(b)$ uniformly,
even for the two central endpoints, since the correction itself
is $O(b(w-v))$.

Write $R(x)$ for the resulting discrepancy at $t(x)$ against
$Y(x)$, and $E=\int R^2\,\dd x$. Uniformly
$|R-R^0|=O(Nb)=O(C^{-1/2})$. With
\[
 W=G_0+\int B(x)\,\frac{\dd x}{a(x)}+H\mu
\]
the value $V$ of any such full selection satisfies
\[
 W-V=\int\frac{\beta(x)}{2a(x)}R(x)^2\,\dd x
                 +O((b/C)(1+E)).
\]
The coefficient of $R^2$ lies between $3b/8$ and $3b/2$.

\paragraph{Constants, precision and encoding.}
Fix $\rho$ from the source gap. First choose rational
$0<c<1/100$ small enough for the no bound and for the yes
bound in \eqref{eq:bridge-distance} to be at most $\rho c/1024$.
This is possible because the constant in the yes bound is
uniform in $c$. Fix $D$ as above. The perturbation bound
$O(Nb)=O(C^{-1/2})$ is uniform in $N$, so we can choose $C$
such that $\|R-R^0\|_2\le\sqrt{\rho c}/32$ on the auxiliary
axis. The triangle inequality then gives $E\le\rho c/256$
for the yes witness and $E\ge\rho c/2$ in the no case.
If the error in the formula for $W-V$ is bounded by
$A(b/C)(1+E)$ with absolute constant $A$, take $C$ large
enough also to satisfy $A/C\le\min\{\rho c/128,1/16\}$.
All these choices are independent of $n$. With $g=b\rho c$
this gives
\[
 V_{\rm yes}\ge W-g/32,\qquad V_{\rm no}\le W-g/8
\]
for the witness and every no selection respectively.

All auxiliary positions, reference masses and binomial sums
are rational of polynomial bit length. Integrate the step
functions by summing over their polynomially many intervals.
Products of their denominators still have polynomial bit length.
In particular $W$ and $g$ are computable exactly. Use the
coarsest dyadic grid of mesh at most $n^{-6}$ for all true
endpoints, probabilities and the decision threshold $W-g/16$.
For each probability bisect using exact comparisons to locate
the root within one grid step and use a bracketing grid point.
The two outcomes remain distinct and both masses positive for
large $n$, since $c$ is fixed, all initial masses are bounded
away from zero for this $c$, and the two endpoints of each
item are separated by at least $2\eta$ on the auxiliary axis.
The background laws need no rounding. Coupling each ordinary
item by a common uniform draw costs $O(n^{-6})$ in expected
absolute change. The top-$k$ sum is Lipschitz with constant
one in the $\ell_1$ norm. Thus the change for any selection
is $O(Nn^{-6})=O(n^{-5})$, less than $g/256$ for large $n$,
as is the threshold error. Every two-point law is regular
since its lower virtual value is at most its lower endpoint.
The common grid denominator is polynomial in $n$. Scaling
values and the threshold by it and listing equally likely
outcomes yields a polynomial size reduction even with unary
numerical parameters.

Finally the objective is at most $100k$, so
$\eps=g/(12800k)$ or its rounding down to a power of two
suffices to distinguish the cases by evaluating
the returned set exactly against the rounded threshold.
This proves strong NP-hardness and excludes an FPTAS unless
$\mathrm P=\mathrm{NP}$. Since $k=\Theta(n^2)$ and
$g=\Theta(n^{-1})$, this accuracy is $\Theta(n^{-3})$.
The graph size is linear in the source clause count, so the
time bound excluded in the theorem would give a fixed power
saving in the exponent for the gap problem under SH.
\end{proof}

\section{Four values with the same probabilities}\label{sec:top-four}

The common-probability algorithm for a cardinality constraint
has a sharp support boundary. A fourth value allows three
positive atoms. We can use one to specify a constraint and
the other two to couple all the choices belonging to one
option. We need the locations of these atoms to cancel the
linear term of the objective, even though the probability
jumps can no longer depend on the item.

\begin{theorem}\label{th:top-four}
For every fixed $k\ge1$, the strong NP-hardness, exclusion of an
FPTAS unless $\mathrm P=\mathrm{NP}$, and SH-based time lower
bound of Theorem~\ref{th:top-three} hold under a
cardinality bound for variables with exactly four ordered
values and a single common ordered probability vector.
The variables may all be regular. For $k=1$ all have lowest
value zero. The common vector is part of the instance.
\end{theorem}

\begin{proof}
Use the $2K$ options of total weight three in
Section~\ref{sec:top-three}. Write $H_0$ for the number of
coordinates before introducing edges. The target is $b$ with
$\sum_j b_j=3K$. Each option supplies a list of coordinates
$j_1,j_2,j_3$, with repetition allowed. We first construct
a new exact selection instance where items are triples of
distinct integer locations. Every triple will have the same
sum. The target prescribes the number of selected triples
using each location.

\paragraph{Two states of a cycle.}
Put $N=1000(K+H_0+10)$ and $\beta=4H_0+10$.
Use two public locations $u_+=30N$, $u_-=31N$, each of
target $4K$. The public locations $u_++j$ and $u_--j$
each have target $b_j$ for $1\le j\le H_0$.
The two further locations $u_++\beta$ and $u_--\beta$
each have target $K$.

For each option separately form eight positions. In the
first four take $u_s=u_+$ and in the last four $u_s=u_-$.
Let
\[
 (d_1,\ldots,d_8)=(j_1,j_2,j_3,\beta,-j_1,-j_2,-j_3,-\beta),
 \qquad z_s=u_s+d_s .
\]
Use sixteen private locations, all of target one. Define
\[
 L_s=L_{s-1}-d_s,\quad L_8=L_0,\qquad
 P_s=50N-L_{s-1}-u_s,\quad 1\le s\le8.
\]
The two items in position $s$ are the triples
\[
 A_s=(L_s,P_s,z_s),\qquad B_s=(L_{s-1},P_s,u_s).
\]
Both have sum $50N$. Meeting the private targets forces one
choice per position by $P_s$, and the same choice around the
cycle by $L_s$. The all-$A$ state implements a selected option,
the all-$B$ state an unselected one. Taking $K$ options meeting
the original targets meets every new target with $16K$ triples.

We verify that all private locations can be made distinct.
The first four partial sums starting at zero, of lengths
zero through three, are strictly increasing and below $\beta$.
Those of lengths four through seven are strictly decreasing
and at least $\beta$. This proves distinctness of the eight
$L$ locations. Their spread is less than $N/100$, so the
shift by $N$ between the two choices of $u_s$ also makes
the eight $P$ locations distinct. Choose $L_0$ greedily from
the integers in $[0,N)$. Each previous option excludes at most
$2\cdot8^2$ choices by collisions within either private group.
There are fewer than $2K$ previous options. The three groups
of locations are disjoint: the first is in $[-N/100,N]$,
the second in $[18N,21N]$, and the public group in $[30N,31N]$.

If any assignment of $16K$ triples has residual vector $r'$,
replace every option with a failing private target by its
all-$B$ state. The number of such options is at most $\|r'\|_1$.
Each repair removes at most sixteen triples and adds eight,
changing the public counts by at most $24$ in $\ell_1$. On the locations $u_++j$ we now read the
residuals of an ordinary option subset. Thus if every assignment
violates at least $u$ clauses, the argument of
Section~\ref{sec:top-three} yields
\[
 u\le 50 B\|r'\|_1\le 50 B\|r'\|_2^2 .
\]

\paragraph{From positions to four values.}
Translate every location by $1000N$ and put $L=1032N$.
Use integer locations $1,\ldots,L$ with target $b'_j$ equal
to zero on unused locations. Write $a_{ij}$ for the incidence
vector of a triple. The target total is $48K$. Its
position-weighted sum equals the common translated triple sum
times $16K$. Indeed, use all $B$ triples initially and switch
any $K$ options. The private targets, the two $u$ targets
and the two $\beta$ targets are met. The only changes needed
to reach the prescribed targets are to replace the counts on
the paired public locations by $b_j$ on both sides. Their
pairwise sums of positions are constant and the count on each
side is already $3K$, so the weighted total is unchanged.

Repeat the construction of Theorem~\ref{th:top-three} with
$\theta=1/(96K)$ and
\[
 x_{ia}=\theta\sum_{j>a}a_{ij},\quad
 y_a=\theta\sum_{j>a}b'_j,\quad
 t_{a+1}-t_a=e^{y_a}/(4L),\quad t_0=0 .
\]
All selected sums and targets in the exponent are at most $1/2$.
The common probability vector in increasing order of value is
\[
 (e^{-3\theta},\,e^{-2\theta}-e^{-3\theta},\,
    e^{-\theta}-e^{-2\theta},\,1-e^{-\theta}).
\]
For $z_a=\sum_{i\in S}x_{ia}-y_a$, the weighted total identity
is exactly $\sum_a z_a=0$. The squared consecutive differences
sum to $\theta^2\|r'\|_2^2$. Thus the same integral calculation
gives a gap at least $\theta^2 u/(1600 e BL)$.
Use $g=\theta^2 u_0/(4800 BL)$ and the same rounding with a
single common vector, approximating each of the three positive
masses to total error at most $g/(1000n)$ per mass (including
exponential approximation and grid rounding) and assigning
the balance to zero.
Here $n=32K+k-1$. Thus the total mass that cannot be coupled
per item is at most $3g/(1000n)$, and the same $g/50$
expectation tolerance holds. This retains the stated precision power
since $L=\Theta(K)$.

For regularity write $v_1<v_2<v_3$ for the positive values,
$p_j$ for their masses. Before rounding, the ratio of consecutive
positive masses is $e^\theta$. The lengths of the grid intervals
are nonincreasing. The location gaps between the first and
second groups exceed those between the second and third groups.
Hence $v_2-v_1\ge v_3-v_2$ and $v_1>10(v_2-v_1)$.
The virtual values
\[
 v_1-(v_2-v_1)(p_2+p_3)/p_1,\qquad
 v_2-(v_3-v_2)p_3/p_2
\]
are positive and strictly increasing with constant slack.
The zero value has negative virtual value and the top value
is its own virtual value. The inequalities persist after rounding.
For $k>1$ take $k-1$ extra items with the same probabilities
and values $15/20,18/20,19/20,20/20$. Multiplying the common
value denominator by twenty suffices. They are
regular since their virtual values tend to
$3/4,4/5,9/10,1$ as $K$ grows. They dominate
the ordinary variables pointwise. Increase the capacity by
$k-1$ and exchange them in. The objective becomes their
known sum of means plus the preceding maximum. The same
decision and approximation arguments apply.
\end{proof}

\section{Uniform triples at an input rank}\label{sec:uniform}

\begin{theorem}\label{th:uniform}
When $k$ is part of the input, maximizing the expected top-$k$
sum under a cardinality bound is strongly NP-hard and admits
no FPTAS unless $\mathrm P=\mathrm{NP}$, even for independent
regular variables each uniform on three distinct values.
Under SH, for every fixed $0<\eta<1/3$ there is no deterministic
$(1-\eps)$-approximation in time
\[
 2^{O((1/\eps)^{1/3-\eta})}\operatorname{poly}(I)
\]
on this class. The construction uses $M$ background variables
and rank $k=2M/3+1$, with $M$ divisible by three.
\end{theorem}

\begin{proof}
We use the equal-sum triples of Section~\ref{sec:top-four}.
At each threshold there are only two possible probabilities
of reaching it among the ordinary variables. The background
variables make the reward strictly concave in the number using
the larger probability. We choose the lengths of the threshold
intervals so that the supporting lines at the prescribed counts
have the same slope after integration.

\paragraph{Locations and counts.}
Keep the translated locations $1,\ldots,L$ with $L=1032N$,
the incidences $a_{ij}$ and the targets $b'_j$ of
Section~\ref{sec:top-four}. There are $n=32K$ ordinary triples
and we must select $r=16K$. Each triple has sum $3050N$ and
one location in each of
\[
 [999N,1001N],\qquad [1018N,1021N],\qquad [1030N,1031N].
\]
The targets total $r$ in each group: each private group has
eight locations per option of target one, and the public group
has the remaining $r$ units. Also $\sum_j j b'_j=3050Nr$.
For a set $S$ of $r$ triples put $e_j=\sum_{i\in S}a_{ij}-b'_j$.
A satisfiable formula allows $e=0$. If every assignment violates
at least $u$ clauses, the repair bound of
Section~\ref{sec:top-four} gives $\sum_j e_j^2\ge u/(50B)$,
where $B$ is the occurrence bound. Both $L$ and the clause
count are $\Theta(n)$.

Let $0=v_0<v_1<\cdots<v_L<10$ be specified below.
Each ordinary variable is uniform on the values at its three
locations. For $v_{j-1}<t\le v_j$ let $s_j$ be $2$ through
index $1001N$, then $1$ through $1021N$, then $0$.
Each triple has either $s_j$ or $s_j+1$ locations at or above
$j$. The number in $S$ of the latter kind and its target are
\[
 d_j=\sum_{\ell\ge j}\sum_{i\in S}a_{i\ell}-rs_j,\qquad
 d_j^*=\sum_{\ell\ge j}b'_\ell-rs_j .
\]
Both belong to $\{0,\ldots,r\}$ by the group totals.
Writing $D_j=d_j-d_j^*$ and $D_{L+1}=0$, we have
\begin{equation}\label{eq:uniform-counts}
 \sum_{j=1}^L D_j=\sum_{\ell=1}^L\ell e_\ell=0,\qquad
 \sum_{j=1}^L D_j^2\ge\tfrac14\sum_{j=1}^L e_j^2,
\end{equation}
since $e_j=D_j-D_{j+1}$.

\paragraph{Random capacity.}
Take $M=3Cn^2$ for a sufficiently large fixed integer $C$.
Add $M$ variables uniform on $\{0,100,101\}$, independently
of each other and of the independent ordinary variables.
Use capacity $M+r$ and rank $k=m+1$ with $m=2M/3$.
Let $J\sim\operatorname{Bin}(M,2/3)$ count positive backgrounds.
For all sufficiently large $n$ we have
\[
 \tfrac{9}{20}\le\Pr(J\le m-a)\le\tfrac{11}{20}
 \quad(0\le a\le r),\qquad
 \gamma:=\tfrac19\min_{0\le a\le r,\ a\in\mathbb Z}
                 \Pr(J=m-a)=\Theta(1/n).
\]
Indeed the standard deviation is $\sqrt{2M}/3$, so the two
endpoint bounds follow from the central limit theorem by first
choosing $C$ large. Stirling's formula gives central mass
$\Theta(M^{-1/2})$. The ratios of successive masses going
down from $m$ are $(1-a/m)/(1+(a+1)/(M-m))$ from $m-a$
to $m-a-1$. Their product over at most $r$ steps is bounded
below by $\exp(-O(r^2/M))$.

By monotonicity fill the capacity. To insert a missing background,
remove an ordinary variable at loss at most $10$. The remaining
positive background count is stochastically dominated by $J$.
With probability at least $9/20$ it is below $k$, in which case
a new positive background gains at least $90$. Since
$(9/20)(2/3)90>10$, we may assume all backgrounds are selected.

\paragraph{Exact supporting slopes.}
Put $p=s_j/3$ at interval $j$ and define, with independent counts,
\[
 F_j(d)=\E\min\{k,J+\operatorname{Bin}(d,p+1/3)
                         +\operatorname{Bin}(r-d,p)\}.
\]
This is the expected capped number reaching $t$ when $d=d_j$.
Write $T_{a,b}$ for the sum of $a$ trials of probability $p+1/3$
and $b$ of probability $p$, all independent of $J$ and one another.
For $\Delta F_j(d)=F_j(d+1)-F_j(d)$, conditioning on all but
one and then all but two ordinary trials gives
\[
 \Delta F_j(d)=\tfrac13\Pr(J+T_{d,r-d-1}\le m),\qquad
 \Delta^2 F_j(d)=-\tfrac19\Pr(J+T_{d,r-d-2}=m).
\]
The formulas hold for $0\le d\le r-1$ and $0\le d\le r-2$,
respectively. Thus the first differences lie in $[3/20,11/60]$
and each successive drop is at least $\gamma$.

Extend the list of first differences by setting
$\Delta F_j(-1)=\Delta F_j(0)+\gamma$ and
$\Delta F_j(r)=\Delta F_j(r-1)-\gamma$. Set
\[
 \lambda_j=\tfrac12\bigl(\Delta F_j(d_j^*-1)+\Delta F_j(d_j^*)\bigr),
 \qquad v_j-v_{j-1}=\frac{1}{L\lambda_j}.
\]
For large $n$, $1/7\le\lambda_j\le1/5$, so the spacings lie
in $[5/L,7/L]$ and $v_L\le7$. On either side of $d_j^*$ the
successive losses relative to the supporting line are at least
$\gamma/2,3\gamma/2,5\gamma/2,\ldots$. Hence even at the endpoints
\[
 F_j(d)\le F_j(d_j^*)+\lambda_j(d-d_j^*)
                       -\tfrac{\gamma}{2}(d-d_j^*)^2 .
\]

\paragraph{Gap.}
Above $v_L$ only backgrounds contribute. Their integral there is
$Q=(100-v_L)\E\min(k,J)+\E\min(k,J_{101})$, where
$J_{101}\sim\operatorname{Bin}(M,1/3)$ counts outcomes of $101$.
Put $A=Q+\sum_j(v_j-v_{j-1})F_j(d_j^*)$.
A match attains $A$. For every selection with all backgrounds
and ordinary set $S$, the integrated linear term is
$\sum_j D_j/L=0$ by \eqref{eq:uniform-counts}. Thus in the no
case with at least $u_0$ violations the loss from $A$ is at least
\[
 \frac{5\gamma}{2L}\sum_jD_j^2
 \ \ge\ \frac{\gamma u_0}{80BL}=:g .
\]
Use $u_0=1$ for ordinary hardness and a fixed positive rational
fraction of the clause count for the gap source of
Section~\ref{sec:top-three}. These give $g=\Theta(n^{-2})$
and $g=\Theta(n^{-1})$, respectively.

\paragraph{Encoding and regularity.}
All count probabilities and capped expectations can be computed
by rational convolution with denominators dividing $3^{M+r}$.
The slopes and $\gamma$ therefore have polynomial bit length.
Taking reciprocals for the spacings and multiplying their
denominators over $L$ intervals still costs polynomially many
bits, so $A$ and $g$ are computable exactly in polynomial time.
Round each $v_j$ and the threshold $A-g/2$ to the nearest
multiple of $M^{-2}$. Coupling corresponding outcomes changes
the reward with all backgrounds present by at most $rM^{-2}$.
The exchange argument still applies. Since $(r+1)M^{-2}=o(g)$,
the rounded threshold separates the cases by a margin
of at least $g/4$ on either side for large $n$.

Since $M^{-2}=o(1/L)$, rounding preserves the order of the values.
For a uniform triple $x<y<z$ the virtual values are
$3x-2y,2y-z,z$, so regularity requires $3(y-x)\ge z-y$.
Before rounding, ordinary triples satisfy
\[
 3(y-x)-(z-y)\ge (3\cdot5\cdot17-7\cdot13)N/L>0
\]
by the group locations. This constant slack survives rounding,
and the background triple is regular as well.
Scaling values and threshold by $M^2$ gives polynomially bounded
integers with three equally likely outcomes per variable.
This proves strong NP-hardness even with unary numerical data.

Before scaling the reward is at most $101k$. Hence accuracy
$\eps=g/(1000k)$ or its rounding down to a power of two
suffices to distinguish the cases by exact
evaluation of the returned selection. Its reciprocal is polynomial
in the ordinary reduction, ruling out an FPTAS unless
$\mathrm P=\mathrm{NP}$. In the gap reduction $\eps=\Theta(n^{-3})$,
so the stated running time would give deterministic time
$2^{O(n^{1-3\eta})}\operatorname{poly}(n)$, contradicting the
bounded-occurrence consequence of SH in Section~\ref{sec:top-three}.
\end{proof}

\section{How rank and atom mass interact}\label{sec:scale}

The two algorithms in Section~\ref{sec:jump} respond differently
to an increase in rank. The affine approximation needs fewer
intervals, while the scan may have to record more jumps.
A lower bound on the second-smallest atom mass limits the
number of jumps the scan must record.

Say that the instance satisfies the \emph{mass condition} at $c$
if each item has at most one atom of probability below $c$.
Atoms at equal values are combined. We use $D=1/\eps$ and
$\widetilde O$ to suppress only powers of $\log(2D)$.

\begin{theorem}\label{th:scale}
For any real $0<c\le1/2$ satisfying the mass condition,
a deterministic relative scheme under both constraints takes time
\[
 2^{\widetilde O(1+\min\{D^{1/2}k^{-1/4},\sqrt{k}/c\})}
 \operatorname{poly}(I).
\]
For fixed nonnegative rational $a,r$, consider instances satisfying
the mass condition at $D^{-a}/128$, with $k\le D^r$.
The threshold is an analysis parameter. Put
\[
 \alpha(a,r)=\min\{1/2,\ (1+a)/3,\ a+r/2\}.
\]
The time is $2^{\widetilde O(D^{\alpha(a,r)})}\operatorname{poly}(I)$.
If $\alpha(a,r)>0$, under SH no deterministic scheme runs in
$2^{O(D^{\alpha(a,r)-\delta})}\operatorname{poly}(I)$ for
any fixed $0<\delta<\alpha(a,r)$. This holds
under cardinality alone, separately for regular laws on at most
three values and for regular four-value laws with one common
probability vector.
\end{theorem}

The rank ceiling matters only up to the point where the two
algorithmic bounds cross. Taking $r=1$ already gives the
worst-case exponent for unrestricted ranks. At $a=r=0$ the
bound is quasipolynomial in $D$ and makes no FPTAS claim.

\paragraph{Upper bound.}
Choose whichever construction in Section~\ref{sec:jump}
has the smaller bound on its number of blocks. For $k\le h^{-3}$ the scan uses at most
$1+2A/c$ middle blocks, even for input $c$. No other step
depends on $c$. The affine construction uses
$O(1+h^{-1/2}k^{-1/4}d^{1/4})$ blocks whenever $k\ge2^{16}d$.
Below this cutoff the general algorithm of
Section~\ref{sec:positions} attains the first term up to logarithms.
Use the smaller bound, so the number of blocks ever needed is
polynomial in $D$. For $k>h^{-3}$ use the two outer ranges.
One can compute the largest admissible $c\le1/2$ directly
from the laws. Maximizing the minimum over the rank gives
the crossing at $k=(Dc^2)^{2/3}$ when it lies in the allowed
range. Equivalently, taking the geometric mean of the two
bounds with weights $2/3,1/3$ gives $(D/c)^{1/3}$, and the
two endpoint bounds give the other terms in $\alpha$.

\subsection{A family of gaps}\label{sec:gapfamily}
We prove the following quantitative statement for each of the
two families in the theorem. Let $s$ be the number of ordinary
items, linear in the bounded-occurrence gap instance of
Section~\ref{sec:top-three}. For a rational parameter
$1/s\le p\le1/32$ of polynomial bit length, we construct instances with
\begin{equation}\label{eq:phase}
 k=\Theta((sp)^2),\qquad c\ge p/2,\qquad
 \text{distinguishing accuracy}\quad \eps_0=\Omega(1/(s^3p)).
\end{equation}
Here $c$ is a threshold for which the mass condition holds.
A solution with relative error at most $\eps_0$ distinguishes
the yes and no instances. A background count with standard deviation
of order $sp$ leaves room for the ordinary items. Its central
point mass is of order $1/(sp)$. A discrepancy of size $p$
therefore costs order $p/s$ in reward, against total reward
of order $(sp)^2$.

\paragraph{Three values.}
Use the graph of Section~\ref{sec:top-three}, with $s=8K$,
$h_0=4K$ selected edges, and the same $L,l_j,a_{ij},b_j$.
On $0\le x<1$ define
\[
 q_i^0(x)=p\sum_{j:l_j/L>x}a_{ij}L/l_j,\qquad
 Y(x)=p\sum_{j:l_j/L>x}b_j L/l_j .
\]
Thus $q_i^0\le 4.04p$, $\int q_i^0=4p$ and $Y=O(sp)$.
All integrals in this construction are over the unit interval
unless limits are specified. For a set $S$ of $h_0$ edges write
$R^0=\sum_{i\in S}q_i^0-Y$. In the yes case a solution gives
$R^0=0$. In the no case the squared jump bound of
Section~\ref{sec:top-three} yields
\[
 \int(R^0)^2\ge\frac{p^2}{4L}\sum_j(r'_j)^2\ge \rho p^2
\]
for a fixed rational $\rho>0$, since a constant fraction of
clauses must fail.

Take $M=2\lceil C(sp)^2\rceil$, $k=M/2$ and $M$ independent
fair background items on $\{0,100\}$, for a sufficiently large
fixed integer $C$. Allow $M+h_0$ selections. Ordinary items
will be bounded by four. After filling the capacity, exchanging
in a missing background costs at most four and gains at least
$96/4$ in expectation: the other background successes are
dominated by $\operatorname{Bin}(M-1,1/2)$, which falls below
$k$ with probability $1/2$. Write $J\sim\operatorname{Bin}(M,1/2)$,
$b=\Pr(J=k)=\Theta(M^{-1/2})$, and
\[
 F(z)=\E\min\{z,(k-J)_+\},\qquad
 g(y)=\E F(\operatorname{Pois}(y)).
\]
After the background contribution $100\E\min(J,k)$ the reward
is the integral, in true value, of $\E F(Z)$, with $Z$ the
ordinary exceedance count.

\paragraph{A uniform expansion.}
We need to distinguish a discrepancy in the total mean from
the effect of redistributing that mean among the items.
A Poisson count captures the former but loses the latter.
We keep the quadratic correction for each item and bound
the combined error uniformly over all selections.
Write $D_0$ for the forward difference operator. We have
$D_0F(z)=\Pr(J<k-z)$ and $-D_0^2F(z)=\Pr(J=k-1-z)$.
For $j=0,1,2$ the supremum norm of the $j$th difference of the
binomial mass function on the integers is at most
\[
 (2\pi)^{-1}\int_{-\pi}^{\pi}|2\sin(t/2)|^j|\cos(t/2)|^M\,\dd t
 =O(M^{-(j+1)/2})
\]
by Fourier inversion and a Gaussian bound on the cosine.
This global estimate is useful because Poisson counts are unbounded.
Differentiating the Poisson series gives
$g^{(j)}(y)=\E D_0^jF(\operatorname{Pois}(y))$. In particular
$g'(Y)=1/2+O(b(1+Y))$ and
$-g''(Y)=b+O((1+Y)/M)$ by telescoping from the center.
Take $C$ large enough that $1/3\le g'(Y)\le2/3$ and
$b/2\le-g''(Y)\le 2b$.

For at most $s$ independent indicators of probabilities $0\le q_i\le5p$,
let $Z$ be their sum, $A_j=\sum_i q_i^j$, $\nu=A_1$ and $R=\nu-Y$.
Then
\begin{align}
 \E F(Z)&=g(\nu)-\tfrac12 A_2g''(\nu)
 +O(A_3\|D_0^3F\|_\infty+A_2^2\|D_0^4F\|_\infty)\label{eq:swap}\\
 &=g(Y)+g'(Y)R+\tfrac12 g''(Y)(R^2-A_2)
 +O\bigl(b C^{-1/2}(p^2+R^2)\bigr).\label{eq:scale-local}
\end{align}
For \eqref{eq:swap}, replace independent Poisson summands by
indicators one at a time. Conditional on the other sum $z$,
the indicator gives $F(z)+q_iD_0F(z)$. Taylor expansion of
the Poisson expectation at zero gives the same terms plus
$q_i^2 D_0^2 F(z)/2$ with error at most
$q_i^3\|D_0^3 F\|_\infty/6$. In the quadratic term restore
the other Poisson summands by the same comparison to first order
applied to $D_0^2 F$, at cost at most $A_2\|D_0^4F\|_\infty/2$
before multiplication. Inserting the missing Poisson summand
costs at most $q_i\|D_0^3F\|_\infty$. Summing proves the claim.
For \eqref{eq:scale-local}, Taylor expansion adds at most
$O((|R|^3+A_2|R|)b/\sqrt M)$. Use $|R|=O(sp)$,
$A_j=O(sp^j)$ and $2p|R|\le p^2+R^2$. The constants are
independent of $C,s,p$.

\paragraph{Balancing the items.}
Set $t(x)=\int_0^x1/g'(Y(y))\,\dd y$ and
$\lambda=-g''(Y)/(2g'(Y))$. For each item solve
\[
 4pu_i+u_i^2\int\lambda(q_i^0)^2=4p.
\]
The positive root lies in $(0,1]$ with $1-u_i=O(bp)$.
Use the tail $q_i=u_i q_i^0$ at $t(x)$, placing the remaining
mass at zero. Each positive atom has mass at least $p/2$.
The ratio of positive masses is at most $3.03$ and the two
values differ by at most $3/101$ with the smaller at least
$150/101$, ensuring regularity. For every selection,
$\|R-R^0\|_\infty=O(sp^2b)=O(p/\sqrt C)$.
Integrating \eqref{eq:scale-local} gives
\[
 \begin{aligned}
 W-V(S)&=\int\lambda R^2+
 O\left(\frac b{\sqrt C}\left(p^2+\int R^2\right)\right),\\
 W&=100\E\min(J,k)+4ph_0+\int\left(\frac{g(Y)}{g'(Y)}-Y\right),
 \end{aligned}
\]
where $V(S)$ includes all backgrounds. Since $3b/8\le\lambda\le3b$,
choose $C$ so the yes witness loses at most $\rho bp^2/32$
and every no set loses at least $\rho bp^2/8$. Indeed the
yes squared norm is $O(p^2/C)$ and the no squared norm is at
least $\rho p^2/2$ for large $C$.

All data can be rounded in polynomial bit time. The Poisson
averages are finite sums up to $k$ plus a constant tail since
$F$ is constant from $k$ on. For $e^{-Y}$ compute $e^Y$ by
its positive series and invert: beyond $2Y$ the term ratio is
at most $1/2$, and $O(Y+P+1)$ terms with a sufficiently large
constant give absolute error $2^{-P}$. The factors multiplying
$e^{-Y}$ have size at most $O(k e^Y)$, so $P=O(s+\log s)$
with a sufficiently large constant suffices for inverse
polynomial errors. The spacings are $\Omega(1/s)$, the
denominators $g'(Y)$ bounded below, and the balancing equation
has derivative at least $4p$ on $[0,1]$. Thus rational
approximations and bisection give errors below $s^{-8}$ in
each final value, probability and the threshold $W-\rho bp^2/16$
for large $s$. Use the leftover mass at zero. Coupling the
ordinary outcomes changes any reward by $O(s^{-7})=o(bp^2)$,
preserving the separation and mass condition (the positive
masses before rounding are at least $3p/4$ for large $C$).
Since $V\le100k$, a sufficiently small constant times $bp^2/k$
suffices, proving \eqref{eq:phase}.

\paragraph{Four values with a common probability vector.}
Use the equal-sum triples of Section~\ref{sec:uniform}, with
$s=32K$ ordinary items and $r_0=s/2$ ordinary selections.
Add zero to each triple and give the four outcomes probabilities
$(1-3p,p,p,p)$. Use $M=\lceil Cs^2p\rceil$ backgrounds with
the same vector at $0,100,102,103$, capacity $M+r_0$,
$m=\lfloor3pM\rfloor$ and $k=m+1$. Write
$J\sim\operatorname{Bin}(M,3p)$ and $\sigma^2=3p(1-3p)M$.

Use $s_j,d_j,d_j^*,D_j$ of Section~\ref{sec:uniform} with
$r_0$ in place of $r$. At interval $j$ the two success
probabilities are $s_jp$ and $(s_j+1)p$. With $F_j$ and
$T_{a,b}$ defined using these probabilities, the same conditioning gives
\[
 \Delta F_j(d)=p\Pr(J+T_{d,r_0-d-1}\le m),\qquad
 -\Delta^2F_j(d)=p^2\Pr(J+T_{d,r_0-d-2}=m).
\]
Uniformly, $\E T_{a,b}\le3sp$ for the indicated counts.
For large $C$ the slopes are in $[.45p,.55p]$ and the minimum
second-difference magnitude $\gamma$ is $\Theta(p^2/\sigma)$.
Indeed $\sigma=\Theta(\sqrt C sp)$, so Markov's inequality
puts $T$ below $.01\sigma$ with probability at least $.99$
for large $C$. The binomial distribution function differs
from its normal approximation by $O(1/\sigma)$ by Berry--Esseen
(the sum of third absolute centered moments is at most $\sigma^2$).
Stirling's formula gives mass $\Theta(1/\sigma)$ at the mode,
within one of $m$. Adjacent mass ratios at distance $u\le
.01\sigma+3$ from the mean are $1+O((u+1)/\sigma^2)$ by the
binomial formula, so central masses in this range are comparable.

Use the same endpoint extension and midpoint slopes $\lambda_j$
as in Section~\ref{sec:uniform}, now taking spacings
$p/(L\lambda_j)$. By increasing $C$ these lie in
$[1.75/L,2.30/L]$. Hence ordinary items are bounded by three.
Removing one costs at most $9p$ in expectation. Inserting a
missing background gains at least $97\cdot3p\cdot.45$ since
the other positive backgrounds are dominated by $J$.
Regularity of the ordinary positive values $x<y<z$ follows
from $x>2(y-x)$ and $3(y-x)>z-y$, using the three location
ranges and these spacing bounds. The lowest virtual value is
negative. The background positive virtual values are $96,101,103$.

The integrated linear term is $p\sum_jD_j/L=0$.
A yes solution attains the target value including the integral
above the largest ordinary value. In the no case the loss is
at least $1.75\gamma\sum_j D_j^2/(2L)=\Omega(\gamma)$ by
\eqref{eq:uniform-counts}. The target and minimum curvature
are computed exactly by rational convolution as in
Section~\ref{sec:uniform}, with polynomial bit size since
$M=O(s^2)$ and all trials use multiples of $p$.
The objective is at most $103k$, giving \eqref{eq:phase}.

\subsection{Choosing the rank and the atom mass}
The reduction has two free parameters, the number of ordinary
items and the scale of their probabilities. We must fit the
rank ceiling, respect the mass condition and keep the gap
large enough for the requested accuracy. The following choice
leaves slack in both the rank and the accuracy inequalities.
Suppose $\alpha=\alpha(a,r)>0$ and a time bound with power
$\alpha-\delta$ holds for some $0<\delta<\alpha$.
First let $r>0$. Choose a rational $z$ strictly between
$\alpha-\delta$ and $\alpha$. Choose rational $u$ with
\[
 0\le u<z,\quad u\le a,\quad 2(z-u)<r,\quad 3z-u<1.
\]
Indeed $\max\{z-r/2,3z-1\}$ is strictly below both $z$ and
$a$, so one may take $u=0$ when $a=0$ and otherwise choose
an interior point. Set $D=\lceil s^{1/z}\rceil$ and take
$p$ between $D^{-u}/64$ and $D^{-u}/32$, for example a dyadic
in that interval. Then $sp\to\infty$, $p/2\ge D^{-a}/128$,
$k=O(D^{2(z-u)})\le D^r$ and $s^3p=o(D)$. Thus the requested
accuracy distinguishes the two cases. Rational powers used
for integer rounding can be compared by fixed integer powers.
The running time is $2^{O(s^{(\alpha-\delta)/z})}\operatorname{poly}(s)$,
contradicting SH.

For $r=0$ take the rank-one instances in
Sections~\ref{sec:top-three} and~\ref{sec:top-four}.
Here $\alpha=\min\{a,1/2\}$, the small masses are
$\Theta(1/s)$ and the gap accuracy is $\Theta(s^{-2})$.
The same choice of $z$ gives $D^{-a}=o(1/s)$ and
$D^{-1}=o(s^{-2})$. This finishes the proof of
Theorem~\ref{th:scale}.

\paragraph{A consequence for two values.}
Under cardinality alone, for arbitrary two-point laws the
SH power under $k\le D^r$ is
$\min\{r/2,1/3\}$. The upper bound takes $a=0$.
For positive power, use the same choice of $z$ and $D$ with
the two-point construction of Theorem~\ref{th:bridge}:
$k=\Theta(s^2)$ and accuracy $\Theta(s^{-3})$ suffice there.
The same argument applies to uniform triples by
Theorem~\ref{th:uniform}. For $r=0$ both classes admit exact
polynomial time under cardinality alone.

\subsection{A common triple under one budget}\label{sec:phase-budget}

\begin{theorem}\label{th:phase-budget}
The full power $\alpha(a,r)$ of Theorem~\ref{th:scale} holds
for regular three-value laws with one common ordered probability
vector under a single budget alone. The positive costs may have
ratio at most $1+\eta$ for any fixed $\eta>0$.
\end{theorem}

\begin{proof}
The upper bound follows from Theorem~\ref{th:scale}.
For the lower bound, the common probability vector prevents
us from rescaling individual items as in the three-value
construction. Instead, we charge each item for its integrated
contribution. The key is to assign a single price to a vertex
even when it occurs at different ends of different edges.

For $r=0$ and $\alpha>0$ use the rank-one gap reduction of
Appendix~\ref{sec:top-flow}. With $s$ ordinary items it has
small masses $\Theta(1/s)$ and gap $\Theta(s^{-2})$.
For $\alpha-\delta<z<\alpha=\min\{a,1/2\}$ and
$D=\lceil s^{1/z}\rceil$, we have $D^{-a}=o(1/s)$ and
$1/D=o(s^{-2})$, as in Section~\ref{sec:scale}.
For $r>0$ we prove \eqref{eq:phase}. Order the graph vertices
as in Appendix~\ref{sec:top-flow}: common vertex, option vertices,
coordinate vertices. Thus each edge contributes one at its
earlier endpoint and three at its later endpoint. Only option
vertices can occur in both roles and each has degree four.
The squared residual lower bound for no instances holds for
\emph{every} edge subset.

Fix a small rational $\tau<\min\{1/100,\eta/(10+10\eta)\}$,
place vertex $j$ at $x_j=1-\tau+j\tau/(H+1)$ on the unit
interval, and use the common probabilities $(1-4p,p,3p)$.
An ordinary edge initially has its positive atoms at its two
vertex positions. Put $Y(x)=p\sum_{j:x_j>x}b_j$ and define
$R^0$ by subtracting $Y$ from the sum of the initial tails
of the chosen edges. As before, the yes witness gives $R^0=0$,
while every no set has $\int(R^0)^2\ge\rho_\tau p^2$ for
a fixed $\rho_\tau>0$, by the jumps and spacing.

Use $M=\lceil Cs^2p\rceil$ independent backgrounds on
$\{0,100,101\}$ with the same vector and $k=\lfloor4pM\rfloor$.
For $J\sim\operatorname{Bin}(M,4p)$ set $b=\Pr(J=k)$.
Use $F,g,t,\lambda$ from the three-value proof with this $J$.
The same estimates hold with $\sigma=\sqrt{4p(1-4p)M}$ in
place of $\sqrt M$ and $b=\Theta(1/\sigma)$. Indeed Stirling's
formula gives the central mass and Berry--Esseen gives
$\Pr(J<k)=1/2+O(1/\sigma)$. In Fourier inversion the modulus
of the binomial characteristic function is
$(1-4(4p)(1-4p)\sin^2(t/2))^{M/2}$, bounded by
$\exp(-2\sigma^2t^2/\pi^2)$ on $[-\pi,\pi]$.
Since $\sigma=\Theta(\sqrt C sp)$, the rest of the derivation
of \eqref{eq:scale-local} applies unchanged to every edge subset.

\paragraph{Charging two roles at one vertex.}
Write $L_0(x)=\int_0^x\lambda(y)\,\dd y$. For positive atoms
at auxiliary positions $v<w$ the integrated individual term
after the time change is
\[
 \int(q+\lambda q^2)=p\,U(v)+3p\,V(w),\qquad
 U(v)=v+7pL_0(v),\quad V(w)=w+3pL_0(w).
\]
This follows by taking successive differences of the squared
tail levels $16p^2,9p^2,0$. A vertex used in just one role
has unit price $d_j=U(x_j)$ or $V(x_j)$, respectively.
Leave its position fixed. At an option vertex put $d_j=V(x_j)$,
keep the later role fixed and move the earlier role to
$U^{-1}(V(x_j))$. Both maps increase with slope at least one.
The leftward shift is at most $4pL_0(x_j)=O(bp)$, less than a quarter of
the spacing for large $C$ depending on $\tau$. The selected
tail discrepancy $R$ therefore satisfies
\[
 \int (R-R^0)^2=O(sb p^3)=O(p^2/\sqrt C).
\]
Indeed only the bounded-degree vertices move, over disjoint
intervals of length $O(bp)$, each with change at most $16p$.
Moving the common vertex could have invalidated this estimate.

Charge each edge $i$ the cost $\sum_j a_{ij}d_j$ and give the
ordinary items the budget $\sum_j b_jd_j$. The integrated
individual term of any feasible selection is at most $p$ times
this budget, with equality for a matching witness. For a rational
implementation round each unit price within $s^{-8}$ and use
these same rounded prices in both costs and budget. Feasibility
of the witness remains exact. The integrated upper bound changes
by $O(ps^{-7})$, negligible compared with $bp^2$.

Give each background cost $4(1-2\tau)$ and add the sum of
these costs to the budget. All ordinary costs are between
$4(1-2\tau)$ and $4(1+\tau)$ for large $C,s$, so the ratio
is at most $1+\eta$. A missing background can replace any
ordinary item at no extra cost and dominates it pointwise
under a common outcome index. If no ordinary item remains,
the budget allows all backgrounds. Thus we may always compare
sets containing all backgrounds.

Use the same reference $W$ as before with the background term
replaced by the expected top-$k$ reward of the backgrounds
alone, and $4ph_0$ replaced by $p\widehat B$, where
$\widehat B=\sum_j b_j\widehat d_j$ uses the rounded prices.
For the ordinary subset $S$ write $\widehat c_i=\sum_j a_{ij}\widehat d_j$
and include all backgrounds in $V(S)$. Before rounding values,
\[
 \begin{aligned}
 W-V(S)&=p\left(\widehat B-\sum_{i\in S}\widehat c_i\right)
          +\int\lambda R^2\\
       &\quad+O\left(\frac b{\sqrt C}\left(p^2+\int R^2\right)
                   +ps^{-7}\right).
 \end{aligned}
\]
The slack term is nonnegative and vanishes on the yes witness. The squared norm in the
yes case is $O(p^2/\sqrt C)$ and in the no case is at least
$\rho_\tau p^2/2$ for large $C$. Equation~\eqref{eq:scale-local}
therefore gives a separation of order $bp^2$ as before.
All inverse positions can be computed by bisection to the
same inverse polynomial tolerance, using the piecewise linear
maps above. Rounding values as in the three-value proof
costs $O(s^{-7})$. Regularity follows from the narrow range
of ordinary positive values, whose ratio of masses is three,
and from the background middle virtual value $97$. The
reward is bounded by $101k$, proving \eqref{eq:phase} and
hence the claim.
\end{proof}

\subsection{Randomized schemes}\label{sec:randomized}
The randomized Satisfiability Hypothesis (rSH) excludes
randomized CNF satisfiability algorithms on inputs of length
$L$ with worst-case time $2^{O(L^{1-\delta})}$ for any fixed
$\delta>0$ and success probability at least $2/3$ on each input.
Under rSH every SH-based precision lower bound here also holds
for randomized algorithms with that worst-case time convention
and per-instance success probability at least $2/3$ for returning
a feasible set of the guaranteed value. Indeed
\cite[Theorem~7.1(b)]{sh} gives the randomized version of the
same constant-gap source. The bounded-occurrence transformation
and all subsequent constructions are deterministic. One
approximation call suffices: check feasibility, apply the stated
exchanges and test the returned set against the separating
threshold in the finite instance. In the arrival-time application
this test uses the original discrete scores. The decision is therefore correct whenever the approximation
succeeds.

\section{Open questions}
Can one remove the logarithmic factors in the running time,
even for the expected maximum? The rank ceiling in Theorem~\ref{th:scale}
lets the reduction choose the rank. When the rank is prescribed
and much larger than $D^{2/3}$, the upper bound improves.
What is the optimal dependence on precision in this regime?
For three values at fixed rank under cardinality alone,
the first case left unresolved by our classification is that of
two distinct ordered probability vectors.
Finally, the results concern decisions made before observation.
Allowing later choices to depend on earlier realizations
changes the feasible policies and may change the precision cost.

\paragraph{Disclosure on AI Use.}
ChatGPT, Kimi, and Step contributed to the exploration of the
problem, mathematical reasoning and proof development, literature
searches, computational checks, and the drafting and review of
the manuscript. Additional AI support was used for proof review,
literature checks, editing, and preparation of the preprint.

\appendix
\section{Two possible values per item}\label{sec:top-two}

\begin{theorem}\label{th:top-two}
Let the $n$ independent nonnegative variables have at most two
values each, with all values and probabilities rational in binary.
For the expected maximum under a cardinality cap $K$ alone,
an optimal nonadaptive set can be found in polynomial bit time.
For the expected sum of the largest $k$ values, padding with zeros,
a deterministic $(1-\eps)$-approximation under both $K$ and one
budget with nonnegative binary rational costs and budget takes
\[
 (2k/\eps)^{O(k)}\operatorname{poly}(I)
\]
bit time, where $I$ is the input length, $1\le k\le n$ and $0<\eps<1$.
Either constraint may be omitted. In particular this is an
FPTAS for each fixed $k$, including budgeted ProbeMax.
\end{theorem}

\begin{proof}
Write the values as $a_i\le b_i$, with upper probability $p_i$.
A constant can use equal endpoints and $p_i=1$. We first remove
zero-probability outcomes, discard individually infeasible items
and handle zero capacity or no remaining items directly.

\paragraph{Exact maximum.}
For endpoints $\{0,b_i\}$ this is the dynamic program
of Du, Srikant and Chen \cite[Algorithm~1]{du}. To handle
item-dependent lower values, guess a selected item attaining the highest lower endpoint $a$,
force it and exclude items with $a_i>a$. The maximum is now
the maximum of $a$ and the successful upper endpoints, including
that of the forced item. Scan in decreasing order of $b_i$.
For each suffix and remaining capacity let $V$ be the best
expected maximum with floor $a$, requiring the forced item if
still in the suffix. The empty suffix gives $a$. Skipping uses
the next suffix at unchanged capacity, and taking $i$ gives
\[
 p_i\max(a,b_i)+(1-p_i)V_{\rm next}
\]
at one less unit of remaining capacity. Use only feasible
transitions and forbid skipping the forced item. Success fixes
the maximum regardless of the suffix, so the maximizing suffix
is chosen in advance. Include the empty set among the candidates.

\paragraph{Separating the lower endpoints.}
For general $k$ designate up to $k$ selected items as special.
Keep both their outcomes and replace the lower outcome of every
other selected item by zero. This only decreases the objective.
It is exact for any set if we designate the $k$ largest lower
endpoints, or the entire set when smaller. We will guess rounded
laws for these special items and assign actual items to the
guessed positions during the optimization.

Let $B_0$ be the largest remaining mean. If it is zero we are
done. Try its successive doublings through $nB_0$, one of which
satisfies $B\le\mathrm{OPT}<2B$. Analyze that guess. Put
$\delta=\eps/32$ and $U=B/\delta$. Cap values at $U$ and credit
each selected item its original tail $e_i=\E(X_i-U)_+$ separately.
For every feasible set the capped objective plus these credits
lies between its true value and $(1+4\delta)$ times that value.
Indeed at $t\ge U$ the chance $p$ of any exceedance is at most
$2\delta$ by Markov's inequality. By independence the mean count
of exceedances is at most $-\ln(1-p)\le(1+4\delta)p$, while the
expected count capped at $k$ is at least $p$. Integrate over $t$.

In the capped problem apply the special-item rule above.
Round the two capped endpoints of each special item down in
steps of $\delta B/k$, and its upper probability down in steps
of $\delta B/(kU)$. Under a common uniform draw these changes
only decrease values and cost at most $2\delta B$ in total
expected sum, hence also in expected top-$k$ sum. Guess an ordered
list of at most $k$ such types in $(2k/\eps)^{O(k)}$ ways.
Ordinary successes use their exact capped values, and ordinary
failures give zero. The score is the resulting objective plus the exact
credits of all chosen items. For every completed assignment
it is at most $(1+4\delta)$ times the true value.

Order items by decreasing $b_i$, so $x_i=\min(b_i,U)$ is
also nonincreasing.
For the correct special list there is a solution of score at
least $(1-4\delta)\mathrm{OPT}$ with ordinary success mass
$\mu=\sum p_i\le M=1+8(k+1/\delta)$. Indeed, in the optimum
keep the shortest selected ordinary prefix reaching mass $M-1$,
or all if none does. In the former case the probability of fewer
than $k$ successes is at most $e^{-(M-1)/8}\le\delta$ by
Chernoff. Apply the prefix deletion to the original values after
zeroing
ordinary lower outcomes, before any capping or rounding.
With at least $k$ prefix successes the suffix contributes nothing.
On the complementary event the loss is bounded by the suffix's
own top-$k$ sum, independent of the prefix and of expectation
at most $\mathrm{OPT}$ by feasibility. Thus deletion costs at
most $\delta\mathrm{OPT}$. Capping with credits then preserves
this lower bound, and special rounding costs at most $2\delta B$.

\paragraph{Block summaries.}
For a guessed list let $A_j$ be the $j$th largest rounded
special outcome, padded with zeros. When $s<k$ earlier ordinary
items have succeeded, a success of value $x$ adds in expectation
\[
 w_s(x)=\E(x-A_{k-s})_+ .
\]
Indeed all earlier successes are at least $x$, and their count
is independent of the special outcomes. Set $w_k=0$. Compute
these numbers by integrating $\Pr(A_{k-s}<t)$ from zero to $x$,
using the count distribution of special values at least $t$
between consecutive endpoints. This requires no enumeration of
joint outcomes.

Use a balanced binary tree of height $H=\lceil\log n\rceil$
on all items in the indicated order. For each block record the
law $P$ of its ordinary success count capped at $k$ and the
vector $G_s$ of expected ordinary increments divided by $U$
given incoming count $s$, $0\le s\le k$. An ordinary leaf has
$G_s=p_i w_s(x_i)/U$ and count one with probability $p_i$.
Skipped and special leaves have zero increments and count zero.
Merge left and right laws by capped convolution and use
\[
 G_s=G_s^L+\sum_{j=0}^k P^L_j G^R_{\min(k,s+j)} .
\]
The two blocks share the special outcomes, but the left
ordinary count is independent of both those outcomes and the
right ordinary trials. This suffices for the displayed identity.
Also sum the selected tail credits divided by $U$, denoted by
$T$. The complete score is the sum of the guessed special means
and $U(G_0+T)$. Even in partial assignments the guessed laws
are fixed, so all increments use the same functions $w_s$.

\paragraph{Pruning.}
At a leaf allow skipping, ordinary selection or assignment to
one matching special position. Track the occupied positions by
a mask, merging only disjoint masks and requiring the full mask
at the root. Track cardinality exactly and discard infeasible
choices. Store actual witnesses with exact summaries. Put
\[
 \rho=\frac{\delta^2}{100k^2(M+2)(H+1)},\qquad
 L=\mu+T+\frac{\text{number of leaves in the block}}{n}.
\]
Here $\mu$ is the block's ordinary success mass. Bin $L$ by
powers of $1+\rho$ starting at $1/n$. For lower bin endpoint
$b$, bin each of $T,P_1,\ldots,P_k,G_0,\ldots,G_{k-1}$
in steps of $\rho b$. These coordinates are at most $L$,
since ordinary increments are at most one per success in
normalized units. For each mask, cardinality and collection
of bins keep a cheapest witness. Try all retained child pairs.

Follow the high-score solution above through these replacements,
one level at a time. Its initial total $L$ is at most $M+2$
since $T\le(1+4\delta)\mathrm{OPT}/U<1$. As $L$ is additive, the total never exceeds
$(1+\rho)^{H+1}(M+2)\le2(M+2)$. Each replacement preserves
feasibility and the mask. Its count law changes in TV by at
most $k\rho b$, including the implicit zero coordinate.
In any surrounding assignment the normalized expected increments
after this block lie in $[0,k]$ for every outgoing count.
Thus the change of normalized score is at most
$(2+k^2)\rho b$, counting also the block increments and credits.
Summing over disjoint blocks at each level bounds the total loss
by $2(2+k^2)\rho(H+1)(M+2)U\le\delta B$.
Return the best actual set among all retained full-mask roots
over all guesses, using exact evaluation by integrating the
expected count capped at $k$ between support points. Its value is at
least $(1-5\delta)\mathrm{OPT}/(1+4\delta)\ge(1-\eps)\mathrm{OPT}$.

\paragraph{Bit cost.}
Since $e_i\le B_0$ we have $1/n\le L\le 2n+1$. There are
$O(\rho^{-1}\log(2n))$ scale bins and $O(1/\rho)$ bins per
remaining real coordinate. The rational grid powers have
polynomial bit length in $I,k,1/\eps$. Exact probabilities and
expectations also have polynomial bit length: products of the
per-item probability denominators and common denominators of
the values suffice by expansion over independent outcomes.
Include the guessed rounded laws and their locations in these
denominators, with multiplicity for repeated special types.
The same argument applies to the exact maximum recurrence.
Rational costs are summed and compared exactly. Including pairs
of states, masks and type guesses, the time is bounded by
$(2k/\eps)^{O(k)}(1+\log n)^{O(k)}\operatorname{poly}(I)$.
Maximizing $(1+t)^{O(k)}2^{-t}$ over $t\ge0$ absorbs the
logarithmic factor into $n(2k)^{O(k)}$.
\end{proof}

\subsection{Exact optimization beyond the maximum}

\begin{theorem}\label{th:binary-exact}
For every fixed $k\ge2$, maximizing the expected top-$k$ sum
under a cardinality bound alone is NP-hard even when each
variable has exactly two possible values, one of them zero.
\end{theorem}

\begin{proof}
We ask whether exactly $r$ of the positive integers
$a_1,\ldots,a_m$ sum to $T$, where $1\le r\le m$ and
$1\le T\le A=\sum_i a_i$. This problem is NP-hard by
Subset Sum. Given $d$ positive integers and a target between
one and their sum, add one to each integer, append $d$ copies
of one and increase the target by $d$. Selecting exactly $d$
entries adds the same offset $d$ to every original subset sum.

Put
\[
 H=2^{k-1},\qquad
 \tau=\frac{1}{128(m+1)(k+1)HA^3}.
\]
Use a cardinality bound of $r+k-1$. Each of $k-1$ anchor items
takes value $H$ with probability $1/2$. Ordinary item $i$ takes
value
\[
 b_i=\frac{2HA}{a_i}+\tau(T-a_i/2)
 \qquad\text{with probability}\qquad p_i=\tau a_i .
\]
All other outcomes are zero and all items are independent.
We have $0<p_i<1$, $b_i>H$ and $p_i b_i\le3HA\tau$.
The total ordinary mean is at most $3mHA\tau<H/2$, so any
set missing an anchor earns less in expectation than the
anchors alone. By monotonicity we may fill the remaining
$r$ places.

Fix the ordinary selection $S$ and let $N$ count its successes.
Let $L$ be the realized sum of all selected values minus their
top-$k$ sum. For $N\le1$ there is no loss. For $N=2$ the loss
is $H$ exactly when all anchors succeed and zero otherwise,
so its conditional mean is $H2^{-(k-1)}=1$. Thus $\E L$ agrees
with $\E\binom N2$ up to an error supported on $N\ge3$.
Writing $\lambda=\sum_{i\in S}p_i\le\tau A$, we have
\[
 \E\left[\binom N2\mathbf 1_{\{N\ge3\}}\right]
 \le 3\E\binom N3\le\lambda^3/2 .
\]
The anchors alone fit in the top $k$, so $L$ is at most the
ordinary sum. Conditional on any ordinary success, the chance
of at least two others is at most $\lambda^2/2$ by counting
pairs. Hence
\[
 \E[L\mathbf 1_{\{N\ge3\}}]
 \le \frac{\lambda^2}{2}\sum_{i\in S}p_i b_i
 \le \frac{3mH}{2}(\tau A)^3 .
\]
Together these bounds give
$|\E L-\sum_{i<j,\ i,j\in S}p_i p_j|<\tau^2/8$.

Subtracting the pair sum from the total mean and completing
the square, the expected reward including the anchors is
\[
 C-\frac{\tau^2}{2}\left(\sum_{i\in S}a_i-T\right)^2+R,\qquad |R|<\tau^2/8,
\]
where $C=\frac{(k-1)H}{2}+2HAr\tau+\frac{\tau^2 T^2}{2}$.
Since the residual is integral, the optimum exceeds
$C-\tau^2/4$ exactly in the yes case. All probabilities,
values and the threshold are rational with polynomial bit length.
\end{proof}

\section{Three values with common probabilities}\label{sec:top-flow}

Suppose every $X_i$ takes three values $a_i<b_i<c_i$ with the
same respective probabilities $p_0,p_1,p_2>0$. The ordered
probability vector is part of the input and may vary across
instances. The support points may vary across items.

\begin{theorem}\label{th:top-flow}
For every fixed $k\ge1$, the expected top-$k$ sum with common
probabilities can be maximized exactly under a cardinality bound
in $n^{O(k)}\operatorname{poly}(I)$ bit time.

Under a single budget alone the problem is strongly NP-hard
and has no FPTAS unless $\mathrm P=\mathrm{NP}$. Under SH,
for every fixed $0<\delta<1/2$ there is no deterministic
$(1-\eps)$-approximation in time
\[
 2^{O((1/\eps)^{1/2-\delta})}\operatorname{poly}(I).
\]
For any fixed $\eta>0$ these lower bounds hold with positive
integer costs of ratio at most $1+\eta$. All distributions can
be regular, with exactly three values in $[0,1]$ and
$p_1,p_2=\Theta(1/n)$. Values and probabilities each have a
common polynomially bounded denominator.
\end{theorem}

\subsection{A threshold and two chains}

By monotonicity we may select exactly $K$ items, capping $K$
at $n$. If $K\le k$, take the $K$ largest means. Otherwise
guess the $k$ selected items with largest $a_i$, breaking ties
by index. Force these items and exclude all other items that
would precede the last of them in this order. In the remaining
list replace the lowest outcome of each item by zero. This
preserves the objective on every completion, since the $k$
forced values always weakly exceed each replaced outcome.
Discard infeasible guesses. The cases in which the entire
remaining list is required are immediate.

Among optimal completions of a guess choose one maximizing
the sum of $b_i+c_i$ over its selected remaining items.
Let $t$ be the largest $b_i$ of any unselected item in the
remaining list. All items with $b_i>t$ are selected. No item
with $c_i<t$ is selected: an unselected item with $b_i=t$
dominates it in all three outcomes and strictly increases
the tie-breaking sum. This exchange uses a coupling by the
same outcome index, independent of all other items.

Enumerate $t$ among the middle values. Force the items with
$b_i>t$ and discard those with $c_i<t$. Together with the
original $k$ forced items we now have a fixed set and must choose
$r$ more items from a list $J$ satisfying
\[
 b_i\le t\le c_i\qquad(i\in J).
\]
Skip choices with $r\notin[0,|J|]$. There is no need to insist
that an item with $b_i=t$ be omitted: every completion is
feasible and one branch contains an optimum.

\paragraph{Concavity at each value threshold.}
Integrate the expected number of selected values above $x$,
capped at $k$, over $x\ge0$. This gives the expected top-$k$
sum, with zeros for missing terms. Split the integral at all
support points, at zero and at $t$, stopping at the largest
support point. Use the left endpoint $x$ of each interval
and let $Z_x$ count the fixed items above $x$.

For $x<t$, an item in $J$ exceeds $x$ with probability $p_2$
or $p_1+p_2$, the latter exactly when $b_i>x$. For $x\ge t$
the probabilities are zero and $p_2$, the latter exactly when
$c_i>x$. In either case denote the two probabilities by
$\alpha<\beta$. If $j$ of the $r$ chosen items use $\beta$,
the integrand is
\[
 f_x(j)=\E\min\{k,Z_x+
          \operatorname{Bin}(j,\beta)+
          \operatorname{Bin}(r-j,\alpha)\},
 \qquad 0\le j\le r,
\]
with independent summands. Its forward difference is
\[
 f_x(j+1)-f_x(j)
 =(\beta-\alpha)\Pr\{Z_x+\operatorname{Bin}(j,\beta)
                 +\operatorname{Bin}(r-j-1,\alpha)<k\}.
\]
The count in this probability is stochastically nondecreasing
in $j$ by coupling each upgrade from $\alpha$ to $\beta$.
Thus $f_x$ is discretely concave.

\paragraph{An integral flow.}
Write $s=|J|$. Order $J$ twice, by decreasing $b_i$ and by
decreasing $c_i$, with respective ranks $u_i,v_i$ starting
at one. Each threshold above counts the chosen items in a
prefix of one order. For each prefix length $j$, sum the
functions $f_x$ assigned to that prefix, weighted by their
interval lengths, obtaining concave functions $F_j,G_j$
for the two orders. Empty prefixes contribute constants.
Ties cause no problem because a threshold includes a whole
tie class or none of it.

Use vertices $U_0,\ldots,U_s$ and $V_0,\ldots,V_s$ and send
$r$ units from $U_s$ to $V_s$. For each item give the arc
$U_{u_i-1}\to V_{v_i-1}$ capacity one and cost zero.
For $1\le j\le s$ give the arcs
\[
 U_j\to U_{j-1},\qquad V_{j-1}\to V_j
\]
costs $-F_j(h)$ and $-G_j(h)$, respectively, at flow $h$.
Indeed a unit using item $i$ traverses the arc on the first chain
of index $j$ exactly when $u_i\le j$, and the corresponding arc on the second exactly
when $v_i\le j$. Thus the chain flows are precisely the
prefix counts. Each integral flow selects $r$ distinct items,
and each such selection induces a flow whose cost is the
negative objective up to a common additive constant.

Replace each convex cost by $r$ parallel unit arcs with its
successive marginal costs, omitting the constant at zero.
The marginal costs are nondecreasing, so ordinary integral
minimum-cost flow solves the branch. For a prescribed selection,
using the cheapest required arcs on each chain realizes its
convex cost up to the omitted constants. All integrands can be
computed by convolving independent binary laws, merging counts
at least $k$. Products of the input denominators, with the
common probability denominator raised to at most the $n$th
power, suffice for polynomial bit length, including interval
lengths after clearing the value denominators. The flow
instances have polynomial size and their costs can be scaled
to integers of polynomial bit length. Since omitted constants can depend on the branch, we evaluate
each returned set exactly under the original objective. Taking
the best such set
over the at most $\binom nk n$ guesses (and the immediate
cases) proves the algorithmic claim.

\begin{theorem}\label{th:two-flow}
With a cardinality bound alone and two possible values per
item with common ordered probabilities, expected position
welfare can be maximized exactly in polynomial bit time for
arbitrary nonincreasing nonnegative weights.
\end{theorem}

\begin{proof}
Use the two orders directly on the lower and upper endpoints,
without first guessing any $k$ items. Choose an optimum of
size $K$ maximizing the sum of its endpoints. If $K<n$, let
$t$ be the largest lower endpoint of an unselected item.
All items with lower endpoint above $t$ are selected and,
by the same exchange, none with upper endpoint below $t$ is.
Enumerate $t$ and fix these decisions. For the remaining
items the two possible exceedance probabilities are the common
upper mass and one below $t$, and zero and the upper mass
above $t$, using the same strict exceedance convention at $t$.
Thus the same two chains apply. Each threshold objective is
now a nonnegative linear combination of the concave cap
objectives $f_x$, since $W$ is a mixture of caps up to scaling.
Their rational coefficients have polynomial bit length.
There are at most $n$ branches and no rank-dependent enumeration.
The case $K\ge n$ is immediate.
\end{proof}

\subsection{A budget with nearly equal costs}

We use the edge construction in Section~\ref{sec:top-three}.
Write $P$ for its number of Boolean and slack pairs, so there
are $8P$ edges and $H=\Theta(P)$ vertices with targets $b_j$
of total $16P$. In this subsection $a_{ij}$ denotes the
contribution of edge $i$ to vertex $j$. Order the common
vertex first, then the option vertices, then the coordinate
vertices. Every edge now contributes one at its earlier
endpoint and three at its later endpoint.

If every assignment violates at least $u$ clauses, then for
\emph{any} edge subset $S$, writing
$r'_j=\sum_{i\in S}a_{ij}-b_j$, we have
\[
 \sum_j(r'_j)^2\ge u/(6B),
\]
where $B$ bounds the number of occurrences of a variable.
Indeed the repair in Section~\ref{sec:top-three} changes
each failing option vertex to its alternative edge, changing
the coordinate vector by at most nine per failing vertex.
For the set $F$ of failing vertices and the repaired option
residual $r$, this gives
$3\|r\|_1\le\|r'_{\rm coord}\|_1+9|F|\le9\|r'\|_1$.
The clause bound applies to any repaired option subset. Neither step needs a prescribed
number of edges. In the satisfiable case an exact match exists.

Choose a fixed integer $A\ge\max\{100,1/\eta\}$ and put
\[
 L=(A+1)H,\qquad l_j=AH+j,\qquad \theta=1/(32P).
\]
Give ordinary item $i$ cost $d_i$ and use budget $D_0$ where
\[
 d_i=\sum_j l_j a_{ij},\qquad D_0=\sum_j l_j b_j.
\]
All costs lie between $4AH$ and $4(A+1)H$. The purpose of
the costs is to control the linear term while keeping the
two jumps of every log CDF identical across items.

For $0\le a<L$ put
\[
 x_{ia}=\theta\sum_{j:l_j>a}a_{ij},\qquad
 y_a=\theta\sum_{j:l_j>a}b_j,\qquad
 t_0=0,\qquad t_{a+1}=t_a+e^{y_a}/(4L).
\]
Give item $i$ CDF $e^{-x_{ia}}$ on $[t_a,t_{a+1})$,
zero below zero and one from $t_L$ onwards. For endpoints
$j<j'$ its values are $0,t_{l_j},t_{l_{j'}}$ and its
ordered probability vector is
\[
 (e^{-4\theta},\ e^{-3\theta}-e^{-4\theta},\
                     1-e^{-3\theta}).
\]
In particular $0\le y_a\le1/2$ and even the sum of $x_{ia}$
over all edges is at most one.

For a feasible $S$ write $z_a=\sum_{i\in S}x_{ia}-y_a$,
$z_L=0$, $V(S)=\E\max_{i\in S}X_i$ (zero for the empty set)
and $V_*=t_L-1/4$. Integration gives
\[
 V_*-V(S)=\frac1{4L}\sum_{a=0}^{L-1}(e^{-z_a}-1),
 \qquad
 \sum_{a=0}^{L-1}z_a=\theta\left(\sum_{i\in S}d_i-D_0\right)\le0.
\]
Thus the linear term in the loss is nonnegative. Since
$|z_a|\le1$ and $z_{l_j-1}-z_{l_j}=\theta r'_j$, we obtain
\[
 V_*-V(S)\ge\frac1{8eL}\sum_{a=0}^{L-1}z_a^2
 \ge\frac{\theta^2}{32eL}\sum_j(r'_j)^2
 \ge\frac{\theta^2 u}{576BL}.
\]
An exact match uses precisely the budget and attains $V_*$.

\paragraph{Common probabilities at every rank.}
For $k>1$ add $k-1$ independent items with the same ordered
probabilities and values $13/16,15/16,121/128$,
all in $[0.8,0.95]$. Give each cost
$d_{\min}=\min_i d_i$ over ordinary items and increase the
budget by $(k-1)d_{\min}$. The cost ratio is unchanged.
Every added value exceeds $t_L\le e^{1/2}/4<e/4$. If an
added item is missing and an ordinary item is present, replace
the latter by the former at no increase in cost. If no ordinary
item remains, the budget increment alone pays for all the
added items. These deterministic operations never decrease
the realized top-$k$ sum, so they preserve both optimality
and any approximation guarantee. Once all added items are
present the ordinary budget is exactly $D_0$, and the objective
is the expected sum of the added items plus $V(S)$.

For ordinary positive values $v<w$ we have
$v\ge AH/(4L)$ and $w-v\le e^{1/2}H/(4L)$.
The common ratio $p_2/p_1$ is at most $3e^{4\theta}<4$.
Thus the middle virtual value $v-(w-v)p_2/p_1$ is positive,
whereas the first is negative. For an added item the first
virtual value is $13/16-(p_1+p_2)/(8p_0)$ and the middle one
exceeds $15/16-4/128>13/16$. In both cases the last virtual
value exceeds the middle one.

\paragraph{Encoding and gap.}
Let $n=8P+k-1$ and $g=\theta^2 u_0/(576BL)$, where $u_0=1$
or a fixed positive fraction of the clause count $M$ as in
Section~\ref{sec:top-three}. Apply the dyadic rounding there
to the ordinary values and round the two upper probabilities
\emph{once} for all $n$ items, assigning the remaining mass
to the lowest value of each. Keep the added values exact.
Value errors at most $2g/1000$ and probability errors at most
$2g/(1000n)$ per upper atom change the expected ordinary
maximum by less than $g/50$ uniformly by coupling. The strict
regularity inequalities, the ordering and the three atoms
persist for large $M$. Small instances can be decided directly.
The rounded expected sum of the added items is a known common
offset. Complete any returned set by the exchanges above and
subtract this offset. With $\eps=g/(4k)$ the approximation
loss is at most $g/4$, so comparing the remaining expected
maximum with $V_*-g/2$, computing $V_*$ within $g/50$, separates
the two cases. The rounded maximum is exactly evaluable by
integrating a product of rational CDFs.

As in Section~\ref{sec:top-three}, the common denominators
are polynomially bounded, and here the integer costs and
budget are polynomially bounded as well. The ordinary reduction
has $g=\Theta(M^{-3})$, proving strong NP-hardness and excluding
an FPTAS unless $\mathrm P=\mathrm{NP}$. The bounded-occurrence
gap reduction under SH has $g=\Theta(M^{-2})$, so the claimed
forbidden running time would yield a
$2^{O(M^{1-2\delta})}\operatorname{poly}(M)$ algorithm for
that gap problem. This proves Theorem~\ref{th:top-flow}.

\section{A common triple at an input rank}\label{sec:roof}

\begin{theorem}\label{th:roof}
With a cardinality bound alone and a common three-point
probability vector, the expected top-$k$ sum has a deterministic
$(1-\eps)$-approximation in bit time
\[
  2^{O(\eps^{-1/3}\log^{O(1)}(2/\eps))}\operatorname{poly}(I).
\]
The probabilities may depend on the input. In view of
Theorem~\ref{th:uniform} under SH no deterministic algorithm can
decrease the power $1/3$ by a fixed positive constant.
\end{theorem}

Write $a_i<b_i<c_i$ for the three values with respective
probabilities $p_0,p_1,p_2$. When two probabilities are tiny,
a scan may have to process two changes of the same item in
different orders. If these are changes at $b_i,c_i$, a
dominance argument separates the orders. For $a_i,b_i$ the
third value can carry an additional reward and the exchange
need not work. We instead use an LP that permits mixing
different prefix counts separately at every threshold. We
bound the improvement possible from mixing and round both
orders simultaneously.

\subsection{The error of mixing prefix counts}\label{sec:roof-lemma}

At a fixed threshold let $N$ be the number of selected
items whose largest value reaches it. Count failures among
these $N$ items. Some have fixed failure probabilities in
$[0,p]$. Of the rest, $v$ have failure probability
$p=p_0+p_1$, another $u-v$ have probability $p_0$, and the
remainder never fail. Write
\[
 G(z)=G_*(z)(1+p_0(z-1))^{u-v}(1+p(z-1))^v,\qquad
 M=M_*+p_0u+p_1v ,
\]
where the stars refer to the fixed failures and $M$ is the
total failure mean. At integer counts let $g(u,v)$ be the
expected number of successes capped at $k$. If $N\le k$ it is
affine. Otherwise, with $j=N-k-1\ge0$, it is
\[
 g(u,v)=N-M-[z^j]\,G(z)/(1-z)^2 .
\]
Indeed the coefficient is the expected positive part of
$N-k$ minus the failure count. Use the same coefficient formula
for real counts $0\le v\le u$ with $u$ at most the number of
unfixed items. We will only use the extension in the proof.

Exact concavity would be too much to ask. For example, set
$N=4,k=2,p_0=p_1=1/10$ with no fixed trials. At $(u,v)$
equal to $(2,2),(3,1),(4,0)$ the mean number of failures
is always $2/5$, yet the capped expectations are respectively
$2,999/500,9981/5000$. The average of the two endpoint rewards
exceeds the middle reward by $1/10000$.

\begin{lemma}\label{lem:roof}
Let $d$ be large, $p\le 1/8$ and $N\le 2^{2d}$.
Consider a segment of counts on which each of $u,v$ is either
identically zero or lies in one interval $[2^i,2^{i+1}]$,
$i\ge0$. At one endpoint let $S=\sqrt{1+M}$. Assume
\[
 B_0=p_0|\Delta u|+p_1|\Delta v|\le d^3 S ,
\]
where the increments run along the entire segment.
With the segment parametrized by $t\in[0,1]$, throughout it
\[
 \frac{d^2g}{dt^2}\le O(d^{30}p^2/S)+2^{-10d}.
\]
If both increments have modulus at most one, the absolute
second derivative is $O(p^2/S)$.
\end{lemma}

\begin{proof}
All $1+M$ on the segment are comparable to $S^2$, and
$B_0\le M$ at every point. Put $w=z-1$,
$a=p_0\Delta u+p_1\Delta v$. On $|z|=1$,
\[
 H=\frac{\partial_t\operatorname{Log} G}{w}
  =\Delta u\,\frac{\operatorname{Log}(1+p_0w)}w+
    \Delta v\int_{p_0}^p\frac{dx}{1+xw}
  =a+bw+O(p^2 B_0 |w|^2),\qquad |b|\le p B_0.
\]
Here $\operatorname{Log}$ denotes the analytic logarithm
vanishing at one, applied to each factor separately. This integral form is
important when $p_1$ is very small. Thus
\[
 g''=-[z^j]GH^2,\qquad
 H^2=a^2+2ab w+O(p^2 B_0^2 |w|^2).
\]
These analytic functions are regular on a neighborhood of
the closed disk. For each fixed $\ell=0,1,2,3$ the circular
average of $|w|^\ell|G|$ is $O_\ell(S^{-\ell-1})$:
each factor of probability $x$ has modulus squared
$1-x(1-x)|w|^2$. Integration of the resulting Gaussian bound
gives the estimate, also for bounded $S$. This proves the
absolute bound for unit increments.

Round $u,v$ to neighboring integers using the same uniform
shift before taking floors. This preserves their order and
their means. Write $\bar G$ for the average resulting generating
function and $P_i=[z^i]\bar G$, using zero for negative indices.
The change of the logarithm is $O(p|w|)$ and has mean zero.
Consequently $|\bar G-G|\le O(p^2|w|^2)|G|$.
Using the circular bounds for the remainder and for this
replacement gives
\begin{equation}\label{eq:roof-derivative}
 g''\le -a^2P_j+2|ab||P_{j-1}-P_j|+O(p^2B_0^2/S^3).
\end{equation}
In particular no positivity of fractional binomial coefficients
has been assumed.

If $M\ge d^4$, then
\[
 |P_{j-1}-P_j|\le O(d/S)P_j+2^{-30d}.
\]
To see this, for each rounded list independently activate a
trial of probability $x$ with probability $2x$, and flip a
fair coin on activation. The number $l$ activated has mean
$2M+O(p)$. Except with probability $\exp(-\Omega(M))$ it lies
between $M$ and $4M$. Conditional on $l$, at indices
$|j-l/2|\le d\sqrt l$ the ratio of the two consecutive
binomial masses is $j/(l-j+1)=1+O(d/S)$. Outside this interval
both masses are $\exp(-\Omega(d^2))$ by the binomial tail
bound. Average to prove the claim. Also $P_j=O(1/S)$ by
the circular estimate. Since $|ab|\le pB_0^2\le pN^2\le2^{4d}$,
the contribution of the additive error is at most $2^{-10d}$
for large $d$. Completing the square in
\eqref{eq:roof-derivative} gives an upper bound
$O(d^2 b^2/S^3+p^2 B_0^2/S^3)+2^{-10d}$ as required.

Now suppose $M<d^4$. For $j>d^6$ both masses are
$2^{-30d}$ or smaller by a Chernoff bound. If $M\le 8d^6p$,
use $|ab|\le p M^2\le64d^{12}p^3$ and $S=O(d^2)$.
The cross term is then $O(d^{14}p^2/S)$ and the remainder
is $O(d^6p^2/S)$ by $B_0\le d^3S$. Otherwise, for $1\le j\le d^6$,
\[
                       P_{j-1}\le (2j/M) P_j .
\]
Indeed, in each rounded list every set of $j-1$ failures has
total probability parameter at least $M-2p-(j-1)p\ge M/2$
outside it. Add one failure, multiplying the configuration
probability by the corresponding odds, and sum. Each enlarged
set occurs $j$ times. The inequality is trivial for $j=0$.
Thus $|b||P_{j-1}-P_j|\le O(p d^6)P_j$, since $B_0\le M$.
Completing the square again and using $S=O(d^2)$ gives
the stated bound.
\end{proof}
\subsection{Finding the middle interval}

\begin{proof}[Proof of Theorem~\ref{th:roof}]
Cap $K$ at $n$, take exactly $K$ items, and assume $K>k$.
By Theorem~\ref{th:jump} we need only $k<\eps^{-2/3}$.
Use the grid and the guesses $B$ of Section~\ref{sec:jump}, but take
\[
 D_0=1+\lceil\log(1/\eps)\rceil,\quad
 h=1/\lceil D_0^{100}/\eps\rceil,\qquad d=\lceil\log(1/h)\rceil.
\]
It suffices to prove the result for large $D_0$, using the
general algorithm for bounded $D_0$. For the correct guess,
$B\le\mathrm{OPT}<2B$. The score $Q$ from that section
approximates every feasible value to within $O(h)\mathrm{OPT}$.
Use indices $0,\ldots,J$ for the rounded values, rounding down
in steps of $\Delta=hB/k$ and clipping at $J= k/h^2$.
The remainder above $U=J\Delta$ contributes an additive credit.
When referring to a grid index we use $a_i,b_i,c_i$ also for
these indices, which may coincide. A type is the triple of
indices. Among copies of any type we can always prescribe
the largest available credits first when fixing copies of
that type. Swapping a copy into a selection does not change
any grid probability. This observation also applies when
only some selected copies are fixed, by swapping roles
between copies already selected. Skip infeasible guesses,
including insufficient copies, inconsistent histograms,
empty count polygons and infeasible linear programs. When
fixing the selected count of an entire class, exclude every
other member of that class.

We will use the exact optimization from Section~\ref{sec:top-flow}
when a set is fixed and every other available item has its
lowest value set to zero. In this step use actual values for
the fixed items and actual second and third values for the
others. The proof there after guessing the largest lowest
values applies to any independent fixed background. Only the
remaining candidates participate in dominance exchanges, and
the fixed items enter the flow costs through $Z_x$.
If $k\le h^{-1/3}$, guess the types of the $k$ selected items
of largest lowest grid value in an optimum. Fix these copies
and set all other lowest values to zero. In the corresponding
swapped optimum this does not affect the capped count at any
grid point. No lowest value exceeds $U$ by the singleton
bound. Hence the modified instance has a witness of value
at least $\mathrm{OPT}-O(h)\mathrm{OPT}$. The grid comparison
still holds after decreasing lowest values since this only
decreases tail probabilities. Restoring values can only help. Assume henceforth $k>h^{-1/3}$.

For the optimum let $\mu_x,V_x$ denote the mean and variance
of the number reaching grid index $x$. Call a point central if
\[
 |\mu_x-k|\le 100\sqrt{d(V_x+10^6 d)}.
\]
Take the interval $[s,e]$ spanned by the central points,
guessing its endpoints. Points before it are on the high side
and those after on the low side, and a jump across the
whole central range can leave no central point. To justify
this description, note that for $x<y$,
\[
 |V_x-V_y|\le\mu_x-\mu_y
\]
by the Lipschitz property of $p(1-p)$.
The right side of the central test as a function of $V_x$
has derivative at most $1/20$, so neither boundary can be
crossed twice in opposite directions. On the high side score
the constant $k$ and on the low side score $\mu_x$.
Bernstein's inequality gives absolute error at most $h^{10}$
per point: on the high side bound the loss by $k\Pr(Y<k)$,
and on the low side by $\mu_x\Pr(Y\ge k)$ as in
Section~\ref{sec:jump}. Here $Y$ is the count at the point.
Thus preserving the probability histograms at the last high
and first low points suffices for the whole outer comparison.
Omit nonexistent boundaries throughout. If the middle is empty,
guess the split and the histograms at these two points,
maximizing the additive score with these constraints by an
ordinary item scan with exact counts. This takes polynomial
time in $I,1/h$ since only four probabilities occur at a point.

For a nonempty middle, $\mu_x=k+O(\sqrt{kd})$ throughout,
since $V_x\le\mu_x$ and $k>h^{-1/3}$. Its total length in
value units is $O(B/k)$ by \eqref{eq:top-min} and the bound on
$Q$ of the optimum. More precisely, for
$R=\min_{s\le x\le e}\sqrt{1+V_x}$ we have
\begin{equation}\label{eq:roof-width}
 \mu_s-\mu_e=O(\sqrt d R+d).
\end{equation}
Indeed the maximum variance exceeds the minimum by at most
$\mu_s-\mu_e$, so the endpoint inequalities imply this bound
by solving a quadratic inequality.

Call a value internal if its index lies in $[s,e)$.
We will often prescribe all selected items with a given
internal value coordinate, by guessing their full types and
excluding all further such items. A coordinate of mass $q$
accounts for at most $(\mu_s-\mu_e)/q$ selected copies.
When the remaining items each have at most one internal
coordinate, optimization of the grid score with the two
outer scores is polynomial in $I,1/h$. Indeed, guess the
histograms at $s,e$ and the two outer boundaries and process
the remaining items in order of their unique internal change,
putting unchanged items last. Record the selected cardinality
and the running counts for these four histograms. Discard
a transition as soon as a running count exceeds its guessed
total. Thus every reconstructed histogram is nonnegative. At each
middle point use the guessed initial histogram minus the
initial histogram of the processed prefix plus its final
histogram, adding the fixed items' actual histogram separately.
This is the prefix identity of Section~\ref{sec:jump} applied
to the unfixed items. Charge the exact capped expectation
when the scan reaches that point. Add all linear credits at
selection and require all guesses at the end. Future charges
depend only on the recorded counts, so keeping a highest
scoring prefix in each state suffices.

\paragraph{A large middle or lowest mass.}
If $p_1\ge1/3$, prescribe all internal $b_i$. No remaining
item can have both $a_i$ and $c_i$ internal. Apply the scan.
If $p_0\ge1/3$, prescribe all internal $a_i$.
For $a_i\ge e$ guess selected counts by their probability
at $e+1$ (one class if absent) and fix the items of largest
additive low-side reward including the tail in each class.
This preserves the entire middle and the high side and
preserves the first low histogram. Thus it loses at most
$O(Uh^{10})$ in the grid score.

For $a_i<s$ and $s>1$, fix also the types of up to
$L=\lceil10^7\sqrt{kd}\rceil$ selected copies with $a_i=s-1$,
taking all such copies if fewer. Set every remaining lowest
value to zero. This leaves middle and low scores unchanged
on the witness. At $s-1$ either its histogram is unchanged
or its mean is at least $\mu_s+L/3$, enough for the high
test since $V\le\mu$ and $\mu_s=k+O(\sqrt{kd})$
(with deviation at most $200\sqrt{kd}$ for large $d$).
Thus setting the values to zero costs at most $O(Uh^{10})$
more on the grid. When $s=1$ the remaining lowest values
already have index zero. Use exact optimization with the
fixed background as above. This last optimization needs
no histogram constraints because actual truncated values
give a lower bound for every completion.

\paragraph{A large highest mass.}
It remains to consider $p_2\ge1/3$. Write $p=p_0+p_1$.
At most $3\mu_x=O(k)$ selected items are active ($c_i\ge x$)
at a middle point and their failure probabilities are at most
$p$. Thus $R^2=O(1+kp)$. If $p\ge R h^{1/3}$, prescribe
the items having an internal $c_i$ or an internal coordinate
of the larger of $p_0,p_1$. This involves
$O(dh^{-1/3})$ items by \eqref{eq:roof-width}, leaving the
single-change scan. The algorithm need not know $R$:
try this scan up to the stated bound and the following LP
independently. In the remaining analysis
\[
 p<Rh^{1/3},\qquad p=O(kh^{2/3}),\qquad
 p^2/R=O(kh).
\]
The second inequality follows by squaring the first and using
$k>h^{-1/3}$. In particular $p\le1/8$ for large $D_0$ since
$k<\eps^{-2/3}$.

\paragraph{Two orders and a linear program.}
Prescribe the selected items having an internal $c_i$.
For $c_i<s$ fix counts by probability at $s-1$ if present,
choosing any copies. These items have no middle or low reward.
If $e<J$, prescribe also up to $L$ selected copies with
$c_i=e$, specifying full types. If fewer, exclude all further
copies with $c_i=e$. In the other case the drop at $e+1$
is at least $L/3$, so preserving the mean at $e$ will suffice
for the entire low side. The remaining candidates all have
$c_i\ge e$. Fix their required number and the selected counts
\[
 u_x=\#\{i:a_i<x\},\qquad v_x=\#\{i:b_i<x\}
\]
among them at $s,e$ and at the adjacent outer points, by
guessing. At $s-1$ this fixes the histogram, and likewise
at $e+1$ if all remaining candidates have $c_i>e$.
The alternative drop of $L/3$ ensures the low test by the
same constants as on the high side.

At each middle point use Lemma~\ref{lem:roof} with the fixed
active items included in $G_*$, and with $u=u_x,v=v_x$.
The active count $N$ is known. Before enumerating any splits,
discard branches with $N>2^{2d}$ at any middle point. On the
correct branch $N=O(k)$ so this never happens. Guess for each prefix count
where it reaches each power of two, using the disjoint bands
$[2^i,2^{i+1}-1]$ and the singleton zero.
Each resulting bound is an integer interval (intersect also
with the bounds given by $s,e$). This takes $O(d)$ grid indices
since there are at most $2^{2d}$ remaining selections.
For each point the rectangle of allowed counts, intersected
with $0\le v\le u$ and the selection count bound, satisfies
two properties on the correct branch.
First, the failure mean $M$ including the fixed items is
within a factor two of the optimum's at that point, with zero
preserved. Hence $\sqrt{1+M}\ge R/\sqrt2$.
Second, for any two pairs in this polygon,
\[
 p_0|\Delta u|+p_1|\Delta v|
 \le p_0(u_e-u_s)+p_1(v_e-v_s)
 \le \mu_s-\mu_e\le d^3\sqrt{1+M},
\]
by \eqref{eq:roof-width} for large $d$.

Introduce fractional selection variables in $[0,1]$ for the
remaining candidates. Impose the guessed counts at the endpoints
and adjacent outer points as equalities and the dyadic bands
as integer lower and upper bounds on the fractional prefix sums.
At each middle point introduce a separate probability vector
on all integer pairs in its polygon. Require its two means
to equal the corresponding fractional prefix sums.
Maximize the integrated expectation of $g$ under these vectors
plus the linear low-side and tail terms and the high constant.
An integral witness can use point masses, so on the correct
branch the LP dominates the witness score. All coefficients
are rational by convolution. We never need fractional powers
in the algorithm.

Decompose the fractional selection into integral selections
that round every prefix sum of the two orders to a neighboring
integer. Use the two chains of Section~\ref{sec:top-flow},
now ordered by increasing $a_i$ and increasing $b_i$, with
the given fractional item flows. Bound every chain arc by
the floor and ceiling of its fractional flow. The resulting
flow polytope is integral. Here we use a single zero-cost
arc for each chain segment, without a parallel-arc expansion. A polynomial decomposition follows,
for example, by finding an integral flow on the minimal face
of the current point and extending the segment from that flow
through the point until another bound becomes tight. This
iterates at most once per dimension. Equivalently for integer
bounds and a common denominator, subtract the largest possible
integer number of copies of the integral flow from the scaled
point, scaling down the bounds by the same number of copies.
Unless finished, a new bound is tight since all nonzero slacks
of the integral flow are one. Thus denominators stay polynomial
in bit length. Prefixes used in the LP retain all integer
bounds, and $v_x\le u_x$ holds for every selection.

The same decomposition serves every threshold even though the LP
can use a separate mixture at each. At a middle point expand $g$ from the common fractional pair.
For the LP distribution the linear term averages to zero and
Lemma~\ref{lem:roof} bounds its gain by
$O(d^{30}p^2/R)+2^{-10d}$. For the flow decomposition the
linear term again averages to zero and the absolute bound
for unit increments gives loss $O(p^2/R)$. All other scores
are linear or constant. Averaging the integral selections thus
loses at most $O(d^{30}hk)$ per middle point before integration.
The total loss is $O(d^{30}hB)$ by the length bound. The outer
errors and the grid approximation cost $O(h)\mathrm{OPT}$.
This error analysis is needed only for the branch containing
the optimal witness. Discard infeasible branches and compare
all returned feasible sets by exact evaluation of the original
objective.
As $d=O(D_0)$ the total loss is at most $\eps\,\mathrm{OPT}$
for sufficiently large $D_0$.

Each full type comes from a grid of size polynomial in $1/h$.
We guess $O(dh^{-1/3})$ types at most, and only polynomially
many possibilities per histogram at a constant number of
boundaries. Even the extra dyadic splits take
$2^{O(d^2)}$ guesses. Each scan, flow or rational LP has
polynomial bit complexity in $I,1/h$, proving the claim.
\end{proof}

\section{A constant number of probability vectors}\label{sec:types}

At fixed rank, Theorem~\ref{th:top-flow} gives an exact
polynomial-time algorithm when all three-point distributions
share one probability vector. Allowing just five vectors
already rules out a fully polynomial approximation scheme
unless $\mathrm P=\mathrm{NP}$.

\begin{theorem}\label{th:types}
For each fixed $k\ge1$, under a cardinality bound alone,
three distinct values per item and at most five different
ordered probability vectors suffice for strong NP-hardness
and for excluding an FPTAS unless $\mathrm P=\mathrm{NP}$.
The vectors may depend on the instance.
\end{theorem}

\begin{proof}
We reduce from cubic monotone one-in-three satisfiability
\cite[Section~3.1]{mr}. Each variable has three occurrences. Build two copies
of the incidence graph, with variables on the left and clauses
on the right. Ordinary edges have weight one at each endpoint.
Replace each incidence by an odd path with internal targets
one. A variable has target three. It has one additional,
special edge of weight three at the variable and one at a
new right vertex. Join the two new right vertices of each
variable by an even ordinary path. Give both ends and all
internal vertices of this path target one. Clause targets
are one in the first copy and two in the second.

To meet the targets an incidence path alternates, so the
selection bits at its two ends agree. Each variable uses all
three incidences or only the special edge. On the joining
path the end bits are complementary, forcing opposite truth
values in the two copies. Thus meeting all targets is equivalent
to satisfiability. Every edge contributes one at its right
end, so the required cardinality $H$ is the sum of right
targets. This is at most the number $n$ of edges since no
right target exceeds its degree.

\paragraph{Routing with four translations.}
We give the embedding details since the number of vectors
depends on the allowed edge directions. Use a three-dimensional
integer grid. At each site $x$ put a left and a right vertex.
Join the left vertex to the right vertex at the same site and
at each of the three positive coordinate neighbors. Only edges
specified by the construction are included. A simple grid path
can be lifted to this graph: use the directed positive step's
left-to-right edge in either traversal direction, inserting
the same-site edge at a bend or straight continuation precisely
when the two steps use different vertices at the shared site.
In particular a path starting with a positive step from a
variable and ending with a positive step into a clause lifts
to an odd path. Disjoint internal sites prevent collisions.

Place the original vertices at $(10i,0,0)$ for consecutive positive
integers $i$ starting at one. Relative to each variable start its three wires
with the following lists of steps, where $X,Y,Z$ are the
positive unit directions:
\[
 (X),\qquad (Y,-X),\qquad (Z).
\]
Relative to each clause, going outwards, use
\[
 (-X),\qquad (-Y,X),\qquad (-Z, X,X).
\]
Continue each wire vertically upwards from its last site.
The horizontal offsets of the columns are
$(1,0),(-1,1),(0,0)$ at variables and $(-1,0),(1,-1),(2,0)$
at clauses. Their first coordinates are globally distinct.
At a clause the last wire crosses height zero at offset
$(2,0,0)$ and misses the other two. The initial segments
therefore share only the original sites. Assign each incidence
a distinct height, using consecutive integers starting at three. At that height connect
its two columns by moving parallel to $Y$ to row four,
then parallel to $X$, then back to the other column.
No other vertical column lies on row four or at either of
these first coordinates. This routes all incidences. Translate
the second copy upwards by the full height range plus one.

Translate the grid into the positive octant and encode a site
$(i,j,h)$ by $x=i+Nj+N^2h$, choosing polynomial $N$ larger
than ten times every coordinate used. Use a separate grid for
the joining paths. The special edge at variable site $x$ ends
at the right vertex at site $3x$ in this grid, with coordinates
tripled. Corresponding sites are vertically aligned and distinct
variables have distinct columns. Connect each pair vertically,
using a same-site edge at an endpoint if needed to start and
end on the right. These paths are even. All coordinates, the
number of edges and the grid base are polynomial in the source size.

\paragraph{Integer locations and balancing.}
Choose $A$ a sufficiently large integer multiple of $n^2N^4$.
In the first grid give the left and right vertices at $x$
locations $A+x,6A-x$. In the separate grid use $3A+x,4A-x$.
Increase the constant if needed so all used locations are
distinct, with left locations below right locations.
An ordinary edge with offset $d\in\{0,1,N,N^2\}$ has location
sum $7A-d$. Multiply both of its weights by $7A/(7A-d)$.
The special edge already has weighted sum
$3(A+x)+(4A-3x)=7A$. Thus every edge has weighted location
sum $7A$ and there are at most five ordered weight pairs.

Put $L=7A$ and $\theta=1/(10n)$. Use the construction of
Section~\ref{sec:top-three} with log jumps equal to $\theta$
times the new weights, and target jumps equal to $\theta$
times the original integer targets. More explicitly, on
interval $j=0,\ldots,L-1$ let $x_j,y_j$ be the total selected
and target jumps strictly to the right of $j$. Use interval
length $e^{y_j}/(4L)$, starting at zero. Each edge has the CDF
obtained by exponentiating the negative of its own remaining
jump sum. The two positive atoms and zero have probabilities
determined by the ordered weight pair alone. All sums are in
$[0,1]$, since each vertex target is bounded by its incident
weight sum. For $z_j=x_j-y_j$, the sum $\sum_j z_j$ is fixed
over all size-$H$ choices by the common weighted location sum.
Thus for a computable common reference value
$W=t_L-1/4+\sum_j z_j/(4L)$,
\[
 W-V(S)=\frac1{4L}\sum_j(e^{-z_j}-1+z_j).
\]
In the yes case the exact integer witness has
$\max_j|z_j|\le 2\theta nN^2/A$, giving loss at most
$e\theta^2 n^2N^4/(2A^2)$. In the no case an integer target
fails by at least one. The perturbation there is below $1/2$
in weight units. With $z_L=0$, some adjacent difference has
magnitude at least $\theta/2$, so the loss is at least
$\theta^2/(64eL)$. Taking $A\ge 10^5 n^2N^4$ makes the first
bound less than one quarter of the second.

For example, put $g=\theta^2/(200L)$. Round positive masses
once per pair and all values on a dyadic mesh of size at most
$g/(1000n)$, putting the remaining probability at zero.
As in Section~\ref{sec:top-three}, polynomial time suffices
and coupling changes any maximum by less than $g/50$.
The mesh preserves distinct atoms and has polynomial reciprocal
when chosen coarsest. For $k>1$ add $k-1$ variables with values
$3/4,7/8,1$ using one of the same rounded vectors, and increase
the capacity accordingly. They dominate all ordinary outcomes.
Subtract their known total mean after exchanging them in.
Comparing to $W-g/2$ computed within $g/50$ separates the cases
at accuracy $g/(10k)$. The common polynomial denominators give
strong hardness as before. This argument makes no regularity
or sharp precision claim for the five-vector restriction.
\end{proof}

\section{Selecting bidders for optimal revenue}\label{sec:revenue}

The seller chooses whom to invite before the bidders learn
or report their independent private values. For each invitation
set the seller may design an optimal auction. A bidder of value
$v$ who receives position $j$ derives gross utility $w_jv$
and pays a transfer. Values are nonnegative and utilities are
quasilinear. Each bidder receives at most one position, each
position goes to at most one bidder, and positions may remain
unassigned. We require Bayesian incentive compatibility and
interim individual rationality.

The standard reduction from optimal revenue to virtual welfare
\cite[Section~2]{position} transfers approximation algorithms
to bidder selection. For the single-item setting see also
\cite[Section~2.1]{bei}. To transfer our lower bounds we need the
reverse direction, with the number of values and the probability
of each value preserved.

\begin{theorem}\label{th:revenue}
For independent finite rational laws, selecting bidders for
optimal revenue and selecting variables for position welfare
reduce to one another in polynomial bit time, with identical
objectives for every subset, costs and invitation constraints.
In the direction from welfare to revenue the bidders can have
strictly increasing, nonnegative virtual values, with the
original ordered probability vectors.
\end{theorem}

In particular, even for a single unit and just an invitation
cap, there is no FPTAS unless $\mathrm P=\mathrm{NP}$ for
optimal revenue with at most three values per bidder.
The deterministic SH precision power is $1/2$. For an input
number of identical units the corresponding power is $1/3$
for arbitrary two-point bidders and for bidders uniform on
three values, under an invitation cap alone. The latter two
upper bounds use Theorem~\ref{th:jump}: merging atoms during
the reduction cannot produce a second small atom. The lower
bounds use Theorems~\ref{th:top-three}, \ref{th:bridge}
and~\ref{th:uniform}. They concern the optimal auction run
after selection, not the revenue of a prescribed payment rule.

\begin{proof}
For one bidder write $v_1<\cdots<v_s$ for its possible values,
$p_j>0$ for the masses and $Q_j=\sum_{\ell\ge j}p_\ell$,
with $Q_{s+1}=0$. Write $z_j$ for its interim expected
position weight. Incentive compatibility implies that $z_j$
is nondecreasing. Interim utility is nonnegative at the
lowest value and increases by at least
$(v_{j+1}-v_j)z_j$ from type $j$ to type $j+1$, by the
higher type's option of reporting $j$. Consequently the
expected payment is at most
\[
 \sum_{j=1}^s p_j\phi_j z_j,\qquad
 p_j\phi_j=Q_jv_j-Q_{j+1}v_{j+1},
\]
with the last subtracted term read as zero. This follows
by summing the utility bounds and subtracting from expected
gross utility. Any monotone allocation attains the bound
by using equality in these utility constraints: differences
over several types telescope between the two incentive
bounds by monotonicity.

Replace each adjacent inverted pair of slopes $\phi_j$
by their probability-weighted average, thereafter treating
the pooled block as one entry, until the slopes are nondecreasing.
Each pooling increases the payment upper bound weakly since
the later block has weakly larger mean allocation. It leaves
the bound unchanged for allocations constant on pooled blocks.
Rank by the resulting slopes, skipping nonpositive ones and
breaking ties by a fixed bidder order. This pointwise maximizes
the new bound, is monotone in every report and gives equal
allocation on each pooled block. Thus the bound is attained.
Equivalently take each bidder's variable to be its pooled
slope clipped below at zero. The pooling uses only this bidder's
distribution, independently of the invitation set.

Conversely let $0\le x_1<\cdots<x_s$ be the values of a
welfare variable with the above masses. Give its bidder values
\[
 v_j=\frac{\sum_{\ell\ge j}p_\ell x_\ell}{Q_j}.
\]
Removing the smallest entry from a nontrivial tail strictly
raises its mean. Hence these values are strictly ordered and
$Q_jv_j-Q_{j+1}v_{j+1}=p_jx_j$ by cancellation. No pooling
or clipping changes the variable. In fact the maximizing allocation above also attains this
revenue with dominant-strategy truthfulness and ex post
individual rationality. Fix the other reports. For bidder
$i$ let $z_j$ now be the weight assigned on reporting $v_j$
at these reports. Charge
\[
 v_jz_j-\sum_{\ell<j}(v_{\ell+1}-v_\ell)z_\ell .
\]
Monotonicity gives the incentive inequalities for these fixed
reports, and averaging recovers the interim payment formula.

Both constructions involve
only sums of input masses, weighted values and their ratios,
with polynomial bit lengths. The reverse construction may
use different denominators for different bidders. The time
and approximation implications above require only polynomial
encoding length.
\end{proof}

In particular the worst-case powers of Theorem~\ref{th:scale}
hold for optimal revenue under the corresponding restrictions
on bidder probabilities. In the forward direction pooling
atoms only adds masses, so it preserves the mass condition.
For the common four-vector lower bound the reverse map preserves
the vector exactly. The upper bound needs only the mass condition.

For example, a variable uniform on $0,1,5$ becomes a bidder
uniform on $2,3,5$. Its three virtual values are $0,1,5$.
If instead the original masses are $1/2,1/4,1/4$, the
bidder's values become $3/2,3,5$ with these same masses.
Thus a zero outcome in a hard welfare instance need not
represent a bidder with zero value. In particular, applying
the reverse reduction to the nonconstant variables of
Theorem~\ref{th:top-three} gives bidders with strictly positive
values. The difficulty persists even though the seller can
always allocate the item to a highest virtual value, including
when all virtual values are zero.

\section{Independent arrival times and purchases}\label{sec:clocks}

Consider products of unit revenue with independent arrival times
$T_i$. An independent outside option arrives at $T_0$.
The customer buys up to $k$ products in arrival order and
stops when the outside option arrives. Ties with the outside
option are resolved in its favor. Write $G(t)=\Pr(T_0>t)$.
Conditioning on all product times gives, for every assortment $S$,
\[
 \E\min\{k,\#\{i\in S:T_i<T_0\}\}
 =\E\sum_{j=1}^{\min(k,|S|)}G(T_{(j)}),
\]
where times are sorted increasingly. Thus the independent scores
are $X_i=G(T_i)$. An independent random purchase limit gives
position weights equal to its tail probabilities. Conversely,
after scaling scores to $[0,1]$, use $T_i=1-X_i$ and a uniform
outside time on $[0,1]$. For finite rational inputs one can
place each interval's uniform mass at its midpoint, cutting
at all possible product times and the two endpoints. This
preserves the identity with polynomial encoding length.

For fixed exponential rates $q_i,q_0>0$, as in a Plackett--Luce
race, the score CDF on $[0,1]$ is $x^{q_i/q_0}$. In this
unit-revenue model with cardinality alone, taking the largest
rates is optimal by stochastic dominance. Independent rate
mixtures change the problem.

\begin{theorem}\label{th:race}
Suppose each product independently draws one of at most three
positive rational rates and then an exponential time of that
rate. The independent outside option uses an explicitly listed
finite mixture of positive rational rates. For each fixed
$k\ge1$, even under cardinality alone, unit-revenue selection
has no FPTAS unless $\mathrm P=\mathrm{NP}$. Under SH the
deterministic lower bound of Theorem~\ref{th:top-three} holds.
\end{theorem}

\begin{proof}
List the distinct scores of that reduction, adjoining endpoints,
as $0=x_0<\cdots<x_L=1$. Replace score $x_j$ by rate $B^{2j}$
with its original probability. The outside rate is $B^{2h-1}$
with probability $x_h-x_{h-1}$ for $1\le h\le L$.
Conditionally on these indices, the correct comparison is
$j\ge h$. The probability that the exponential race reverses
it is at most $1/(1+B)$ by the two-rate formula. The expected
capped count for the intended comparisons is precisely the
top-$k$ objective by threshold integration. Changing a single
comparison changes this count by at most one, so the error is
at most $n/(1+B)$ for every set, regardless of dependence
through the outside time.

For requested top-$k$ accuracy $\eps$ let $B_0>0$ be the
largest feasible singleton mean. Choose an integer
$B\ge 8n/(\eps B_0)+2$ by rounding up. Its powers take
$O(L\log B)$ bits. A relative $\eps/2$ solution for the race
loses at most $(\eps/2)\mathrm{OPT}+2n/(1+B)$ in original
score, hence suffices. Evaluate that set in the original
finite instance. The number of outside rates grows with the
input and the rate ratio may be exponential. The reduction
does not yield a lower bound for a single outside rate.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\bibitem{mr} C. Moore and J. M. Robson.
Hard tiling problems with simple tiles.
\href{https://arxiv.org/abs/math/0003039}{Discrete \& Computational Geometry 26},
573--590, 2001.
\bibitem{el} D. Eppstein and G. S. Lueker.
The minimum expectation selection problem.
\href{https://arxiv.org/abs/cs/0110011}{Preprint}, 2001.
\href{https://doi.org/10.1002/rsa.10061}{Random Structures \& Algorithms 21},
278--292, 2002.
\bibitem{du} Y. Du, R. Srikant and W. Chen.
Cascading reinforcement learning.
\href{https://arxiv.org/abs/2401.08961}{ICLR}, 2024.
\bibitem{chen} W. Chen, W. Hu, F. Li, J. Li, Y. Liu and P. Lu.
Combinatorial multi-armed bandit with general reward functions.
\href{https://arxiv.org/abs/1610.06603}{NeurIPS}, 2016.
\bibitem{high} A. Mehta, U. Nadav, A. Psomas and A. Rubinstein.
Hitting the high notes: Subset selection for maximizing expected order statistics.
\href{https://papers.nips.cc/paper/2020/hash/b6417f112bd27848533e54885b66c288-Abstract.html}{NeurIPS}, 2020.
\href{https://arxiv.org/abs/2012.07935}{Extended version}.
\bibitem{bei} X. Bei, N. Gravin, P. Lu and Z. G. Tang.
Bidder subset selection problem in auction design.
\href{https://arxiv.org/abs/2211.10969}{arXiv:2211.10969}, 2022.
\bibitem{position} N. Gravin, Y. Xu and R. Zhou.
Bidder selection problem in position auctions: A fast and simple
algorithm via Poisson approximation.
\href{https://yixuanevenxu.github.io/assets/pdf/www2024bidder-selection.pdf}{WWW}, 2024.
\bibitem{ss} D. Segev and S. Singla.
Efficient approximation schemes for stochastic probing and
selection-stopping problems.
\href{https://arxiv.org/abs/2007.13121}{arXiv:2007.13121}.
\bibitem{liu-thesis} Y. Liu.
\href{https://nas.iiis.tsinghua.edu.cn/~jianli/paper/thesis-liuyu.pdf}{Stochastic extreme value optimization}.
Master's thesis, Tsinghua University, January 2017.
\bibitem{liu} Y. Liu.
A PTAS for non-adaptive stochastic top-$k$ sum under general
combinatorial constraints.
\href{https://arxiv.org/abs/2609.03685v2}{arXiv:2609.03685v2}, 2026.
\bibitem{dp} C. Daskalakis and C. Papadimitriou.
Sparse covers for sums of indicators.
\href{https://arxiv.org/abs/1306.1265}{arXiv:1306.1265}.
\bibitem{pbd} I. Diakonikolas, D. M. Kane and A. Stewart.
Properly learning Poisson binomial distributions in almost polynomial
time. \href{https://proceedings.mlr.press/v49/diakonikolas16b.html}{COLT}, 2016.
\bibitem{hrt} I. Haviv, O. Regev and A. Ta-Shma.
On the hardness of satisfiability with bounded occurrences in the
polynomial-time hierarchy.
\href{https://theoryofcomputing.org/articles/v003a003/}{Theory of Computing 3}, 45--60, 2007.
\bibitem{hastad} J. H{\aa}stad.
Some optimal inapproximability results.
\href{https://doi.org/10.1145/502090.502098}{Journal of the ACM 48(4)},
798--859, 2001.
\bibitem{sh} MIT Hardness Group, J. Brunner, E. D. Demaine,
F. Frei, T. Gomez, M. Hecher, J. Li and J. Lynch.
ETH is dead, long live SH.
\href{https://arxiv.org/abs/2611.02650v2}{arXiv:2611.02650v2}, 2026.
\end{thebibliography}
\end{document}